\documentclass{article}

\usepackage{arxiv}
\usepackage{paper}
\RequirePackage{amsthm}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\usepackage{xstring}
\usepackage{needspace}
\newcommand{\rev}{eab81e20a13933074bec562858ad364084fc910068296eb157e7e3e92d92bf10}

\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}
\newcommand{\Zm}[1]{\mathbb Z/#1}
\newcommand{\nset}[1]{[#1]}
\newcommand{\tm}{\mathbin{\dot{-}}}
\newcommand{\card}[1]{\lvert #1\rvert}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\ind}[1]{[\,#1\,]}

\newcommand{\iu}{\mathrm i}
\newcommand{\oprod}{\prod\nolimits^{\rightarrow}}
\DeclareMathOperator{\val}{val}
\DeclareMathOperator{\rk}{rank}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\Cent}{C}
\newcommand{\Mat}[3]{#3^{#1\times #2}}
\newcommand{\Unit}[1]{\mathrm U(#1)}
\newcommand{\dfc}[3]{\Delta_{#1}(#2,#3)}

\newcommand{\Inc}[2]{I_{#1,#2}}
\newcommand{\dg}[2]{\deg_{#1,#2}}
\newcommand{\adj}[2]{\sim_{#1,#2}}
\newcommand{\pr}[1]{#1^{\square}}
\newcommand{\PInc}[3]{I^{#3}_{\pr{#1},\pr{#2}}}
\newcommand{\Pstd}[2]{P_{#1,#2}}
\newcommand{\vlo}[1]{(#1,-)}
\newcommand{\vhi}[1]{(#1,+)}
\newcommand{\elo}[1]{(#1,-)}
\newcommand{\ehi}[1]{(#1,+)}
\newcommand{\evert}[1]{\nu_{#1}}
\newcommand{\tP}{t_{\mathrm P}}
\newcommand{\hP}{h_{\mathrm P}}
\newcommand{\tK}{t_{\mathrm K}}
\newcommand{\hK}{h_{\mathrm K}}

\newcommand{\shH}[2]{\tau_{#1,#2}}
\newcommand{\sh}[2]{J_{#1,#2}}
\newcommand{\Lp}{L}
\newcommand{\Rp}[1]{R_{#1}}
\newcommand{\rowp}[1]{s_{#1}}
\DeclareMathOperator{\orep}{rep}
\DeclareMathOperator{\ocoord}{coord}
\newcommand{\ococ}{\ell}

\newcommand{\Coord}[2]{\mathcal C_{#1,#2}}
\newcommand{\be}[1]{\beta_{#1}}
\newcommand{\sgn}[2]{\varepsilon_{#1#2}}
\newcommand{\ev}[2]{\eta(#1,#2)}
\newcommand{\glued}{\approx}
\newcommand{\GSp}{Y}
\newcommand{\emb}[1]{\iota_{#1}}
\newcommand{\Tr}[1]{T_{#1}}
\newcommand{\Em}[2]{\pi_{#1,#2}}
\newcommand{\Ep}[1]{\pi_{#1}}

\newcommand{\Mon}[2]{M_{#1}(#2)}
\newcommand{\zm}[1]{\zeta_{#1}}
\newcommand{\Proj}[2]{P_{#1}(#2)}
\newcommand{\EK}[2]{\Phi_{#1}(#2)}
\newcommand{\Per}[2]{\widetilde{#1}_{#2}}

\title{Finite-dimensional solutions of prism incidence systems and rank stability on the integers}

\author{Yifeng Li\,\orcidlink{0009-0001-3340-8104}\\
  Department of Information Engineering and Computer Science\\
  University of Trento, Trento, Italy\\
  \texttt{yifeng.li@studenti.unitn.it}}

\date{}

\renewcommand{\shorttitle}{Prism incidence systems and rank stability}

\hypersetup{
  pdftitle={Finite-dimensional solutions of prism incidence systems and rank stability on the integers},
  pdfauthor={Yifeng Li},
  pdfsubject={Let B be a finite simple triangle-free graph of minimum degree at least three. We construct, for every m >= 2, every orientation of the prism of B and every integer weighting b of its vertices, a finite-dimensional operator solution modulo m of the incidence system Ix = b of the oriented prism. The construction gives permutation solutions on a finite set D x Z/m that commute with the shift, the unitary solutions by monomial matrices obtained from them, and a finite group solution in which the distinguished element J is central of order m. It gives finite-dimensional operator solutions for a family of simple graphs of minimum degree at least four and girth four; Slofstra and Zhang ask whether graphs of minimum degree at least four and girth at least four have such solutions. One fixed graph separates classical solutions from finite-dimensional operator solutions for every modulus. We then use these solutions to prove a rank-stability theorem: for every field k, all vector spaces L and M over k, every natural number r and every map f from Z to the k-linear maps L -> M with rank(f(a+c) - f(a) - f(c)) <= r for all integers a and c, rank(f(j) - j f(1)) <= 76 r for every integer j. These results are formalised in Lean 4.},
  pdfkeywords={incidence systems, operator solutions, linear system games, prisms, triangle-free graphs, rank stability, near-additive maps, approximate homomorphisms, formal verification}
}

\setlist[enumerate]{align=left}

\begin{document}
\maketitle

\begin{abstract}
Let $B$ be a finite simple triangle-free graph of minimum degree at least $3$. We construct, for
every $m\ge2$, every orientation of the prism $B\square K_2$ and every integer weighting $b$ of its
vertices, a finite-dimensional operator solution modulo $m$ of the incidence system $Ix=b$ of the
oriented prism. The construction gives permutation solutions on a finite set $D\times\Zm m$ that
commute with the shift, the unitary solutions by monomial matrices obtained from them, and a finite
group solution in
which the distinguished element $J$ is central of order $m$. It gives finite-dimensional operator
solutions for a family of simple graphs of minimum degree at least $4$ and girth $4$; Slofstra and
Zhang ask
whether graphs of minimum degree at least $4$ and girth at least $4$ have such solutions. One fixed
graph separates classical solutions from
finite-dimensional operator solutions for every modulus. We then use these solutions to prove a
rank-stability theorem: for every field $k$, all vector spaces $L$ and $M$ over $k$, every $r\in\N$ and
every map $f\colon\Z\to\Hom_k(L,M)$ with $\rk(f(a+c)-f(a)-f(c))\le r$ for all integers $a$ and $c$, we have
$\rk(f(j)-jf(1))\le76r$ for every integer $j$. These results are formalised in Lean~4.
\end{abstract}


\section{Introduction}\label{sec:intro}

\subsection{Incidence systems and operator solutions}\label{sec:intro-context}

Let $p\ge2$ and let $Ax=b$ be a system of linear equations over $\Zm p$. Slofstra and Zhang call a
family of unitary operators $X_1,\dots,X_n$ on a Hilbert space $H$ an operator solution of $Ax=b$ if
$X_i^p=1$ for every $i$, $\prod_jX_j^{A_{ij}}=e^{2\pi\iu b_i/p}1$ for every row $i$, and $X_j$ and
$X_l$ commute whenever $A_{ij}\ne0$ and $A_{il}\ne0$ for some row $i$; the solution is
finite-dimensional if $H$ is \cite[Definition~1.1, p.~1]{SlofstraZhang2026}. Cleve and Mittal prove
that the players of the nonlocal game of a binary constraint system win with probability one using a
finite-dimensional entangled state if and only if the system has a finite-dimensional operator
solution \cite{CleveMittal2014}; Slofstra and Zhang state this for systems over $\Zm p$
\cite[p.~1]{SlofstraZhang2026}. They attach to an integer system $Ax=b$ and $p<\infty$ the solution
group $\Gamma_p(A,b)$, generated by $x_1,\dots,x_n$ and a central element $J$ subject to the
relations of an operator solution with $e^{2\pi\iu/p}$ replaced by $J$ and with $J^p=1$, and they
note that an operator solution exists if and only if $J$ has order $p$ in $\Gamma_p(A,b)$. For finite
$p$ an operator solution is thus a representation of the solution group in which $J$ acts as
$e^{2\pi\iu/p}$ times the identity; Slofstra and Zhang also consider the group $\Gamma_\infty(A,b)$,
obtained by omitting the torsion relations \cite[Definition~1.2 and the paragraph after it,
p.~2]{SlofstraZhang2026}.

For a graph, the incidence system with right-hand side $b$ has one variable for every edge and one
equation for every vertex (\cref{sec:solutions}). Slofstra and Zhang prove that $J$ has order $p$ in
$\Gamma_p(A,b)$ for every $b$ and every $2\le p\le\infty$ when every nonzero entry of $A$ is a
non-zero-divisor in $\Zm p$ and the hypergraph of $A$ has minimum degree at least $4$ and girth at
least $4$, or minimum degree at least $3$ and girth at least $6$
\cite[Theorem~1.3, p.~2]{SlofstraZhang2026}. In their Example~1.5 they apply this to the incidence
matrix of an arbitrarily oriented graph of minimum degree at least $4$ and girth at least $4$, or of
minimum degree at least $3$ and girth at least $6$; they observe that a solution of the system in
$\Zm p$ can exist only if $\sum_ib_i=0$ in $\Zm p$, with equivalence for connected graphs, while $J$
has order $p$ in the solution group for all $b$ \cite[Example~1.5, p.~3]{SlofstraZhang2026}. In the
paragraph after this example they write: ``We do not know if these examples have finite-dimensional
operator solutions'' \cite[p.~3, paragraph after Example~1.5]{SlofstraZhang2026}; they add that it
remains open whether for some $p>2$ there are linear system games over $\Zm p$ with a perfect
finite-dimensional quantum strategy and no perfect classical strategy. Their Problem~2.9 asks whether
there are $2<p\le\infty$ and a system $Ax=b$ without classical solution such that $\Gamma_p(A,b)$ has
a finite-dimensional unitary representation in which $J$ has order $p$, and they record that a
solution has been announced by van Dobben de Bruyn \cite[Problem~2.9, p.~10]{SlofstraZhang2026}; the
works quoted in the next paragraph state linear systems without classical solution that have
finite-dimensional operator solutions.

Van Dobben de Bruyn, van Dobben de Bruyn and Zeman prove that for every integer $d\ge2$ there is a
linear system over $\Zm d$ without a classical solution that has a finite-dimensional operator
solution \cite[Theorem~1.3, p.~2]{vanDobbendeBruyn2026Magic}; for a prime $p$ their operators have
dimension $p^2$, and they credit the first examples for small odd primes, with operators of dimension
$81$ for $p=3$, to work of van Dobben de Bruyn and Roberson in preparation
\cite[p.~2]{vanDobbendeBruyn2026Magic}. Ciardo proves that for every $n\ge2$ there are unsatisfiable
linear constraint systems modulo $n$ whose game has a perfect quantum strategy over $\C^{2n}$
\cite[Theorem~1, p.~1]{Ciardo2026}, and Frembs proves that for every $n\ge2$ and every $d=kn$ with
$k\ge2$ there is a linear constraint system over $\Zm n$ with a $d$-dimensional quantum solution and
no classical solution \cite[Theorem~3, p.~11]{Frembs2026}. His Theorem~6 classifies the pairs
$(n,d)$ for which some inconsistent linear constraint system modulo $n$ has a quantum solution of
dimension $d$: exactly those with $d\ge3$ and $\gcd(n,d)>1$ \cite[Theorem~6, p.~18]{Frembs2026}.
These constructions provide an inconsistent system for each modulus; they do not give the statement
for a prescribed incidence matrix.

For incidence systems of graphs at odd moduli the following examples are known. Van Dobben de Bruyn,
van Dobben de Bruyn and Zeman give a $5\times6$ magic rectangle over $\Zm3$ with $18$ nonempty
cells, $11$ equations and operators of dimension $9$ \cite[Section~2, pp.~3--4]{vanDobbendeBruyn2026Magic},
and Postanovsky states that this system is the system of a graph with $11$ vertices
\cite[Section~1.3, p.~4]{Postanovsky2026}. The repository SauersML/group-approximation gives, in a
commit of 17~September~2026, monomial unitary matrices of size $3^8$ that form an operator solution
modulo $3$ of the incidence system of one orientation of the Heawood graph with a right-hand side
whose entries do not sum to $0$ in $\Zm3$, and it notes that this system has no classical solution
\cite[Claim, items~1 and~2]{SauersML2026Heawood}; the same page states that $J$ survives in a finite
quotient of the solution group over $\Zm3$ for the Heawood graph and four further graphs, and, by minor
monotonicity, for every graph having one of them as a minor \cite[Claim, item~4, and Consequence for
the flagship]{SauersML2026Heawood}. A second commit of the same day gives an operator solution
modulo $3$ of dimension $6561$ for an incidence system of $K_{1,2,2,2}$ with a right-hand side whose
entries do not sum to $0$ in $\Zm3$ \cite[Claim, item~1]{SauersML2026K1222}, and a finite group
witness for $K_{1,2,2,2}$ modulo $3$, in which $J$ is central of order $3$, is given by Correia, who
credits the divisibility by six of the folds of planar covers to an announcement of van Dobben de
Bruyn and Roberson \cite{Correia2026}. Postanovsky proves that for every prime $p$ and every
$n\ge2p-1$ the central element $J$ of the solution group of $K_{3,n}$ over $\Zm p$ with right-hand
sides of sum $1$ has order $p$, with a solution by monomial matrices of size $p^{2p-2}$ for $n=2p-1$
\cite[Theorem~11.1, p.~29]{Postanovsky2026}, and that $n_d(K_{3,5})=\gcd(3,d)$ for every odd $d$,
where $n_d$ is the order of $J$ in the solution group over $\Zm d$ with weights of sum $1$
\cite[Theorem~E(c), p.~3]{Postanovsky2026}; in the same paper he proves that for every odd $d$ the
Petersen graph is rigid at every vertex \cite[Theorem~E(b), p.~3, and Theorem~7.9, p.~18]{Postanovsky2026},
and he notes that for a graph that is rigid at some vertex $J=1$ in the solution group over $\Zm d$
with right-hand sides of sum $1$ \cite[Section~1.2, p.~2]{Postanovsky2026}.

\subsection{Operator solutions on prisms}\label{sec:intro-prisms}

Let $B$ be a graph with vertex set $V=\nset n$, edge set $E=\nset k$ and tail and head maps
$t,h\colon E\to V$ (\cref{def:graph}). Its prism $B\square K_2$ consists of two copies of $B$ and one
vertical edge between the two copies of every vertex; it has the vertex set $\pr V=V\times\{-,+\}$
and the edge set $\pr E$ of the bottom, top and vertical edges, and every orientation $\sigma$, a
family of signs $(\sigma_g)_{g\in\pr E}$, gives an incidence matrix $\PInc th\sigma$
(\cref{def:prism}). Group solutions, unitary solutions and finite-dimensional operator solutions are
those of \cref{def:groupsolution,def:unitarysolution}, $\sh Dm$ is the shift of $D\times\Zm m$
(\cref{def:shift}), and $G_{D,m}$ is the group of the permutations of $D\times\Zm m$ that commute
with $\sh Dm$ (\cref{def:monomial}).

\begin{theorem}\label{thm:prism}
Let $B$ be a simple triangle-free graph with vertex set $V=\nset n$, edge set $E=\nset k$ and tail
and head maps $t,h$, with $\dg th(v)\ge3$ for every $v\in V$, and let $\sigma$ be an orientation of
its prism.
\begin{enumerate}[label=(\alph*)]
\item For every integer $m\ge2$ and every $b\in\Z^{\pr V}$ there are $d\in\N$ with $d\ge1$ and
$X\colon\pr E\to\Unit d$ such that $X$ is a unitary solution modulo $m$ of dimension $d$ of the
system $\PInc th\sigma x=b$.
\item For every integer $m\ge1$ and every $b\in\Z^{\pr V}$ there are a finite group $G$, a map
$x\colon\pr E\to G$ and $J\in G$ such that $(x,J)$ is a group solution modulo $m$ of
$\PInc th\sigma x=b$ in $G$, $J$ commutes with every element of $G$, and $J$ has order $m$.
\item For every integer $m\ge1$ and every $b\in\Z^{\pr V}$ there are a finite nonempty set $D$ and
$X\colon\pr E\to\Sym(D\times\Zm m)$ such that $(X,\sh Dm)$ is a group solution modulo $m$ of
$\PInc th\sigma x=b$ in $\Sym(D\times\Zm m)$; moreover every $X_g$ lies in $G_{D,m}$, and
$(X,\sh Dm)$ is a group solution modulo $m$ of $\PInc th\sigma x=b$ in $G_{D,m}$.
\item For every integer $m\ge2$ and every $b\in\Z^{\pr V}$ there are $d\in\N$ with $d\ge1$,
permutations $\pi_g\in G_{\nset d,m}$ for $g\in\pr E$ and $X\colon\pr E\to\Unit d$ such that $X$ is
a unitary solution modulo $m$ of dimension $d$ of $\PInc th\sigma x=b$ and $X_g=\Mon{\zm m}{\pi_g}$
for every $g\in\pr E$, with the matrices $\Mon\zeta\pi$ and $\zm m=e^{2\pi\iu/m}$ of
\cref{def:monomial}.
\end{enumerate}
\end{theorem}

Explicitly, in~(a) we have $X_g^m=1$ for every edge $g$ of the prism, $X_g$ and $X_{g'}$ commute
whenever $g$ and $g'$ are incident to a common vertex, and for every vertex $v$ the product over
$g\in\pr E$ of the matrices $X_g^{I(v,g)}$, $I=\PInc th\sigma$, is $e^{2\pi\iu b_v/m}1_d$; its
factors other than $1$ commute pairwise, since $I(v,g)\ne0$ exactly when $g$ is incident to $v$
(\cref{sec:graphs,lem:prismmatrix}). The unitary solutions of~(a) and~(d) are obtained from the
permutations of~(c) by the monomial representation of \cref{prop:unitary}.

Let $\widehat\Gamma_m(A,b)$ be the group generated by elements $x_j$, $j\in\nset c$, and $J$
subject to the relations (i) to (iv) of \cref{def:groupsolution}; it is the solution group
$\Gamma_m(A,b)$ of \cref{sec:intro-context} without the relation $J^m=1$. Under the hypotheses of
\cref{thm:prism}, for every $m\ge1$ and every $b\in\Z^{\pr V}$ there are a finite group $H$ and a
surjective homomorphism $\varphi\colon\widehat\Gamma_m(\PInc th\sigma,b)\to H$ such that $\varphi(J)$
has order $m$; one takes for $H$ the image of the homomorphism to the group $G$ of~(b) that sends
each $x_g$ to $x_g$ and $J$ to $J$.

A classical solution gives a
finite-dimensional operator solution: if an integer system $Ax=b$ has a solution $x$ in $\Zm m$ for
some $m\ge1$, then it has a unitary solution modulo $m$ of some dimension $d\ge1$; the proof takes
the one-dimensional matrices $X_j=e^{2\pi\iu\val(x_j)/m}$.

For $n=0$ the hypotheses of \cref{thm:prism} hold vacuously and the system has no equations, and for
the $b$ for which the system has a solution in $\Zm m$, part~(a) follows from such a classical
solution.

By \cref{lem:obstruction}, the incidence system modulo $m$ of every graph has no solution in $\Zm m$
when $m$ does not divide the sum of the right-hand side, an observation that Slofstra and Zhang make
in their Example~1.5 \cite[p.~3]{SlofstraZhang2026}. Hence for every graph $B$ of \cref{thm:prism},
every orientation $\sigma$ of its prism, every $m\ge2$ and every $b\in\Z^{\pr V}$, the system
$\PInc th\sigma x=b$ has no solution in $(\Zm m)^{\pr E}$ if $m$ does not divide
$\sum_{v\in\pr V}b_v$, and it has a finite-dimensional operator solution modulo $m$.

The prism over $K_{3,3}$ (\cref{def:k33}), with twelve vertices and twenty-four edges, already gives
such a separation for every modulus $m\ge2$, for instance with right-hand side $1$ at one vertex and
$0$ elsewhere.

The hypotheses of \cref{thm:prism} also hold for the three-dimensional cube, for the Heawood graph,
whose vertices are the points $p\in\Zm7$ and the lines $L_q=\{q,q+1,q+3\}$, $q\in\Zm7$, with $p$
joined to $L_q$ when $p\in L_q$, and for the Petersen graph
(\cref{def:petersen}); the labellings of the cube and of the Heawood graph are those of
\cref{app:minors}.

In the prism over a graph $B$ of \cref{thm:prism} every vertex $(v,\pm)$ has degree
$\dg th(v)+1\ge4$. The prism over a simple graph is simple, and if $B$ has an edge, the prism over
$B$ is triangle-free and contains four distinct vertices, each adjacent to the next and the last to
the first; so it is a simple graph of minimum degree at least $4$ and girth $4$.

The hypothesis that $B$ is triangle-free enters the construction in
\cref{lem:triangle}, and it cannot be dropped. Let $K_4$ be the graph with vertex set $\nset4$ and
edge set $\nset6$ whose edges $0,1,\dots,5$ have the tails $0,0,0,1,1,2$ and the heads
$1,2,3,2,3,3$; it is simple and every vertex has degree at least $3$.

\begin{proposition}\label{prop:k4}
Let $(t,h)$ be the graph $K_4$, let $\sigma$ be an orientation of its prism, $m\in\N$,
$b\in\Z^{\pr V}$ and $I=\PInc th\sigma$.
\begin{enumerate}[label=(\alph*)]
\item If $G$ is a group and $(x,J)$ is a group solution modulo $m$ of $Ix=b$ in $G$, then
$J^{2\sum_{v\in\pr V}b_v}=1$.
\item If $m\ge3$ and $\sum_{v\in\pr V}b_v=1$, then for no $d\ge1$ does the system $Ix=b$ have a
unitary solution modulo $m$ of dimension $d$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) By \cref{lem:functorial}(c) with the signs $\sigma$ and by \cref{lem:prismmatrix}(e), the pair
$((x_g^{\sigma_g})_g,J)$ is a group solution modulo $m$ of $\Pstd thx=b$, so we may assume
$\sigma_g=+1$ for all $g$. Write $A_e=x_{\elo e}$, $B_e=x_{\ehi e}$, $C_v=x_{\evert v}$,
$R_v=\oprod_eA_e^{\sgn ve}$ and $R'_v=\oprod_eB_e^{\sgn ve}$. By \cref{lem:prismmatrix}(d) and
condition (iv) of \cref{def:groupsolution}, $R_v=J^{b(\vlo v)}C_v$ and $R_v'^{-1}=C_vJ^{-b(\vhi v)}$. The
edges of $K_4$ form the three pairs $\{0,5\}$, $\{1,4\}$, $\{2,3\}$ of edges without a common vertex,
and two edges of different pairs have a common vertex, so that their elements $A_e$ commute by
condition (iii), and so do their elements $B_e$. Hence the word $R_0R_1R_2R_0R_3R_2R_1R_3$ is the
product over the three pairs of the subwords of the factors that belong to the pair, and a check of
the three subwords shows that each reduces freely to $1$; the same holds for the word
$R_0'^{-1}R_1'^{-1}R_2'^{-1}R_0'^{-1}R_3'^{-1}R_2'^{-1}R_1'^{-1}R_3'^{-1}$. Since $J$ commutes with
every $C_v$, with $W=C_0C_1C_2C_0C_3C_2C_1C_3$ this gives $J^{2\sum_vb(\vlo v)}W=1$ and
$J^{-2\sum_vb(\vhi v)}W=1$, so $J^{2\sum_vb(\vlo v)}=W^{-1}=J^{-2\sum_vb(\vhi v)}$, which is the claim.

(b) A unitary solution $X$ modulo $m$ of dimension $d$ is a group solution modulo $m$ in $\Unit d$
with $J=e^{2\pi\iu/m}1_d$, so (a) gives $e^{4\pi\iu/m}1_d=1_d$, which fails for $m\ge3$ and $d\ge1$.
\end{proof}

For the graph $D_{17}$, Slofstra and Zhang show that $J^2=1$ in
$\Gamma_p(I(D_{17}),b)$ for all $2\le p\le\infty$ whenever the weights sum to $1$
\cite[Example~3.11, pp.~15--16]{SlofstraZhang2026}, and $D_{17}$ is the prism over $K_4$
\cite[proof of Theorem~2.1, p.~3]{AbellMcDermottMillichap2025}.

For one fixed graph, the prism over the Petersen graph, the separation reads as follows.

\begin{theorem}\label{thm:petersen}
Let $\pr V$ and $\pr E$ be the vertex set and the edge set of the prism over the Petersen graph, with
$\card{\pr V}=20$ and $\card{\pr E}=40$, let $\sigma$ be an orientation of the prism, let $m\ge2$,
let $b\in\Z^{\pr V}$ and let $I=\PInc\tP\hP\sigma$.
\begin{enumerate}[label=(\alph*)]
\item If $m$ does not divide $\sum_{v\in\pr V}b_v$ in $\Z$, there is no $x\in(\Zm m)^{\pr E}$ with
$\sum_{g\in\pr E}I(v,g)x_g=b_v$ in $\Zm m$ for every $v\in\pr V$.
\item There are $d\in\N$ with $d\ge1$ and $X\colon\pr E\to\Unit d$ such that $X$ is a unitary
solution modulo $m$ of dimension $d$ of the system $Ix=b$.
\end{enumerate}
\end{theorem}

Part~(a) holds for the incidence system of every graph (\cref{lem:obstruction}); it is the
observation of Slofstra and Zhang in Example~1.5 \cite[p.~3]{SlofstraZhang2026}, made there for every
orientation of a graph, and it is not a contribution of this paper. Its converse holds for the
prisms over connected graphs (\cref{cor:classical}). Part~(b) is the case of \cref{thm:prism} for the Petersen graph
(\cref{lem:petersen}).

Paddock, Russo, Silverthorne and Slofstra give a proof of Arkhipov's theorem by graph minors
\cite[Theorem~1.1, p.~1120]{PaddockRussoSilverthorneSlofstra2023}, with a surjection of solution
groups sending $J$ to $J$ for a minor of weighted graphs \cite[Lemma~1.2,
p.~1121]{PaddockRussoSilverthorneSlofstra2023} and the criterion that, for a connected weighted graph
$(G,b)$, a weighted graph $(H,c)$ is a minor of $(G,b)$ exactly when $H$ is a minor of $G$ and the
weights $c$ and $b$ have the same parity \cite[Lemma~3.2, p.~1133]{PaddockRussoSilverthorneSlofstra2023}. Slofstra and Zhang extend the surjection to
moduli $p$: if $G$ and $G'$ are connected graphs with integer vertex weights $b$ and $b'$ whose sums
agree in $\Zm p$ and $G'$ is a minor of $G$, then there is a surjective homomorphism
$\Gamma_p(I(G),b)\to\Gamma_p(I(G'),b')$ sending $J$ to $J$ \cite[Lemma~3.7, p.~14]{SlofstraZhang2026};
they also prove that the solution group does not depend on the orientation \cite[Lemma~3.1,
p.~11]{SlofstraZhang2026} and, for a connected graph, depends on $b$ only through $\sum_vb_v$ in
$\Zm p$ \cite[Lemma~3.2, p.~11]{SlofstraZhang2026}. The Heawood graph, $K_{1,2,2,2}$ and the graph of
the magic rectangle of \cite[Section~2]{vanDobbendeBruyn2026Magic}, which carry the operator solutions
modulo $3$ described in \cref{sec:intro-context}, are minors of the prism over the Petersen graph,
and the last is also a minor of the prism over the cube (\cref{cor:minor} in \cref{app:minors}).

\subsection{Near-additive maps on the integers}\label{sec:intro-nearadditive}

Kazhdan and Ziegler define, for a field $k$, an abelian group $G$, $r\in\N$ and an
infinite-dimensional vector space $L$ over $k$, the number $R(G,r,k)\in[0,\infty]$ as the least $R$
such that every map $A\colon G\to\operatorname{End}_k(L)$ whose defects
$A(g'+g'')-A(g')-A(g'')$ have rank at most $r$ is within rank $R$ of a homomorphism
$\chi\colon G\to\operatorname{End}(L)$; they state that $R(\Z,1,k)\le2$ is easy to see when the
characteristic of $k$ is not $2$, sketch a proof, and write that they do not know whether
$R(\Z,2,\C)<\infty$ \cite[p.~1]{KazhdanZiegler2018}. Draisma, Eggermont, Seynnaeve, Tairi and
Ventura state the question in the following form, attributing it to Kazhdan and Ziegler: for
$c\in\N$, is there $C(c)$ such that for all $n$ and all $f\colon\Z\to\C^{n\times n}$ with
$\rk(f(x+y)-f(x)-f(y))\le c$ for all $x,y\in\Z$ there is a matrix $g$ with
$\rk(f(x)-xg)\le C(c)$ for all $x\in\Z$ \cite[Question~1.1, pp.~1--2]{DESTV2022}. They note that
the diagonal embedding $\C^n\to\C^{n\times n}$ is isometric from the Hamming metric to the rank
metric \cite[Remark~1.4, p.~2]{DESTV2022}, prove that every map $f\colon\Z\to\mathbb Q^n$ whose
defects have Hamming weight at most $c$ satisfies $w_H(f(x)-xf(1))\le28c$ for all $x\in\Z$
\cite[Theorem~1.6, p.~2]{DESTV2022}, extend this to any torsion-free abelian group in place of
$\mathbb Q$ \cite[Corollary~1.8, p.~2]{DESTV2022}, and show that for a field $K$ of characteristic
$p>0$ the bound $w_H(f(x)-xf(1))\le2(p-1)c$ holds for such maps $\Z\to K^n$
\cite[Remark~1.11, p.~3]{DESTV2022} (Remark~1.12 of the journal version
\cite[p.~846]{DESTV2024}). In the journal version they note that an approximation of a map into
Hamming space by some additive map gives one with slope $f(1)$ at the cost of a factor $2$
\cite[Remark~1.11, p.~846]{DESTV2024}, and they give a map $f\colon\Z\to\mathbb Q^n$ with defects of
Hamming weight at most $1$ and $w_H(f(x)-xf(1))=3$ for some $x$, stating that this example shows that
the proof sketched by Kazhdan and Ziegler for general matrices is incomplete
\cite[Example~1.10 and the paragraph after it, p.~845]{DESTV2024}. Seynnaeve, Tairi and Vargas prove
that for a field $K$ of characteristic zero and $f\colon\Z\to\operatorname{Sym}(n\times n,K)$ with
defects of rank at most $1$ there is a symmetric matrix $A$ with $\rk(f(x)-xA)\le2$ for all $x$
\cite[Theorem~1.5, p.~1]{SeynnaeveTairiVargas2023}, and they state that the argument of Remark~1.11
of \cite{DESTV2022} answers the matrix question affirmatively over fields of positive characteristic
\cite[p.~1]{SeynnaeveTairiVargas2023}. Ranks of linear maps are cardinal numbers
(\cref{sec:conventions}).

\begin{theorem}\label{thm:nearadditive}
Let $k$ be a field, let $L$ and $M$ be vector spaces over $k$, let $r\in\N$ and let
$f\colon\Z\to\Hom_k(L,M)$ satisfy $\rk(f(a+c)-f(a)-f(c))\le r$ for all $a,c\in\Z$. Then
$\rk(f(j)-jf(1))\le76r$ for every $j\in\Z$.
\end{theorem}

For $r=0$ the hypothesis says that $f$ is additive and the conclusion is $f(j)=jf(1)$, which is
elementary. The constant does not depend on $k$, on its characteristic, or on the dimensions of $L$
and $M$.

Since $j\mapsto jf(1)$ is additive, under the hypotheses of \cref{thm:nearadditive} there is an
additive map $\chi\colon\Z\to\Hom_k(L,M)$ with $\rk(f(j)-\chi(j))\le76r$ for every $j\in\Z$. Applied to
the linear maps of matrices, the theorem gives the same bound for matrices: for a field $k$, finite
sets $\alpha$ and $\beta$, $r\in\N$ and $f\colon\Z\to\Mat\alpha\beta k$ with
$\rk(f(a+c)-f(a)-f(c))\le r$ for all $a,c\in\Z$, we have $\rk(f(j)-jf(1))\le76r$ for every $j\in\Z$.

If $k$ has characteristic $p>0$, then under the hypotheses of \cref{thm:nearadditive} we have
$\rk(f(j)-jf(1))\le2(p-1)r$ for every $j\in\Z$, and hence $\rk(f(j)-jf(1))\le\min\{76,2(p-1)\}r$;
the proof is the argument of Draisma and coauthors for Hamming weights \cite[Remark~1.12,
p.~846]{DESTV2024}, which uses only that the rank is subadditive and that $pf(1)=0$: by induction on
$u\ge1$, $\rk(f(uv)-uf(v))\le(u-1)r$ for every $v\in\Z$.

\Cref{sec:integers} also gives a version in which the defects are controlled on an interval only, a
bound for near-additive maps on cyclic groups, and a lower bound for the constant.

\subsection{Comparison with earlier work}\label{sec:intro-earlier}

\Cref{thm:prism} gives finite-dimensional solvability for the prisms over the graphs it covers,
which are simple of minimum degree at least $4$ and, when they have an edge, of girth $4$; the question that Slofstra and Zhang ask
after their Example~1.5 concerns graphs of minimum degree at least $4$ and girth at least $4$, or of
minimum degree at least $3$ and girth at least $6$ \cite[p.~3]{SlofstraZhang2026}. The conclusion of \cref{thm:prism} holds simultaneously for all moduli
$m\ge2$ and all right-hand sides of each graph in a fixed family. In the results of van Dobben de
Bruyn, van Dobben de Bruyn and Zeman, of Ciardo and of Frembs the system depends on the modulus,
Postanovsky's theorem uses the graph $K_{3,n}$ with $n\ge2p-1$, which depends on $p$, and the magic
rectangle of \cite[Section~2]{vanDobbendeBruyn2026Magic} and the solutions of
\cite{SauersML2026Heawood,SauersML2026K1222,Correia2026} are solutions modulo $3$.

The characteristic-zero assertion of \cref{thm:nearadditive} was formalised earlier with the
constant $20000$ in place of $76$ as the result \texttt{R0074} of batch \texttt{B0033} of
\cite{clarelab2026B0033}; in positive characteristic the elementary argument of Draisma and coauthors
gives a constant depending on the characteristic \cite[Remark~1.11, p.~3]{DESTV2022};
\cref{thm:nearadditive} gives one linear bound $76r$ over every field. It answers the question of
Draisma, Eggermont, Seynnaeve, Tairi and Ventura \cite[Question~1.1]{DESTV2022} with $g=f(1)$ and
$C(c)=76c$. For diagonal matrices the bounds of Draisma and coauthors are $28r$ in characteristic zero
and $2(p-1)r$ in characteristic $p$ \cite[Remark~1.4, Theorem~1.6, Corollary~1.8 and
Remark~1.11]{DESTV2022}, and for symmetric matrices in characteristic zero and $r=1$ the bound of
Seynnaeve, Tairi and Vargas is $2$, with some symmetric matrix $A$ in place of $f(1)$
\cite[Theorem~1.5]{SeynnaeveTairiVargas2023}. The note \cite{Claude2026U4} proves that for every
prime $p$ and every map $\varphi\colon\mathbb F_p^n\to\mathbb F_p^{\ell\times m}$ with
$\rk(\varphi(a)+\varphi(b)-\varphi(a+b))\le r$ for all $a,b$ there is a linear map $\psi$ with
$\rk(\varphi(a)-\psi(a))\le(2\cdot10^7+1)r$ for all $a$ \cite[Corollary~7.5, p.~16]{Claude2026U4};
this statement concerns the groups $\mathbb F_p^n$ and matrices over $\mathbb F_p$, and
\cref{thm:nearadditive} concerns the group $\Z$ and every field. Bachner records that it is not known
whether $\Z$ is uniformly $F$-stable for any field $F$, a question about maps into the groups
$\GL_n(F)$ with the normalised rank metric \cite[Remark~2.3, p.~9]{Bachner2026}.

\subsection{Outline of the proofs}\label{sec:intro-outline}

\Cref{sec:defs} fixes the notation and closes with the classical solutions of the incidence systems
of connected graphs and their prisms. \Cref{sec:groupsol} reduces a group solution of the incidence
system of a prism, in which the scalar $e^{2\pi\iu/m}$ is replaced by an element $J$ of a group, to
three families of elements for the bottom, the top and the vertical edges (\cref{prop:assemble}).

\Cref{sec:reduction} takes these elements from one group $Q$, for a positive modulus $m$. Elements
$A_e\in Q$ of order dividing $m$, for the edges $e$ of $B$ and commuting at each vertex, act on
$Q\times\Zm m$: the bottom edges by left multiplication $\Lp(A_e)$, and the vertical edge at $v$ by
$\Lp(\rowp v)J^{-b(\vlo v)}$, where $\rowp v$ is the signed product of the $A_e$ around $v$ and $J$ is
the shift; with these choices the rows at the bottom copies hold. The rows at the top copies hold if
the top edges act by the inverses $\Rp\ococ(A_e)^{-1}$ in a second action $\Rp\ococ$ of $Q$ that
commutes with $J$ and whose ratio to the first on each row product is a prescribed central
translation, $\Rp\ococ(\rowp v)^{-1}\Lp(\rowp v)=J^{b(\vlo v)+b(\vhi v)}$; then the vertical element
has the two expressions $\Lp(\rowp v)J^{-b(\vlo v)}=\Rp\ococ(\rowp v)J^{b(\vhi v)}$, one adapted to
each copy. We construct an orbit-coordinate function $\ococ\colon Q\to\Zm m$ whose increments under
the row products $\rowp v$ are prescribed, and the difference $\ococ(q)-\ococ(gq)$ defines the twist
of $\Rp\ococ$ (\cref{prop:reduction}). Such a function exists when $Q$ commutes with a free action of
$\Zm m$ on a set and every $\rowp v$ moves a base point as the action of $b(\vlo v)+b(\vhi v)$ does
(\cref{lem:cocycle}).

\Cref{sec:glued} constructs this set. Every vertex receives a chart $\Zm m\times(\Zm m)^E$, and all
charts share the level line of the points $(a,0)$. For each edge $e$ joining $v$ and $w$ the two
copies of the set $\{(a,0)+j\,\ev ve:a,j\in\Zm m\}$ in the charts of $v$ and $w$ are identified, with
both parameters (\cref{def:glued,lem:glued}). The edge vectors at a vertex are chosen so that
their signed sum is the vector by which the vertex must move the base point
(\cref{lem:edgevector}). That the gluing is an equivalence relation rests on the fact that two edge
lines at a vertex meet only on the level line, which uses degree at least $3$
(\cref{lem:generalposition}); that the edge permutations at a common vertex commute
(\cref{prop:commute}) rests on \cref{lem:triangle}, which uses that the graph is triangle-free. The
signed product of the edge permutations at a vertex moves the base point as required
(\cref{prop:vertexproduct}), and \cref{thm:permsolution} gives a group solution by permutations of a
finite set $D\times\Zm m$ with $J$ the shift. \Cref{sec:unitary} sends permutations that commute with
the shift to the matrices of \cref{def:monomial}, whose nonzero entries are powers of $e^{2\pi\iu/m}$, so that the shift becomes
the scalar $e^{2\pi\iu/m}$ (\cref{prop:unitary}); this proves \cref{thm:prism,thm:petersen}. The
same permutations can be sent to matrices over any field that contains a primitive $m$-th root of
unity; this is what \cref{sec:integers} uses.

For \cref{thm:nearadditive}, \cref{sec:rank} uses an operator solution as a certificate of rank.
Over a field containing a primitive $N$-th root of unity, for a matrix $X$ with $X^N=1$ and a map
$F\colon\Zm N\to\Mat\alpha\beta K$, the sum $\EK FX=\sum_j\Proj jX\otimes F(j)$ over the spectral
projections of $X$ is near-additive in commuting arguments, with an error of rank at most
$\card D\rho$ that does not depend on $N$ (\cref{prop:calculus}): on a simultaneous eigenspace the
matrix-valued defect is an ordinary defect of $F$, and the dimensions of these eigenspaces add up to
$\card D$. Orient the graph so that every vertex has an incoming edge; along each row of a solution
whose right-hand side is scalar, this evaluates $1_D\otimes F(b_v)$ up to rank
$(\dg th(v)-1)\card D\rho$. Summing over all rows cancels the edge terms, because the columns of an
incidence matrix sum to zero, and the factor $\card D$ cancels in an inequality of natural numbers
(\cref{thm:certificate}). \Cref{sec:integers} reduces a near-additive map on $\Z$ to a finite matrix
model with an invertible value at $N$ (\cref{lem:matrixmodel}), makes it periodic modulo $N$
(\cref{lem:periodic}), and applies the certificate to the permutation solutions of
\cref{thm:permsolution} for the prism over $K_{3,3}$, whose twelve vertices have degree $4$. This
gives $2\cdot36r+r=73r$ (\cref{prop:dimension}), then $74r$ for all $j\in\N$
(\cref{prop:nonnegative}) and $76r$ for negative $j$.

\paragraph{Formal verification.} Every numbered statement is formalised in Lean~4 with Mathlib: in
batch \href{https://github.com/clareLab/math/tree/\rev/batches/B0074}{\texttt{B0074}} (commit
\href{https://github.com/clareLab/math/tree/\rev}{\texttt{\StrLeft{\rev}{8}}}) of the repository
\cite{clarelab2026math}, published by the author, where \cref{thm:prism}(a), \cref{thm:petersen} and
\cref{thm:nearadditive} are the results \texttt{R0158}, \texttt{R0159} and \texttt{R0160}, and in the
Lake project \href{https://github.com/yifen9/math/tree/main/papers/P0023/lean}{\texttt{papers/P0023/lean}}
of \cite{li2026math}, which restates these three results and proves the further statements.
\Cref{app:lean} lists the declarations of every numbered statement.

\section{Incidence systems and classical solutions}\label{sec:defs}

This section fixes the conventions of the paper and defines graphs, their incidence matrices and
prisms, the Petersen graph, group solutions and operator solutions of integer systems, and the shift
permutations; it closes with the classical solutions of the incidence systems of connected graphs and
their prisms. The objects of the individual proofs are defined in the sections in which they are
used.

\subsection{Conventions}\label{sec:conventions}

The natural numbers $\N$ contain $0$. For $n\in\N$ we write $\nset n=\{i\in\N:i<n\}$, so that
$\nset0=\varnothing$. Arithmetic in displayed formulas has its usual meaning; truncated subtraction
of natural numbers is written $a\tm b=\max\{a-b,0\}$ where it is meant. For a statement $\Phi$,
$\ind{\Phi}$ is $1$ if $\Phi$ holds and $0$ otherwise. The cardinality of a finite set $S$ is
$\card S$.

For $m\in\N$, $\Zm m$ is the ring of integers modulo $m$, with $\Zm0=\Z$, and the image of an
integer $z$ in $\Zm m$ is again written $z$. For $a\in\Zm m$, $\val a\in\N$ is the least
nonnegative integer representing $a$ if $m\ge1$, and $\val a=\abs a$ if $m=0$. A homomorphism from
$\Zm m$ to a group $G$ is a map $\varphi\colon\Zm m\to G$ with $\varphi(a+a')=\varphi(a)\varphi(a')$
for all $a,a'$. The definitions below allow the modulus $m=0$ and the dimension $d=0$.

Groups are written multiplicatively, $g^z$ denotes the $z$-th power of $g$ for $z\in\Z$, and $g$ and
$g'$ commute if $gg'=g'g$. For a set $X$, $\Sym(X)$ is the group of bijections $X\to X$ with the
product $(\sigma\sigma')(x)=\sigma(\sigma'(x))$; in a product of permutations the rightmost factor
acts first. For a subset $S$ of a group $G$, $\Cent_G(S)$ is the subgroup of the elements of $G$
that commute with every element of $S$. Products over lists are taken in the order of the list:
for a list $\langle e_0,\dots,e_{s-1}\rangle$ and elements $g(e)$ of a monoid,
$\oprod_{e\in\langle e_0,\dots,e_{s-1}\rangle}g(e)=g(e_0)g(e_1)\cdots g(e_{s-1})$, the empty product
is $1$, and $\oprod_{j\in\nset c}g(j)$ is the product over the list $\langle0,1,\dots,c-1\rangle$.

For a ring $R$ and finite sets $\alpha,\beta$, $\Mat\alpha\beta R$ is the set of matrices with rows
indexed by $\alpha$ and columns indexed by $\beta$, and for $r,c\in\N$ we write $\Mat rcR$ for
$\Mat{\nset r}{\nset c}R$ and $R^\alpha$ for the set of functions $\alpha\to R$, with $R^r=R^{\nset r}$. The identity matrix in
$\Mat DDR$ is $1_D$ or $1$, and $1_d=1_{\nset d}$. The Kronecker product of $A\in\Mat\alpha\beta R$
and $A'\in\Mat{\alpha'}{\beta'}R$ is the matrix $A\otimes A'\in\Mat{(\alpha\times\alpha')}{(\beta\times\beta')}R$
with entries $(A\otimes A')_{(i,i'),(j,j')}=A_{ij}A'_{i'j'}$. For a field $K$, the rank $\rk A$ of
$A\in\Mat\alpha\beta K$ is the dimension of the subspace of $K^{\alpha}$ spanned by the columns of
$A$. For a field $k$ and vector spaces $L$ and $M$ over $k$, $\Hom_k(L,M)$ is the vector space of
$k$-linear maps $L\to M$, and the rank $\rk f$ of $f\in\Hom_k(L,M)$ is the dimension of its image,
a cardinal number; for $r\in\N$, $\rk f\le r$ is an inequality of cardinal numbers. For a map $F$
from $\N$ or from an additive group to an additive group, its \emph{defect} is
$\dfc Fa{a'}=F(a+a')-F(a)-F(a')$; for $r\in\N$, a map $F$ with values in $\Hom_k(L,M)$ or in
$\Mat\alpha\beta K$ whose defects all have rank at most $r$ is called \emph{near-additive} (with bound $r$).

For $d\in\N$, $\Unit d$ is the group of unitary matrices in $\Mat dd\C$, that is, of the
$U\in\Mat dd\C$ with $U^*U=UU^*=1_d$, where $U^*$ is the conjugate transpose of $U$. We write
$\iu$ for the imaginary unit and $e^{z}$ for the complex exponential of $z\in\C$.

\subsection{Graphs and incidence matrices}\label{sec:graphs}

\begin{definition}\label{def:graph}
Let $n,k\in\N$. A \emph{graph} $B$ with vertex set $V=\nset n$ and edge set $E=\nset k$ is a pair
of maps $t,h\colon E\to V$; the edge $e$ has \emph{tail} $t(e)$ and \emph{head} $h(e)$. The edge
$e$ is \emph{incident} to the vertex $v$ if $t(e)=v$ or $h(e)=v$, and $e$ \emph{joins} the vertices
$v$ and $w$ if $(t(e),h(e))=(v,w)$ or $(t(e),h(e))=(w,v)$. The \emph{incidence matrix} of $(t,h)$ is
$\Inc th\in\Mat VE\Z$ with
\[
\Inc th(v,e)=\ind{h(e)=v}-\ind{t(e)=v},
\]
and its entry $\sgn ve=\Inc th(v,e)\in\{-1,0,1\}$ is the \emph{incidence sign} of $v$ and $e$. The
\emph{degree} of a vertex $v$ is the number $\dg th(v)=\card{\{e\in E : t(e)=v\text{ or }h(e)=v\}}$
of edges incident to $v$.
\end{definition}

Every column of an incidence matrix sums to $0$, and $\Inc th(v,e)=0$ when $e$ is not incident to
$v$; equivalently, $\Inc th(v,e)\ne0$ implies that $e$ is incident to $v$. If $t(e')\ne h(e')$ for
every edge $e'$ and $e$ is incident to $v$, then $\Inc th(v,e)\ne0$ and $\Inc th(v,e)^2=1$, so that
$\Inc th(v,e)=\pm1$. Joining is symmetric, and an edge incident to $v$ joins $v$ and some vertex. If
$t(e')\ne h(e')$ for every edge $e'$, the two vertices joined by an edge are distinct; in a simple
graph (\cref{def:simple}) at most one edge joins two given vertices; and if $v\ne w$, $w\ne u$ and an
edge joins $v$ and $w$ as well as $w$ and $u$, then $v=u$.

\begin{definition}\label{def:simple}
Let $B=(t,h)$ be a graph with vertex set $V$ and edge set $E$.
\begin{enumerate}[label=(\alph*)]
\item The graph is \emph{simple} if $t(e)\ne h(e)$ for every edge $e$, and $e=f$ for all edges $e,f$
with $(t(e),h(e))=(t(f),h(f))$ or $(t(e),h(e))=(h(f),t(f))$.
\item Vertices $u$ and $v$ are \emph{adjacent}, written $u\adj thv$, if some edge $e$ has
$(t(e),h(e))=(u,v)$ or $(t(e),h(e))=(v,u)$.
\item The graph is \emph{triangle-free} if there are no vertices $u,v,w$, not necessarily distinct,
with $u\adj thv$, $v\adj thw$ and $w\adj thu$.
\item An \emph{admissible graph} with $n$ vertices and $k$ edges is a simple triangle-free graph
$B=(t,h)$ with vertex set $\nset n$ and edge set $\nset k$ and with $\dg th(v)\ge3$ for every
vertex $v$. In particular $t(e)\ne h(e)$ for every edge $e$ of an admissible graph.
\end{enumerate}
\end{definition}

\subsection{Prisms}\label{sec:prisms}

Let $B=(t,h)$ be a graph with vertex set $V$ and edge set $E$. The prism over $B$ has the vertex
set $\pr V=V\times\{-,+\}$, whose elements $\vlo v$ and $\vhi v$ ($v\in V$) are the \emph{bottom}
and the \emph{top} copy of $v$, and the edge set $\pr E=(E\times\{-,+\})\cup\{\evert v:v\in V\}$,
which consists of three kinds of edges: the \emph{bottom} copy $\elo e$ and the \emph{top} copy
$\ehi e$ of each $e\in E$, and the \emph{vertical} edge $\evert v$ at each $v\in V$. We list $\pr V$ as $\nset{n+n}$ and $\pr E$
as $\nset{k+k+n}$ by $\vlo v=v$, $\vhi v=n+v$, $\elo e=e$, $\ehi e=k+e$ and $\evert v=2k+v$; with
this the prism is a graph in the sense of \cref{def:graph}, its incidence matrices lie in
$\Mat{(n+n)}{(k+k+n)}\Z$, and its incidence systems are systems in the sense of \cref{sec:solutions}.

\begin{definition}\label{def:prism}
Let $B=(t,h)$ be a graph with vertex set $V$ and edge set $E$. Its \emph{prism} is the graph
$\pr t,\pr h\colon\pr E\to\pr V$ with
\[
\begin{gathered}
\pr t(\elo e)=\vlo{t(e)},\quad \pr t(\ehi e)=\vhi{t(e)},\quad \pr t(\evert v)=\vlo v,\\
\pr h(\elo e)=\vlo{h(e)},\quad \pr h(\ehi e)=\vhi{h(e)},\quad \pr h(\evert v)=\vhi v
\end{gathered}
\]
for $e\in E$ and $v\in V$. An \emph{orientation} of the prism is a family of signs
$\sigma=(\sigma_g)_{g\in\pr E}$ with $\sigma_g\in\{+1,-1\}$; the edges $g$ with $\sigma_g=-1$ are
reversed. The incidence matrix of the prism with orientation $\sigma$ is
\[
\PInc th\sigma=\Inc{t^\sigma}{h^\sigma}\in\Mat{\pr V}{\pr E}\Z,\qquad
t^\sigma(g)=\begin{cases}\pr h(g)&\text{if }\sigma_g=-1,\\ \pr t(g)&\text{if }\sigma_g=+1,\end{cases}\quad
h^\sigma(g)=\begin{cases}\pr t(g)&\text{if }\sigma_g=-1,\\ \pr h(g)&\text{if }\sigma_g=+1.\end{cases}
\]
For the orientation $\sigma$ with $\sigma_g=+1$ for all $g$ we write $\Pstd th=\PInc th\sigma$; this
is the incidence matrix $\Inc{\pr t}{\pr h}$ of the prism.
\end{definition}

\begin{definition}\label{def:petersen}
The \emph{Petersen graph} is the graph $\tP,\hP\colon\nset{15}\to\nset{10}$ whose edges
$e\in\nset{15}$ have the tails and heads
\[
\begin{array}{c|ccccccccccccccc}
e&0&1&2&3&4&5&6&7&8&9&10&11&12&13&14\\\hline
\tP(e)&0&0&0&1&1&1&2&2&2&3&3&3&4&5&6\\
\hP(e)&7&8&9&5&6&9&4&6&8&4&5&7&9&8&7
\end{array}
\]
\end{definition}

\subsection{Group solutions and operator solutions}\label{sec:solutions}

Let $m,r,c\in\N$, $A\in\Mat rc\Z$ and $b\in\Z^r$. The system $Ax=b$ modulo $m$ has the rows
$i\in\nset r$ and the variables $j\in\nset c$, and a \emph{solution} of it in $\Zm m$ is an
$x\in(\Zm m)^c$ with $\sum_{j\in\nset c}A_{ij}x_j=b_i$ in $\Zm m$ for every $i\in\nset r$. For a
graph, the \emph{incidence system} with right-hand side $b$ is the system with the incidence matrix
of the graph as $A$.

\begin{definition}\label{def:groupsolution}
Let $m,r,c\in\N$, $A\in\Mat rc\Z$, $b\in\Z^r$, $G$ a group, $x\colon\nset c\to G$ and $J\in G$. The
pair $(x,J)$ is a \emph{group solution} modulo $m$ of the system $Ax=b$ in $G$ if
\begin{enumerate}[label=(\roman*)]
\item $x_j^m=1$ for every $j\in\nset c$;
\item $x_jJ=Jx_j$ for every $j\in\nset c$;
\item $x_jx_l=x_lx_j$ for all $i\in\nset r$ and $j,l\in\nset c$ with $A_{ij}\ne0$ and $A_{il}\ne0$;
\item $\oprod_{j\in\nset c}x_j^{A_{ij}}=J^{b_i}$ for every $i\in\nset r$.
\end{enumerate}
\end{definition}

Neither $J^m=1$ nor that $J$ commutes with every element of $G$ is required; in
\cref{thm:prism} the group $G$ is finite and $J$ is central in $G$ of order $m$.

\begin{definition}\label{def:unitarysolution}
Let $m,r,c,d\in\N$, $A\in\Mat rc\Z$, $b\in\Z^r$ and $X\colon\nset c\to\Unit d$. The family $X$ is a
\emph{unitary solution} modulo $m$ of dimension $d$ of the system $Ax=b$ if
\begin{enumerate}[label=(\roman*)]
\item $X_j^m=1$ for every $j\in\nset c$;
\item $X_jX_l=X_lX_j$ for all $i\in\nset r$ and $j,l\in\nset c$ with $A_{ij}\ne0$ and $A_{il}\ne0$;
\item $\oprod_{j\in\nset c}X_j^{A_{ij}}=e^{2\pi\iu b_i/m}\,1_d$ for every $i\in\nset r$, the product
taken in $\Unit d$,
\end{enumerate}
where $b_i/m$ is read as $0$ if $m=0$. A \emph{finite-dimensional operator solution} modulo $m$ of
$Ax=b$ is a unitary solution modulo $m$ of some dimension $d\ge1$.
\end{definition}

For $m\ge2$ this is the notion of finite-dimensional operator solution of Slofstra and Zhang with
$p=m$ \cite[Definition~1.1, p.~1]{SlofstraZhang2026}: commutation is asked only for variables that
occur together in a row, which for an incidence system of a graph without loops are the edges at a
common vertex, and
$X_j^m=1$ asks that the order of $X_j$ divide $m$.

\subsection{The shift}\label{sec:shift}

\begin{definition}\label{def:shift}
Let $D$ be a set and $m\in\N$. The homomorphism $\shH Dm$ from $\Zm m$ to $\Sym(D\times\Zm m)$ is
given by
\[
\shH Dm(a)(q,z)=(q,z+a)\qquad(a,z\in\Zm m,\ q\in D),
\]
and the \emph{shift} is the permutation $\sh Dm=\shH Dm(1)$ of $D\times\Zm m$.
\end{definition}

\subsection{Classical solutions}\label{sec:defs-classical}

A graph $(t,h)$ with vertex set $V$ is \emph{connected} if any two vertices $u,v\in V$ are joined by
a sequence $u=v_0,v_1,\dots,v_\ell=v$ of vertices, $\ell\ge0$, with $v_{i-1}\adj thv_i$ for
$1\le i\le\ell$. For connected graphs and their prisms the converse of the classical obstruction
(\cref{lem:obstruction} in \cref{sec:unitary-petersen}) holds.

\begin{proposition}\label{cor:classical}
Let $B=(t,h)$ be a connected graph with vertex set $V=\nset n$ and edge set $E=\nset k$, and let
$m\in\N$.
\begin{enumerate}[label=(\alph*)]
\item For every $b\in\Z^V$, the system $\Inc thx=b$ has a solution in $\Zm m$ if and only if $m$
divides $\sum_{v\in V}b_v$ in $\Z$.
\item For every orientation $\sigma$ of the prism over $B$ and every $b\in\Z^{\pr V}$, the system
$\PInc th\sigma x=b$ has a solution in $\Zm m$ if and only if $m$ divides $\sum_{v\in\pr V}b_v$ in
$\Z$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) If $x$ is a solution, summing the equations over $v$ gives $\sum_vb_v=0$ in $\Zm m$, since every
column of an incidence matrix sums to $0$ (\cref{sec:graphs}). Conversely let $m\mid\sum_vb_v$. If
$V$ is empty, the system has no equations and there is nothing to prove; otherwise fix $o\in V$. For every $v\in V$ choose a sequence from $o$ to $v$ as above and, for each step, an
edge joining $v_{i-1}$ and $v_i$, and let $p_v\in\Z^E$ be the sum over the steps of $+1$ at the
chosen edge if it runs from $v_{i-1}$ to $v_i$ and $-1$ there otherwise; then
$\sum_e\Inc th(w,e)p_v(e)=\ind{w=v}-\ind{w=o}$ for every $w\in V$. The vector $x=\sum_vb_vp_v$, read
in $\Zm m$, satisfies $\sum_e\Inc th(w,e)x_e=b_w-\ind{w=o}\sum_vb_v=b_w$ in $\Zm m$.

(b) By \cref{def:prism}, $\PInc th\sigma=\Inc{t^\sigma}{h^\sigma}$, and reversing edges does not
change adjacency. The prism is connected: two bottom copies are joined through bottom edges along a
sequence in $B$, two top copies likewise, and $\vlo v\adj{\pr t}{\pr h}\vhi v$ through $\evert v$.
So (b) is (a) for the graph $(t^\sigma,h^\sigma)$.
\end{proof}

\section{Group solutions on prisms}\label{sec:groupsol}

This section reduces a group solution of the incidence system of a prism to three families of
group elements, one for the bottom edges, one for the top edges and one for the vertical edges
(\cref{prop:assemble}); this is the starting point of \cref{sec:reduction}.
\Cref{lem:functorial}(c) together with \cref{lem:prismmatrix}(e) passes from the standard
orientation of a prism to an arbitrary one, and \cref{lem:functorial}(a),(b) transport group
solutions along homomorphisms; both are used in \cref{sec:glued,sec:unitary}.

\subsection{Homomorphisms and reorientation}\label{sec:groupsol-products}

\begin{lemma}\label{lem:functorial}
Let $m,r,c\in\N$, $A\in\Mat rc\Z$, $b\in\Z^r$, let $G$ be a group, $x\colon\nset c\to G$ and
$J\in G$.
\begin{enumerate}[label=(\alph*)]
\item If $(x,J)$ is a group solution modulo $m$ of $Ax=b$ in $G$ and $\psi\colon G\to H$ is a
homomorphism of groups, then $\bigl((\psi(x_j))_{j\in\nset c},\psi(J)\bigr)$ is a group solution
modulo $m$ of $Ax=b$ in $H$.
\item Let $H$ be a group, $\psi\colon H\to G$ an injective homomorphism, $y\colon\nset c\to H$ and
$K\in H$. If $\bigl((\psi(y_j))_{j\in\nset c},\psi(K)\bigr)$ is a group solution modulo $m$ of
$Ax=b$ in $G$, then $(y,K)$ is a group solution modulo $m$ of $Ax=b$ in $H$.
\item Let $(\sigma_j)_{j\in\nset c}$ be a family of signs $\sigma_j\in\{+1,-1\}$, and define
$A^\sigma\in\Mat rc\Z$ and $x^\sigma\colon\nset c\to G$ by $A^\sigma_{ij}=\sigma_jA_{ij}$ and
$x^\sigma_j=x_j^{\sigma_j}$. If $(x,J)$ is a group solution modulo $m$ of $Ax=b$ in $G$, then
$(x^\sigma,J)$ is a group solution modulo $m$ of $A^\sigma x=b$ in $G$.
\end{enumerate}
\end{lemma}

\begin{proof}
In (a) the four conditions of \cref{def:groupsolution} are carried forward by $\psi$, and in (b)
they are carried back by the injectivity of $\psi$: this is clear for powers and commutation, and
for the row products it follows since a homomorphism maps an ordered product of integer powers to
the ordered product of the images. In (c), $x_j^{\sigma_j}$ has $m$-th power $1$ and commutes with
$J$ when $x_j$ does, $A^\sigma_{ij}\ne0$ exactly when $A_{ij}\ne0$, inverses of commuting elements
commute, and $(x_j^{\sigma_j})^{\sigma_jA_{ij}}=x_j^{A_{ij}}$, so the row products for
$(x^\sigma,A^\sigma)$ coincide factor by factor with those for $(x,A)$.
\end{proof}

\subsection{The incidence matrix of a prism}\label{sec:groupsol-incidence}

From here on the vertices of a prism are ordered as the bottom vertices $\vlo v$ followed by the
top vertices $\vhi v$, and its edges as the bottom edges $\elo e$, the top edges $\ehi e$ and the
vertical edges $\evert v$, each kind in the order of $V$ or of $E$. This identifies $\pr V$ with
$\nset{n+n}$ and $\pr E$ with $\nset{k+k+n}$, so that \cref{def:graph,def:groupsolution} apply to
prisms, and ordered products over $\pr E$ are taken in this order.

\begin{lemma}\label{lem:prismmatrix}
Let $t,h\colon E\to V$ be a graph with vertex set $V=\nset n$ and edge set $E=\nset k$, let
$I=\Inc th$ and $P=\Pstd th$.
\begin{enumerate}[label=(\alph*)]
\item For all $u,v\in V$, the two vertical entries are $P(\vlo u,\evert v)=-\ind{v=u}$ and
$P(\vhi u,\evert v)=\ind{v=u}$. For all $u\in V$ and $e\in E$, the four horizontal entries are
\[
P(\vlo u,\elo e)=\sgn ue,\qquad P(\vlo u,\ehi e)=0,\qquad P(\vhi u,\elo e)=0,\qquad
P(\vhi u,\ehi e)=\sgn ue.
\]
In block form, with $1_V$ the identity matrix of size $n$,
\[
P=\begin{pmatrix}I&0&-1_V\\0&I&1_V\end{pmatrix}.
\]
\item Let $u\in V$ and $g\in\pr E$. If $g$ is incident to $\vlo u$ in the prism $(\pr t,\pr h)$,
then $g=\elo e$ for some $e\in E$ incident to $u$, or $g=\evert u$. If $g$ is incident to
$\vhi u$ in the prism, then $g=\ehi e$ for some $e\in E$ incident to $u$, or $g=\evert u$.
\item If $t(e)\ne h(e)$ for every $e\in E$, then $\pr t(g)\ne\pr h(g)$ for every $g\in\pr E$.
\item Let $G$ be a group, $X\colon\pr E\to G$ and $u\in V$. Then
\[
\oprod_{g\in\pr E}X_g^{P(\vlo u,g)}=\Bigl(\oprod_{e\in E}X_{\elo e}^{\sgn ue}\Bigr)X_{\evert u}^{-1},\qquad
\oprod_{g\in\pr E}X_g^{P(\vhi u,g)}=\Bigl(\oprod_{e\in E}X_{\ehi e}^{\sgn ue}\Bigr)X_{\evert u}.
\]
\item $P=\Inc{\pr t}{\pr h}$, and for every orientation $\sigma$ of the prism, every $i\in\pr V$
and every $g\in\pr E$, $\PInc th\sigma(i,g)=\sigma_gP(i,g)$.
\end{enumerate}
\end{lemma}

\begin{proof}
By \cref{def:prism}, $P=\Inc{\pr t}{\pr h}$, so $P(i,g)=\ind{\pr h(g)=i}-\ind{\pr t(g)=i}$. The
ends of $\elo e$ are $\vlo{t(e)}$ and $\vlo{h(e)}$, those of $\ehi e$ are $\vhi{t(e)}$ and
$\vhi{h(e)}$, and $\evert v$ runs from $\vlo v$ to $\vhi v$. Reading off these ends gives the six
entries of (a), the incident edges of (b), and (c), since $\vlo v\ne\vhi v$. For (d), split the
ordered product over $\pr E$ into the products over the bottom, the top and the vertical edges. For
the row $\vlo u$, (a) shows that every factor of the second product is $1$ and that in the third
product every factor except that of $\evert u$ is $1$; a product over distinct indices in which all
factors but one are $1$ equals that factor, which gives the first identity. The row $\vhi u$ is
treated in the same way, with the roles of the first two products exchanged. For (e), an edge $g$
with $\sigma_g=-1$ has its tail and head exchanged, which changes the sign of its column, and an
edge with $\sigma_g=+1$ keeps them.
\end{proof}

\subsection{Assembling a group solution of a prism}\label{sec:groupsol-assemble}

The following proposition reduces a group solution of the incidence system of the prism with the
standard orientation to three families of elements, their local commutations and two equations at
each vertex of the base graph. It makes no assumption on the graph.

\begin{proposition}\label{prop:assemble}
Let $t,h\colon E\to V$ be a graph with vertex set $V=\nset n$ and edge set $E=\nset k$, let $G$ be
a group, $m\in\N$, $b\in\Z^{\pr V}$, $J\in G$, $A,B\colon E\to G$ and $C\colon V\to G$. Assume that
\begin{enumerate}[label=(\roman*)]
\item for every $e\in E$, $A_e^m=B_e^m=1$, and for every $v\in V$, $C_v^m=1$;
\item every $A_e$ and $B_e$ commutes with $J$, and every $C_v$ commutes with $J$;
\item for all $v\in V$ and $e,f\in E$ such that $e$ and $f$ are incident to $v$, $A_e$ commutes
with $A_f$ and $B_e$ commutes with $B_f$;
\item for all $v\in V$ and $e\in E$ such that $e$ is incident to $v$, $A_e$ and $B_e$ commute with
$C_v$;
\item for every $v\in V$,
\[
\Bigl(\oprod_{e\in E}A_e^{\sgn ve}\Bigr)C_v^{-1}=J^{b(\vlo v)},\qquad
\Bigl(\oprod_{e\in E}B_e^{\sgn ve}\Bigr)C_v=J^{b(\vhi v)}.
\]
\end{enumerate}
Let $X\colon\pr E\to G$ be given by $X_{\elo e}=A_e$, $X_{\ehi e}=B_e$ and $X_{\evert v}=C_v$.
Then $(X,J)$ is a group solution modulo $m$ of $\Pstd thx=b$ in $G$.
\end{proposition}

\begin{proof}
Write $P=\Pstd th$. Conditions (i) and (ii) of \cref{def:groupsolution} hold for each kind of edge
by hypotheses (i) and (ii). For condition (iii), let $P(i,g)\ne0$ and $P(i,g')\ne0$. Since
$P=\Inc{\pr t}{\pr h}$ and $\Inc{\pr t}{\pr h}(i,g)=0$ when $g$ is not incident to $i$
(\cref{sec:graphs}), the edges $g$ and $g'$ are incident to $i$ in the prism. If $i=\vlo u$, then by
\cref{lem:prismmatrix}(b) each of $X_g$ and $X_{g'}$ is $A_e$ for an edge $e$ incident to $u$ or
equals $C_u$, and any two such elements commute: $A_e$ and $A_f$ by hypothesis (iii), $A_e$ and
$C_u$ by hypothesis (iv), and $C_u$ with itself trivially; if $i=\vhi u$, the
same holds with $B_e$ in place of $A_e$. Condition (iv) at the rows $\vlo u$ and $\vhi u$ is
hypothesis (v), by \cref{lem:prismmatrix}(d).
\end{proof}

\section{The two permutation actions}\label{sec:reduction}

This section constructs group solutions of the incidence system of a prism from data on one group
$Q$: for a positive modulus $m$, elements $A_e\in Q$ of order dividing $m$ for the edges $e$ of the
base graph that commute at each vertex, and a function $\ococ\colon Q\to\Zm m$. The solution lives
in the group of permutations of $Q\times\Zm m$, with the shift as the element $J$. The bottom edges
act by left multiplication $\Lp(A_e)$, and the vertical edge at $v$ by $\Lp(\rowp v)J^{-b(\vlo v)}$,
where $\rowp v$ is the signed product of the $A_e$ around $v$; with these choices the rows at the
bottom copies hold. The rows at the top copies hold if the top edges act through a second
homomorphism $\Rp\ococ$ of $Q$, commuting with $J$, whose ratio to the first on each row product is
a prescribed central translation, $\Rp\ococ(\rowp v)^{-1}\Lp(\rowp v)=J^{b(\vlo v)+b(\vhi v)}$. We
construct an orbit-coordinate function $\ococ$ whose increments under the row products $\rowp v$ are
prescribed. The associated difference $\ococ(q)-\ococ(gq)$ defines the twist in the permutation
action $\Rp\ococ$ (\cref{def:leftright,prop:reduction}). Such a function exists when $Q$ is a group
of permutations of a set $Y$ that commutes with a free action $S$ of $\Zm m$ on $Y$ and each row
product $\rowp v$ maps a base point $y_0$ to $S\bigl(b(\vlo v)+b(\vhi v)\bigr)y_0$
(\cref{lem:cocycle}(d)). In \cref{sec:glued} both results are applied to a group $Q$ of permutations
of the glued space. We begin with the powers of the shift, which are used here and in
\cref{sec:unitary,sec:rank,sec:integers}.

\subsection{Powers and the shift}\label{sec:reduction-shift}

\begin{lemma}\label{lem:shiftpow}
\leavevmode
\begin{enumerate}[label=(\alph*)]
\item Let $M$ be a monoid, $m\in\N$ with $m\ge1$, and $x\in M$ with $x^m=1$. Then
$x^{\val(a+a')}=x^{\val a}x^{\val a'}$ for all $a,a'\in\Zm m$.
\item Let $M$ be a monoid, $m\in\N$, and $x\in M$ with $x^m=1$. Then
$x^{\val(aa')}=\bigl(x^{\val a'}\bigr)^{\val a}$ for all $a,a'\in\Zm m$.
\item Let $D$ be a set and $m\in\N$. Then $\sh Dm^i=\shH Dm(i)$ for every $i\in\Z$, in particular
for every $i\in\N$, and $\sh Dm^m=1$.
\end{enumerate}
\end{lemma}

\begin{proof}
If $x^m=1$, then $x^N=x^{N\bmod m}$ for every $N\in\N$; (a) and (b) follow, since
$\val(a+a')=(\val a+\val a')\bmod m$ for $m\ge1$ and $\val(aa')=(\val a\cdot\val a')\bmod m$.
(c) holds because $\shH Dm$ is a homomorphism from $\Zm m$ with $\shH Dm(1)=\sh Dm$, and $m=0$ in
$\Zm m$.
\end{proof}

\subsection{Left and twisted left multiplication}\label{sec:reduction-left}

\begin{definition}\label{def:leftright}
Let $Q$ be a group, $m\in\N$ and $\ococ\colon Q\to\Zm m$ a function. For $g\in Q$ the permutations
$\Lp(g)$ and $\Rp\ococ(g)$ of $Q\times\Zm m$ are
\[
\Lp(g)(p,z)=(gp,z),\qquad \Rp\ococ(g)(p,z)=\bigl(gp,\;z+\ococ(p)-\ococ(gp)\bigr)\qquad(p\in Q,\ z\in\Zm m).
\]
Their inverses are given by the same formulas with $g^{-1}$ in place of $g$, and
$\Lp,\Rp\ococ\colon Q\to\Sym(Q\times\Zm m)$ are homomorphisms of groups, since the increments
$\ococ(p)-\ococ(g'p)$ and $\ococ(g'p)-\ococ(gg'p)$ add up to $\ococ(p)-\ococ(gg'p)$.
\end{definition}

\begin{lemma}\label{lem:leftright}
Let $Q$ be a group, $m\in\N$ and $\ococ\colon Q\to\Zm m$ a function.
\begin{enumerate}[label=(\alph*)]
\item For all $g\in Q$ and $a\in\Zm m$, $\Rp\ococ(g)$ commutes with $\shH Qm(a)$.
\item Let $g\in Q$ and $a\in\Zm m$ with $\ococ(gq)=a+\ococ(q)$ for every $q\in Q$. Then
$\Lp(g)=\Rp\ococ(g)\,\shH Qm(a)$.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $(p,z)\in Q\times\Zm m$. (a) Both $\Rp\ococ(g)\shH Qm(a)$ and $\shH Qm(a)\Rp\ococ(g)$ send
$(p,z)$ to $\bigl(gp,z+a+\ococ(p)-\ococ(gp)\bigr)$. (b) By the hypothesis with $q=p$, this point is
$\bigl(gp,z+a+\ococ(p)-a-\ococ(p)\bigr)=(gp,z)=\Lp(g)(p,z)$.
\end{proof}

\subsection{The reduction}\label{sec:reduction-prism}

\begin{definition}\label{def:rowproduct}
Let $n,k\in\N$, let $B$ be a graph with vertex set $V=\nset n$, edge set $E=\nset k$ and tail and
head maps $t,h\colon E\to V$, let $Q$ be a group and $A\colon E\to Q$. For $v\in V$ the
\emph{row product} of $A$ at $v$ is
\[
\rowp v=\oprod_{e\in E}A_e^{\sgn ve}\in Q.
\]
\end{definition}

\begin{proposition}\label{prop:reduction}
Let $n,k\in\N$, let $B$ be a graph with vertex set $V=\nset n$, edge set $E=\nset k$ and tail and
head maps $t,h\colon E\to V$. Let $Q$ be a group, $m\in\N$,
$\ococ\colon Q\to\Zm m$ a function and $A\colon E\to Q$ such that $A_e^m=1$ for every $e\in E$
and $A_e$ commutes with $A_f$ for all $v\in V$ and $e,f\in E$ such that $e$ and $f$ are incident to
$v$. Let $b\in\Z^{\pr V}$, let $\rowp v$ be the row products of $A$ (\cref{def:rowproduct}), and
assume that
\[
\ococ(\rowp vq)=\bigl(b(\vlo v)+b(\vhi v)\bigr)+\ococ(q)\quad\text{in }\Zm m\qquad\text{for all }v\in V\text{ and }q\in Q.
\]
Let $J=\sh Qm$ and let $X\colon\pr E\to\Sym(Q\times\Zm m)$ be given by
\[
X_{\elo e}=\Lp(A_e),\qquad X_{\ehi e}=\Rp\ococ\bigl(A_e^{-1}\bigr),\qquad X_{\evert v}=\Lp(\rowp v)\,J^{-b(\vlo v)}
\]
for $e\in E$ and $v\in V$. Then $(X,J)$ is a group solution modulo $m$ of $\Pstd thx=b$ in
$\Sym(Q\times\Zm m)$.
\end{proposition}

\begin{proof}
For $v\in V$ write $c_v=b(\vlo v)+b(\vhi v)\in\Z$ and $C_v=X_{\evert v}$.

Facts in $Q$. Fix $v\in V$. Since $\sgn ve=0$ when $e$ is not incident to $v$ (\cref{sec:graphs}),
the factors $A_e^{\sgn ve}$ ($e\in E$) commute pairwise, their $m$-th powers are
$(A_e^m)^{\sgn ve}=1$, and every $A_e$ with $e$ incident to $v$ commutes with each of them. A
product of pairwise commuting elements whose $m$-th powers are $1$ has $m$-th power $1$, so
$\rowp v^m=1$; an element that commutes with every factor commutes with the product, so $A_e$ and
$A_e^{-1}$ commute with $\rowp v$ for every $e$ incident to $v$.

Facts on permutations. For every $g\in Q$, $\Lp(g)$ commutes with $J$, since $\Lp(g)J$ and
$J\Lp(g)$ both send $(p,z)$ to $(gp,z+1)$, and $\Rp\ococ(g)$ commutes with every $\shH Qm(a)$
(\cref{lem:leftright}(a)), hence with every power $J^z=\shH Qm(z)$ (\cref{lem:shiftpow}(c)); in
particular $J^m=1$. The hypothesis on $\ococ$ is the hypothesis of \cref{lem:leftright}(b) for
$g=\rowp v$ and $a=c_v$, so $\Lp(\rowp v)=\Rp\ococ(\rowp v)J^{c_v}$, and the vertical permutation
has the two expressions
\[
C_v=\Lp(\rowp v)\,J^{-b(\vlo v)}=\Rp\ococ(\rowp v)\,J^{b(\vhi v)}.
\]

We verify the hypotheses of \cref{prop:assemble} in $\Sym(Q\times\Zm m)$ with this $J$ and with
$\Lp(A_e)$, $\Rp\ococ(A_e^{-1})$ and $C_v$ in the roles of the bottom, top and vertical elements.

Orders: $\Lp(A_e)^m=\Lp(A_e^m)=1$ and $\Rp\ococ(A_e^{-1})^m=\Rp\ococ\bigl((A_e^m)^{-1}\bigr)=1$;
since $\Lp(\rowp v)$ commutes with $J$, $C_v^m=\Lp(\rowp v^m)\,(J^m)^{-b(\vlo v)}=1$.

Commutation with $J$: for $\Lp(A_e)$ and $\Rp\ococ(A_e^{-1})$ by the facts on permutations, and for
$C_v$ by its first expression.

Local commutations: if $e$ and $f$ are incident to $v$, then $A_e$ and $A_f$ commute, hence so do
$A_e^{-1}$ and $A_f^{-1}$, and so do their images under the homomorphisms $\Lp$ and $\Rp\ococ$. If
$e$ is incident to $v$, then $\Lp(A_e)$ commutes with $\Lp(\rowp v)$ and with $J$, hence with
$C_v$ by the first expression; and $\Rp\ococ(A_e^{-1})$ commutes with $\Rp\ococ(\rowp v)$ and with
the powers of $J$, hence with $C_v$ by the second expression.

Rows: a homomorphism maps an ordered product of integer powers to the product of the images, so
$\oprod_e\Lp(A_e)^{\sgn ve}=\Lp(\rowp v)$, and the first expression gives
$\Lp(\rowp v)\,C_v^{-1}=J^{b(\vlo v)}$. For pairwise commuting factors the product of the inverses
is the inverse of the product, so
\[
\oprod_e\Rp\ococ(A_e^{-1})^{\sgn ve}=\Rp\ococ\Bigl(\oprod_e\bigl(A_e^{-1}\bigr)^{\sgn ve}\Bigr)=\Rp\ococ\bigl(\rowp v^{-1}\bigr),
\]
and the second expression gives $\Rp\ococ(\rowp v^{-1})\,C_v=J^{b(\vhi v)}$. Now
\cref{prop:assemble} gives the claim.
\end{proof}

Conversely, for the permutations $X$ of \cref{prop:reduction} the rows at the top copies force the
functional equation for $\ococ$.

\begin{corollary}\label{cor:reductionconverse}
Let $n,k\in\N$, let $B$ be a graph with vertex set $V=\nset n$, edge set $E=\nset k$ and tail and
head maps $t,h\colon E\to V$, $Q$ a group, $m\in\N$, $\ococ\colon Q\to\Zm m$ a function and
$A\colon E\to Q$ such that $A_e$ commutes with $A_f$ for all $v\in V$ and $e,f\in E$ such that $e$
and $f$ are incident to $v$. Let $b\in\Z^{\pr V}$, let $\rowp v$ be the row products of $A$, let
$J=\sh Qm$ and let $X$ be given by the formulas of \cref{prop:reduction}. If $(X,J)$ is a group
solution modulo $m$ of $\Pstd thx=b$ in $\Sym(Q\times\Zm m)$, then
$\ococ(\rowp vq)=\bigl(b(\vlo v)+b(\vhi v)\bigr)+\ococ(q)$ in $\Zm m$ for all $v\in V$ and
$q\in Q$.
\end{corollary}

\begin{proof}
The computation of $\oprod_eX_{\ehi e}^{\sgn ve}=\Rp\ococ(\rowp v^{-1})$ in the proof of
\cref{prop:reduction} uses only the commutation of the $A_e$. By condition
(iv) of \cref{def:groupsolution} at the row $\vhi v$ and \cref{lem:prismmatrix}(d), $\Rp\ococ(\rowp v^{-1})\Lp(\rowp v)J^{-b(\vlo v)}=J^{b(\vhi v)}$. Applying
both sides to $(q,0)$ and using \cref{def:leftright} and \cref{lem:shiftpow}(c) gives
$\bigl(q,\,-b(\vlo v)+\ococ(\rowp vq)-\ococ(q)\bigr)=\bigl(q,\,b(\vhi v)\bigr)$, and comparing the
second coordinates gives the claim.
\end{proof}

\subsection{Orbit coordinates}\label{sec:reduction-orbit}

The function $\ococ$ of \cref{prop:reduction} is produced by the following construction. Let $Y$ be
a set, $m\in\N$ and $S\colon\Zm m\to\Sym(Y)$ a homomorphism. The \emph{orbit} of $y\in Y$ is the set
$\{S(a)y:a\in\Zm m\}$; it contains $y=S(0)y$.

\begin{definition}\label{def:orbit}
Let $Y$ be a set, $m\in\N$ and $S\colon\Zm m\to\Sym(Y)$ a homomorphism. Fix a choice function
$\kappa$ that assigns to every nonempty subset $Z\subseteq Y$ an element $\kappa(Z)\in Z$.
\begin{enumerate}[label=(\alph*)]
\item For $y\in Y$ let $\orep(y)=\kappa(\{S(a)y:a\in\Zm m\})$. Then $S(a)y=\orep(y)$ for some
$a\in\Zm m$, and hence $S(a')\orep(y)=y$ for some $a'\in\Zm m$ (take $a'=-a$).
\item For $y\in Y$ let $\ocoord(y)\in\Zm m$ be an element, fixed by a choice, such that
$S(\ocoord(y))\orep(y)=y$.
\item A subgroup $Q$ of $\Sym(Y)$ \emph{commutes with} $S$ if $q$ commutes with $S(a)$ for all
$q\in Q$ and $a\in\Zm m$.
\item For a subgroup $Q$ of $\Sym(Y)$ and $y_0\in Y$, the \emph{orbit-coordinate function}
$\ococ\colon Q\to\Zm m$ of $y_0$ is $\ococ(q)=-\ocoord\bigl(q^{-1}y_0\bigr)$.
\end{enumerate}
\end{definition}

The action $S$ is \emph{free} if $S(a)y=S(a')y$ implies $a=a'$, for all $a,a'\in\Zm m$ and $y\in Y$.

\begin{lemma}\label{lem:cocycle}
Let $Y$ be a set, $m\in\N$, $S\colon\Zm m\to\Sym(Y)$ a homomorphism, and let $\orep$, $\ocoord$ be
as in \cref{def:orbit}.
\begin{enumerate}[label=(\alph*)]
\item $\orep(S(a)y)=\orep(y)$ for all $a\in\Zm m$ and $y\in Y$.
\item If $S$ is free, then $\ocoord(S(a)y)=a+\ocoord(y)$ for all $a\in\Zm m$ and $y\in Y$.
\item If a subgroup $Q$ of $\Sym(Y)$ commutes with $S$, then $q(S(a)y)=S(a)(qy)$ for all $q\in Q$,
$a\in\Zm m$ and $y\in Y$.
\item Let $Q$ be a subgroup of $\Sym(Y)$ that commutes with $S$, let $y_0\in Y$, let $\ococ$ be the
orbit-coordinate function of $y_0$ (\cref{def:orbit}(d)), and assume that $S$ is free. If $g,q\in Q$
and $a\in\Zm m$ satisfy $g(y_0)=S(a)y_0$, then $\ococ(gq)=a+\ococ(q)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The orbits of $S(a)y$ and of $y$ are the same set, since $S(a')S(a)y=S(a'+a)y$ and
$S(a')y=S(a'-a)S(a)y$; hence $\kappa$ takes the same value on them.

(b) By the choice of $\ocoord$ and by (a),
$S\bigl(\ocoord(S(a)y)\bigr)\orep(y)=S\bigl(\ocoord(S(a)y)\bigr)\orep(S(a)y)=S(a)y$, while
$S\bigl(a+\ocoord(y)\bigr)\orep(y)=S(a)S(\ocoord(y))\orep(y)=S(a)y$. Freeness at the point $\orep(y)$
gives $\ocoord(S(a)y)=a+\ocoord(y)$.

(c) Evaluate the identity $qS(a)=S(a)q$ at $y$.

(d) First, $g^{-1}y_0=S(-a)y_0$: by (c) and the hypothesis,
$g\bigl(S(-a)y_0\bigr)=S(-a)(gy_0)=S(-a)S(a)y_0=y_0$. Since $q^{-1}\in Q$, (c) gives
\[
(gq)^{-1}y_0=q^{-1}\bigl(g^{-1}y_0\bigr)=q^{-1}\bigl(S(-a)y_0\bigr)=S(-a)\bigl(q^{-1}y_0\bigr).
\]
By (b), $\ocoord\bigl((gq)^{-1}y_0\bigr)=-a+\ocoord\bigl(q^{-1}y_0\bigr)$, and negating gives
$\ococ(gq)=a+\ococ(q)$.
\end{proof}

\section{Glued charts and finite quotients}\label{sec:glued}

For $m\ge1$ and a nonempty admissible graph we construct a finite set with a free action of $\Zm m$
and a distinguished point, together with one permutation for each edge, such that permutations of
edges at a common vertex commute and the signed product of the permutations around a vertex moves the
distinguished point exactly as the action of the charge of that vertex does. Every vertex receives a
chart $\Zm m\times(\Zm m)^E$, and all charts share the level line of the points $(a,0)$. For each
edge $e$ joining $v$ and $w$ the two copies of the set $\{(a,0)+j\,\ev ve:a,j\in\Zm m\}$ in the
charts of $v$ and $w$ are identified, with both parameters: the point with parameters $a,j$ in the
chart of $v$ is identified with the point $(a,0)+j\,\ev we$ in the chart of $w$ (\cref{def:glued}).
\Cref{thm:permsolution} at the end of the section feeds these permutations into
\cref{prop:reduction}, with the orbit-coordinate function of the distinguished point (\cref{def:orbit}(d)), and obtains permutation solutions of
the incidence systems of all orientations of the prism. \Cref{sec:unitary} turns them into unitary
solutions.

Throughout this section, except in \cref{thm:permsolution}, we fix $n,k,m\in\N$, an admissible graph
$B$ with vertex set $V=\nset n$, edge set $E=\nset k$ and tail and head maps $t,h\colon E\to V$
(\cref{def:simple}), and a map $c\colon V\to\Zm m$, the \emph{charges} of the vertices. We write $I=\Inc th$ for its incidence matrix.
The objects defined below depend on $B$, $m$ and $c$, and this dependence is not shown in the
notation.

\subsection{Coordinates and edge vectors}\label{sec:glued-vectors}

\begin{definition}\label{def:edgevector}
The \emph{coordinate space} is $\Coord km=\Zm m\times(\Zm m)^E$, with componentwise addition and
multiplication by elements of $\Zm m$. Its points $(a,0)$ with $a\in\Zm m$, where $0$ is the zero map
$E\to\Zm m$, form the \emph{level line}. For $e\in E$ let $\delta_e\in(\Zm m)^E$ be given by
$\delta_e(g)=\ind{g=e}$.
\begin{enumerate}[label=(\alph*)]
\item For every vertex $v\in V$ some edge is incident to $v$, since $\dg th(v)\ge3$. For each $v$ we
fix such an edge $\be v$, the \emph{base edge} of $v$; thus $\be v$ is incident to $v$.
\item For $v\in V$ and $e\in E$ the incidence sign $\sgn ve=I(v,e)$ is read in $\Zm m$.
\item The \emph{edge vector} of $v\in V$ and $e\in E$ is the element of $\Coord km$
\[
\ev ve=\begin{cases}
\sgn v{\be v}\cdot\bigl(c_v,w_v\bigr)&\text{if }e=\be v,\\
(0,\delta_e)&\text{if }e\ne\be v,
\end{cases}
\qquad
w_v(g)=\begin{cases}0&\text{if }g=\be v,\\-\sgn vg&\text{if }g\ne\be v,\end{cases}
\]
where $c_v=c(v)$. The second case applies also to edges $e$ that are not incident to $v$.
\end{enumerate}
\end{definition}

\begin{lemma}\label{lem:edgevector}
Let $v\in V$.
\begin{enumerate}[label=(\alph*)]
\item If $e\in E$ is incident to $v$, then $\sgn ve\,\sgn ve=1$.
\item If $e\ne\be v$, then the first coordinate of $\ev ve$ is $0$, and the second coordinate of
$\ev ve$ takes the value $\ind{g=e}$ at every $g\in E$.
\item The first coordinate of $\ev v{\be v}$ is $\sgn v{\be v}\,c_v$, and the second coordinate of
$\ev v{\be v}$ takes at $g\in E$ the value $0$ if $g=\be v$ and $-\sgn v{\be v}\,\sgn vg$ if
$g\ne\be v$.
\item $\sum_{e\in E}\sgn ve\,\ev ve=(c_v,0)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Since $B$ has no loops, $I(v,e)=\pm1$ when $e$ is incident to $v$ (\cref{sec:graphs}), so
$\sgn ve\,\sgn ve=1$. Parts (b) and (c) are the two cases of \cref{def:edgevector}(c), the second
written out coordinatewise.

(d) Write $\theta=\sgn v{\be v}$, so that $\theta\theta=1$ by (a). Split the
sum into the term $e=\be v$ and the terms $e\ne\be v$. In the first coordinate, the term $e=\be v$ is
$\theta\,\theta c_v=c_v$ by (c), and every other term is $0$ by (b). In the second
coordinate at $g\in E$, the term $e=\be v$ is $0$ if $g=\be v$ and
$\theta\cdot(-\theta\,\sgn vg)=-\sgn vg$ if $g\ne\be v$, by (c); by (b) the other
terms add up to $\sum_{e\ne\be v}\sgn ve\ind{g=e}$, which is $0$ if $g=\be v$ and $\sgn vg$ if
$g\ne\be v$. In both cases the second coordinate of the sum is $0$ at $g$.
\end{proof}

The next lemma says that the lines through the level line in the directions of the edge vectors at
a vertex are in general position: each meets the level line in one point, and two of them for
distinct edges meet only on the level line. Part (b), which (c) and (e) use, is where the
hypothesis that every vertex has degree at least $3$ enters.

\begin{lemma}\label{lem:generalposition}
Let $v\in V$, $e,f\in E$ and $a,a',j,j'\in\Zm m$.
\begin{enumerate}[label=(\alph*)]
\item For all $(\alpha,w),(\alpha',w')\in\Coord km$: if
$(a,0)+j(\alpha,w)=(a',0)+j'(\alpha',w')$, then $a+j\alpha=a'+j'\alpha'$ and $jw(g)=j'w'(g)$ for
every $g\in E$.
\item There is an edge $g\in E$ incident to $v$ with $g\ne e$ and $g\ne f$.
\item If $(a,0)+j\,\ev ve=(a',0)+j'\,\ev ve$, then $a=a'$ and $j=j'$.
\item If $(a,0)=(a',0)+j'\,\ev ve$, then $a=a'$ and $j'=0$. If $(a,0)+j\,\ev ve=(a',0)$, then $a=a'$
and $j=0$.
\item If $f\ne\be v$ and $(a,0)+j\,\ev v{\be v}=(a',0)+j'\,\ev vf$, then $j=0$, $j'=0$ and $a=a'$.
\item If $e\ne f$ and $(a,0)+j\,\ev ve=(a',0)+j'\,\ev vf$, then $j=0$, $j'=0$ and $a=a'$.
\end{enumerate}
The edges $e$ and $f$ need not be incident to $v$.
\end{lemma}

\begin{proof}
(a) Compare the first coordinates and the second coordinates at $g$ of the two sides.

(b) At least three edges are incident to $v$, so one of them differs from $e$ and from $f$.

(c) Suppose first $e=\be v$. By (b) there is an edge $g$ incident to $v$ with $g\ne\be v$. By (a) and
\cref{lem:edgevector}(c) at the coordinate $g$,
$j\,\sgn v{\be v}(-\sgn vg)=j'\,\sgn v{\be v}(-\sgn vg)$. Multiplying by $-\sgn v{\be v}\,\sgn vg$
and using $\sgn v{\be v}\sgn v{\be v}=1$ and $\sgn vg\,\sgn vg=1$ (\cref{lem:edgevector}(a)) gives
$j=j'$. Then (a) and \cref{lem:edgevector}(c) for the first coordinate give
$a+j\,\sgn v{\be v}c_v=a'+j\,\sgn v{\be v}c_v$, so $a=a'$. Suppose now $e\ne\be v$. By (a) and
\cref{lem:edgevector}(b), the second coordinate at $e$ gives $j=j'$ and the first coordinate gives
$a=a'$.

(d) The first equation is the equation of (c) with $j=0$, since $0\cdot\ev ve=0$; so $a=a'$ and
$0=j'$. The second equation is the first one with the two sides exchanged and the roles of $a$ and
$a'$ exchanged.

(e) By (b) there is an edge $g$ incident to $v$ with $g\ne\be v$ and $g\ne f$. Write
$\theta=\sgn v{\be v}$. By (a) and \cref{lem:edgevector}(b),(c), the second coordinate at $g$
gives $j\theta(-\sgn vg)=j'\cdot0=0$, and multiplying by $-\theta\,\sgn vg$ as in
(c) gives $j=0$. The second coordinate at $f$ gives $j\theta(-\sgn vf)=j'$, so $j'=0$. The
first coordinate gives $a+j\theta c_v=a'+j'\cdot0$, so $a=a'$.

(f) If $e=\be v$, this is (e) with $f\ne\be v$. If $f=\be v$, then $e\ne\be v$, and (e) applied to
the equation with the two sides exchanged gives $j'=0$, $j=0$ and $a'=a$. If neither $e$ nor $f$ is
$\be v$, then by (a) and \cref{lem:edgevector}(b) the second coordinate at $e$ gives $j=0$, the
second coordinate at $f$ gives $0=j'$, and the first coordinate gives $a=a'$.
\end{proof}

\subsection{The gluing relation}\label{sec:glued-relation}

\begin{definition}\label{def:glued}
On the set $V\times\Coord km$ we define the relation $\glued$ by $(v,x)\glued(w,y)$ if and only if
$(v,x)=(w,y)$, or $v\ne w$ and one of the following holds:
\begin{enumerate}[label=(\Alph*)]
\item[(L)] there is $a\in\Zm m$ with $x=(a,0)$ and $y=(a,0)$;
\item[(E)] there are an edge $e$ that joins $v$ and $w$ and elements $a,j\in\Zm m$ with
$x=(a,0)+j\,\ev ve$ and $y=(a,0)+j\,\ev we$.
\end{enumerate}
\end{definition}

Thus all copies of the level line are identified, and for an edge $e$ joining $v$ and $w$ the point
$(a,0)+j\,\ev ve$ of the chart of $v$ is identified with the point $(a,0)+j\,\ev we$ of the chart of
$w$, for all $a,j\in\Zm m$. The two charts therefore share not one line but the $m$ parallel lines
through the points of the level line in the direction of the edge vectors of $e$, and by
\cref{lem:generalposition}(c) the shared points $(a,0)+j\,\ev ve$ correspond to the pairs $(a,j)$ one
to one. The picture below shows the charts of a path
$u,v,w$ with an edge $f$ joining $u$ and $v$ and an edge $e$ joining $v$ and $w$. The thick segments
are the level lines, which are identified in all charts; the solid lines in the charts of $v$ and $w$
are glued along $e$, and the dashed lines in the charts of $u$ and $v$ are glued along $f$.

\begin{center}
\begin{tikzpicture}[scale=0.9]
\foreach \x/\name in {0/u,3.8/v,7.6/w}{
  \draw (\x,0) rectangle (\x+3,2.4);
  \draw[very thick] (\x+0.2,0.5) -- (\x+2.8,0.5);
  \node[below] at (\x+1.5,0) {chart of $\name$};
}
\foreach \x in {4.7,5.3,5.9}{
  \draw (\x-0.12,0.2) -- (\x+0.68,2.2);
  \draw[dashed] (\x+0.12,0.2) -- (\x-0.68,2.2);
}
\foreach \x in {8.5,9.1,9.7}{\draw (\x,0.2) -- (\x,2.2);}
\foreach \x in {0.9,1.5,2.1}{\draw[dashed] (\x,0.2) -- (\x,2.2);}
\draw[<->] (6.2,2.6) to[bend left=20] node[above]{$e$} (9.1,2.6);
\draw[<->] (4.4,2.6) to[bend right=20] node[above]{$f$} (1.5,2.6);
\end{tikzpicture}
\end{center}

By \cref{lem:generalposition}(f) a solid and a dashed line in the chart of $v$ meet only on the level
line; the proof of \cref{lem:glued} uses this at the middle vertex of two relations of type (E) along
distinct edges. Triangle-freeness is used later, in \cref{lem:triangle}: in the
proof of \cref{prop:commute} a point outside the chart of $v$ lies in at most one of the charts of $u$
and $w$, so that at most one of the edge permutations of $e$ and $f$ moves it. If $u$ and $w$ were
joined by an edge, a point glued along that edge off the level line could lie in the charts of $u$
and $w$ and outside the chart of $v$, and both edge permutations could move it.

\begin{lemma}\label{lem:glued}
The relation $\glued$ is symmetric and transitive. Hence it is an equivalence relation on
$V\times\Coord km$.
\end{lemma}

\begin{proof}
Reflexivity holds by the first alternative of the definition, and symmetry because an edge that joins
$v$ and $w$ joins $w$ and $v$ (\cref{sec:graphs}). For transitivity let $(v,x)\glued(w,y)$ and
$(w,y)\glued(u,z)$. If $(v,x)=(w,y)$ or $(w,y)=(u,z)$ there is nothing to prove; otherwise $v\ne w$
and $w\ne u$, and each relation is of type (L) or (E). We show that $(v,x)=(u,z)$ or that $x=z=(a,0)$
for some $a\in\Zm m$; in the second case $(v,x)\glued(u,z)$ by (L) if $v\ne u$.

If one of the two relations is of type (L), then $y=(a,0)$ lies on the level line. If the other
relation is of type (E) along an edge $g$ with parameters $a',j'$, then its end in the chart of $w$
is $(a',0)+j'\ev wg=(a,0)$, so $a'=a$ and $j'=0$ by \cref{lem:generalposition}(d) at $w$, and its
other end is $(a,0)$ as well. If the other relation is of type (L) as well, its other end is $(a,0)$
directly. Hence $x=z=(a,0)$.

Let both relations be of type (E), along an edge $e$ joining $v$ and $w$ with parameters $a,j$ and
along an edge $f$ joining $w$ and $u$ with parameters $a',j'$, so that
$(a,0)+j\,\ev we=y=(a',0)+j'\ev wf$. If $v=u$, then $e$ and $f$ both join $v$ and $w$, so $e=f$
since in a simple graph at most one edge joins two vertices (\cref{sec:graphs}), and
\cref{lem:generalposition}(c) at $w$ gives $a=a'$ and $j=j'$; hence $x=(a,0)+j\,\ev ve=z$. If
$v\ne u$, then $e\ne f$, since an edge that joins $v$ and $w$ and joins $w$ and $u$ with
$v\ne w\ne u$ has $v=u$ (\cref{sec:graphs}); then \cref{lem:generalposition}(f) at $w$ gives $j=0$,
$j'=0$ and $a=a'$, so $x=z=(a,0)$.
\end{proof}

The classes of $\glued$ are as follows. For $v\in V$ and $a\in\Zm m$, $(v,(a,0))\glued q$ holds
exactly when $q=(u,(a,0))$ for some $u\in V$. If $x\in\Coord km$ does not lie on the level line and
$w\ne v$, then $(v,x)\glued(w,y)$ holds for at most one $y\in\Coord km$, and if it holds, there are
an edge $e$ joining $v$ and $w$ and $a,j\in\Zm m$ with $x=(a,0)+j\,\ev ve$ and $y=(a,0)+j\,\ev we$.
This follows from \cref{lem:generalposition}(c),(d),(f) as in the proof of \cref{lem:glued}.

\subsection{The glued space and its charts}\label{sec:glued-charts}

\begin{definition}\label{def:gluedspace}
The \emph{glued space} $\GSp$ is the quotient of $V\times\Coord km$ by the equivalence relation
$\glued$ (\cref{lem:glued}). For $v\in V$ the map $\emb v\colon\Coord km\to\GSp$ sends $x$ to the
class of $(v,x)$. A point $y\in\GSp$ \emph{lies in the chart} of $v$ if $y=\emb v(x)$ for some
$x\in\Coord km$.
\end{definition}

\begin{lemma}\label{lem:charts}
Let $v,w\in V$ and $x,y\in\Coord km$.
\begin{enumerate}[label=(\alph*)]
\item $\emb v(x)=\emb w(y)$ if and only if $(v,x)\glued(w,y)$.
\item Every point of $\GSp$ lies in the chart of some vertex.
\item The map $\emb v$ is injective.
\item $\emb v(a,0)=\emb w(a,0)$ for every $a\in\Zm m$.
\item If an edge $e$ joins $v$ and $w$ and $\emb v(x)=\emb w(y)$, then
$\emb v(x+i\,\ev ve)=\emb w(y+i\,\ev we)$ for every $i\in\Zm m$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) and (b) hold for every quotient by an equivalence relation.

(c) If $\emb v(x)=\emb v(y)$, then $(v,x)\glued(v,y)$ by (a). The second alternative of
\cref{def:glued} requires $v\ne v$, so $(v,x)=(v,y)$ and $x=y$.

(d) If $v=w$ there is nothing to prove. Otherwise $(v,(a,0))\glued(w,(a,0))$ by (L), and (a) applies.

(e) Since $B$ has no loops, the two ends of $e$ differ (\cref{sec:graphs}), so $v\ne w$. By (a),
$(v,x)\glued(w,y)$, and since $v\ne w$ the relation is of type (L) or (E). If it is of type (L), then
$x=y=(a',0)$ for some $a'$, and the points $(v,x+i\,\ev ve)$ and $(w,y+i\,\ev we)$ are related by (E)
along $e$ with the parameters $a'$ and $i$. If it is of type (E) along an edge $e'$ with parameters
$a',j$, then $e'$ and $e$ both join $v$ and $w$, so $e'=e$ because $B$ is simple (\cref{sec:graphs});
then $x+i\,\ev ve=(a',0)+(j+i)\ev ve$ and $y+i\,\ev we=(a',0)+(j+i)\ev we$, and the two points are
related by (E) along $e$ with the parameters $a'$ and $j+i$. In both cases (a) gives the claim.
\end{proof}

\subsection{The translation action}\label{sec:glued-translation}

\begin{definition}\label{def:translation}
For $a\in\Zm m$ the map $\Tr a\colon\GSp\to\GSp$ is given by
\[
\Tr a(\emb v(x))=\emb v\bigl(x+(a,0)\bigr)\qquad(v\in V,\ x\in\Coord km);
\]
it is well defined, since $\glued$ is preserved by adding $(a,0)$ to both points
(\cref{lem:translation}(a)). By \cref{lem:translation}(c),(d), each $\Tr a$ is a bijection with
inverse $\Tr{-a}$, and $a\mapsto\Tr a$ is a homomorphism from $\Zm m$ to $\Sym(\GSp)$, the
\emph{translation action}. We write $\Tr{}(\Zm m)=\{\Tr a:a\in\Zm m\}$ for its image.
\end{definition}

\begin{lemma}\label{lem:translation}
Let $a,a'\in\Zm m$.
\begin{enumerate}[label=(\alph*)]
\item If $(v,x)\glued(w,y)$, then $(v,x+(a,0))\glued(w,y+(a,0))$.
\item $\Tr a(\emb v(x))=\emb v(x+(a,0))$ for all $v\in V$ and $x\in\Coord km$.
\item $\Tr a(\Tr{a'}(y))=\Tr{a'+a}(y)$ for every $y\in\GSp$.
\item $\Tr0(y)=y$ for every $y\in\GSp$.
\item If $\Tr a(y)=\Tr{a'}(y)$ for some $y\in\GSp$, then $a=a'$. Thus the translation action is free.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) If $(v,x)=(w,y)$, the new points are equal. If the relation is of type (L) with $x=y=(a'',0)$,
the new points are related by (L) with $a''+a$. If it is of type (E) along $e$ with parameters
$a'',j$, then $x+(a,0)=(a''+a,0)+j\,\ev ve$ and $y+(a,0)=(a''+a,0)+j\,\ev we$, and the new points are
related by (E) along $e$ with parameters $a''+a,j$.

(b) This is the definition. (c) and (d): by \cref{lem:charts}(b) write $y=\emb v(x)$; by (b) both
sides of (c) equal $\emb v(x+(a'+a,0))$, and $\Tr0(\emb v(x))=\emb v(x)$.

(e) Write $y=\emb v(x)$ (\cref{lem:charts}(b)). By (b), $\emb v(x+(a,0))=\emb v(x+(a',0))$, so
$x+(a,0)=x+(a',0)$ by \cref{lem:charts}(c); the first coordinates give $a=a'$.
\end{proof}

\subsection{Edge actions}\label{sec:glued-edges}

\begin{definition}\label{def:edgemap}
Let $e\in E$ and $i\in\Zm m$. The map $\Em ei\colon\GSp\to\GSp$ is given as follows. If $y$ lies in
the chart of $t(e)$, let $x$ be the point with $\emb{t(e)}(x)=y$, unique by \cref{lem:charts}(c),
and put $\Em ei(y)=\emb{t(e)}(x+i\,\ev{t(e)}e)$. If $y$ does not lie in the chart of $t(e)$ but lies
in the chart of $h(e)$, let $x$ be the point with $\emb{h(e)}(x)=y$ and put
$\Em ei(y)=\emb{h(e)}(x+i\,\ev{h(e)}e)$. Otherwise $\Em ei(y)=y$. By \cref{lem:edgeaction}(d), each
$\Em ei$ is a bijection with inverse $\Em e{-i}$, and $i\mapsto\Em ei$ is a homomorphism from $\Zm m$
to $\Sym(\GSp)$. The \emph{edge permutation} of $e$ is $\Ep e=\Em e1$.
\end{definition}

\begin{lemma}\label{lem:edgeaction}
Let $e\in E$, $i,i'\in\Zm m$ and $y\in\GSp$.
\begin{enumerate}[label=(\alph*)]
\item The edge $e$ joins $t(e)$ and $h(e)$.
\item If $e$ joins $v$ and $w$, then $\Em ei(\emb v(x))=\emb v(x+i\,\ev ve)$ for every
$x\in\Coord km$.
\item If $e$ joins $v$ and $w$ and $y$ lies neither in the chart of $v$ nor in the chart of $w$, then
$\Em ei(y)=y$.
\item $\Em ei(\Em e{i'}(y))=\Em e{i'+i}(y)$ and $\Em e0(y)=y$.
\item $\Ep e^z=\Em ez$ in $\Sym(\GSp)$ for every $z\in\Z$, where $z$ is read in $\Zm m$ on the right,
and $\Ep e^m=1$.
\item $\Em ei(\Tr a(y))=\Tr a(\Em ei(y))$ for every $a\in\Zm m$. In particular $\Ep e$ commutes with
$\Tr a$ for every $a\in\Zm m$.
\item If $e$ joins $w$ and $u$, then for every $x\in\Coord km$ the point $\Em ei(\emb w(x))$ lies in
the chart of $u$ if and only if $\emb w(x)$ lies in the chart of $u$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) holds since $(t(e),h(e))=(t(e),h(e))$.

(b) If $(t(e),h(e))=(v,w)$, then $\emb v(x)$ lies in the chart of $t(e)=v$, its preimage is $x$ by
\cref{lem:charts}(c), and the first case of \cref{def:edgemap} gives the claim. Let
$(t(e),h(e))=(w,v)$. If $\emb v(x)$ lies in the chart of $t(e)=w$, say $\emb w(x')=\emb v(x)$, then
$\Em ei(\emb v(x))=\emb w(x'+i\,\ev we)$, which equals $\emb v(x+i\,\ev ve)$ by
\cref{lem:charts}(e), since $e$ joins $w$ and $v$ by (a). Otherwise the second case of
\cref{def:edgemap} applies with the preimage $x$ (\cref{lem:charts}(c)).

(c) The set $\{v,w\}$ equals $\{t(e),h(e)\}$, so the third case of \cref{def:edgemap} applies.

(d) If $y=\emb{t(e)}(x)$, then by (b) applied to $e$ joining $t(e)$ and $h(e)$ both sides of the
first identity equal $\emb{t(e)}(x+i'\ev{t(e)}e+i\,\ev{t(e)}e)=\emb{t(e)}(x+(i'+i)\ev{t(e)}e)$, and
$\Em e0(y)=\emb{t(e)}(x+0)=y$. If $y=\emb{h(e)}(x)$, the same computation holds in the chart of
$h(e)$, by (b) applied to $e$ joining $h(e)$ and $t(e)$. Otherwise all maps involved fix $y$ by (c).

(e) By (d), $i\mapsto\Em ei$ is a homomorphism from $\Zm m$ to $\Sym(\GSp)$, so
$\Ep e^z=\Em e{z\cdot1}=\Em ez$. For $z=m$, the image of $m$ in $\Zm m$ is $0$, and $\Em e0=1$ by (d).

(f) If $y=\emb{t(e)}(x)$, then $\Tr a(y)=\emb{t(e)}(x+(a,0))$ by \cref{lem:translation}(b), and by (b)
both sides equal $\emb{t(e)}(x+(a,0)+i\,\ev{t(e)}e)$. The case $y=\emb{h(e)}(x)$ is the same in the
chart of $h(e)$. Otherwise, for $v\in\{t(e),h(e)\}$ the point $\Tr a(y)$ does not lie in the chart of
$v$ either: if $\emb v(x)=\Tr a(y)$, then
$\emb v(x+(-a,0))=\Tr{-a}(\Tr a(y))=\Tr{a-a}(y)=y$ by \cref{lem:translation}(b),(c),(d). So both
sides equal $\Tr a(y)$ by (c). The second statement is the first one with $i=1$.

(g) By (b), $\Em ei(\emb w(x))=\emb w(x+i\,\ev we)$. If $\emb u(z)=\emb w(x+i\,\ev we)$, then
\cref{lem:charts}(e), applied to $e$ joining $u$ and $w$ and to $-i$, gives
$\emb u(z-i\,\ev ue)=\emb w(x+i\,\ev we-i\,\ev we)=\emb w(x)$. Conversely, if $\emb u(z)=\emb w(x)$,
then \cref{lem:charts}(e) with $i$ gives $\emb u(z+i\,\ev ue)=\emb w(x+i\,\ev we)$.
\end{proof}

\subsection{Commutation at a vertex}\label{sec:glued-commute}

The following lemma is the only place where triangle-freeness of $B$ is used.

\begin{lemma}\label{lem:triangle}
Let $u,w,w'\in V$ and let $e,f\in E$ be distinct edges such that $e$ joins $u$ and $w$ and $f$ joins
$u$ and $w'$. If a point $y\in\GSp$ lies in the chart of $w$ and in the chart of $w'$, then $y$ lies
in the chart of $u$.
\end{lemma}

\begin{proof}
Write $y=\emb w(x)=\emb{w'}(x')$. If $w=w'$, then $e$ and $f$ both join $u$ and $w$, so $e=f$
because $B$ is simple (\cref{sec:graphs}), which is excluded; hence $w\ne w'$. By
\cref{lem:charts}(a), $(w',x')\glued(w,x)$, and since $w'\ne w$ the relation is of type (L) or (E).
If it is of type (L), then $x=(a,0)$ for some $a$, and $y=\emb w(a,0)=\emb u(a,0)$ by
\cref{lem:charts}(d). If it is of type (E), some edge $g$ joins $w'$ and $w$; then $u\adj thw$ (by
$e$), $w\adj thw'$ (by $g$) and $w'\adj thu$ (by $f$), which contradicts triangle-freeness of $B$.
\end{proof}

\begin{proposition}\label{prop:commute}
Let $e,f\in E$ and $i,i'\in\Zm m$.
\begin{enumerate}[label=(\alph*)]
\item Let $v,w,w'\in V$ be such that $e$ joins $v$ and $w$, $f$ joins $v$ and $w'$, and $e\ne f$. If
$y\in\GSp$ does not lie in the chart of $v$ and lies in the chart of $w$, then
$\Em ei(\Em f{i'}(y))=\Em f{i'}(\Em ei(y))$.
\item If $e$ and $f$ are both incident to a vertex $v$, then
$\Em ei\circ\Em f{i'}=\Em f{i'}\circ\Em ei$.
\item If $e$ and $f$ are both incident to a vertex $v$, then $\Ep e\Ep f=\Ep f\Ep e$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) The point $y$ does not lie in the chart of $w'$: otherwise it would lie in the chart of $v$ by
\cref{lem:triangle}. So $\Em f{i'}(y)=y$ by \cref{lem:edgeaction}(c), and the left side is
$\Em ei(y)$. Write $y=\emb w(x)$. The point $\Em ei(y)$ does not lie in the chart of $v$, by
\cref{lem:edgeaction}(g) applied to $e$ joining $w$ and $v$. It lies in the chart of $w$, since
$\Em ei(\emb w(x))=\emb w(x+i\,\ev we)$ by \cref{lem:edgeaction}(b). Hence it does not lie in the chart
of $w'$, again by \cref{lem:triangle}. So $\Em f{i'}(\Em ei(y))=\Em ei(y)$ by
\cref{lem:edgeaction}(c), and both sides equal $\Em ei(y)$.

(b) Let $y\in\GSp$. If $e=f$, both sides at $y$ equal $\Em e{i+i'}(y)$ by \cref{lem:edgeaction}(d).
Let $e\ne f$. An edge incident to $v$ joins $v$ and some vertex (\cref{sec:graphs}), so there are
$w,w'$ such that $e$ joins $v$ and $w$ and $f$ joins $v$ and $w'$. If $y=\emb v(x)$, then by
\cref{lem:edgeaction}(b) both sides at $y$ equal $\emb v(x+i'\ev vf+i\,\ev ve)$. If $y$ does not lie
in the chart of $v$ but lies in the chart of $w$, apply (a). If $y$ lies in neither of these charts
but in the chart of $w'$, apply (a) with the roles of $(e,i,w)$ and $(f,i',w')$ exchanged. If $y$
lies in none of the charts of $v$, $w$, $w'$, then $\Em ei(y)=y$ and $\Em f{i'}(y)=y$ by
\cref{lem:edgeaction}(c), and both sides at $y$ equal $y$.

(c) This is (b) with $i=i'=1$.
\end{proof}

\subsection{Vertex products}\label{sec:glued-products}

For a list $l=\langle e_0,\dots,e_{s-1}\rangle$ of edges and elements $z(e)$ of an additive group,
$\sum_{e\in l}z(e)=z(e_0)+\dots+z(e_{s-1})$, so that entries are counted with multiplicity.

\begin{proposition}\label{prop:vertexproduct}
Let $v\in V$.
\begin{enumerate}[label=(\alph*)]
\item For every $x\in\Coord km$ and every list $l$ of elements of $E$,
\[
\Bigl(\oprod_{e\in l}\Ep e^{I(v,e)}\Bigr)(\emb v(x))=\emb v\Bigl(x+\sum_{e\in l}\sgn ve\,\ev ve\Bigr),
\]
the product taken in $\Sym(\GSp)$.
\item For every $w\in V$,
\[
\Bigl(\oprod_{e\in E}\Ep e^{I(v,e)}\Bigr)(\emb w(0,0))=\Tr{c_v}(\emb w(0,0)).
\]
\end{enumerate}
\end{proposition}

\begin{proof}
(a) Induction on $l$. For the empty list both sides are $\emb v(x)$. For the list with first entry
$e$ followed by $l$, the product is $\Ep e^{I(v,e)}$ times the product over $l$, and the rightmost
factor acts first, so by induction the left side is
$\Ep e^{I(v,e)}\bigl(\emb v(x+\Sigma_l)\bigr)$ with $\Sigma_l=\sum_{e'\in l}\sgn v{e'}\ev v{e'}$. By
\cref{lem:edgeaction}(e), $\Ep e^{I(v,e)}=\Em e{\sgn ve}$, since $\sgn ve$ is $I(v,e)$ read in
$\Zm m$. If $e$ is incident to $v$, then $e$ joins $v$ and some vertex (\cref{sec:graphs}), and
\cref{lem:edgeaction}(b) gives
$\Em e{\sgn ve}(\emb v(x+\Sigma_l))=\emb v(x+\Sigma_l+\sgn ve\,\ev ve)$, which is the right side for
the longer list. If $e$ is not incident to $v$, then $I(v,e)=0$ (\cref{sec:graphs}), so $\sgn ve=0$,
the map $\Em e0$ is the identity (\cref{lem:edgeaction}(d)), and the new term $\sgn ve\,\ev ve$ of
the sum is $0$.

(b) By \cref{lem:charts}(d), $\emb w(0,0)=\emb v(0,0)$. By (a) for the list
$\langle0,1,\dots,k-1\rangle$ and \cref{lem:edgevector}(d), the left side is
$\emb v\bigl((0,0)+(c_v,0)\bigr)$, which is $\Tr{c_v}(\emb v(0,0))$ by \cref{lem:translation}(b).
\end{proof}

\subsection{Permutation solutions}\label{sec:glued-solutions}

\begin{theorem}\label{thm:permsolution}
Let $n,k\in\N$, let $B$ be an admissible graph with vertex set $V=\nset n$ and edge set $E=\nset k$,
let $\sigma=(\sigma_g)_{g\in\pr E}$ with $\sigma_g\in\{+1,-1\}$ be an orientation of its prism, let
$m\ge1$ and $b\in\Z^{\pr V}$. Then there are a finite nonempty set $D$ and a map
$X\colon\pr E\to\Sym(D\times\Zm m)$ such that $(X,\sh Dm)$ is a group solution modulo $m$ of the
system $\PInc th\sigma x=b$ in $\Sym(D\times\Zm m)$.
\end{theorem}

\begin{proof}
Step 1 (reduction to the standard orientation). Suppose $(X,J)$ is a group solution modulo $m$ of
$\Pstd thx=b$ with $J=\sh Dm$, and put $X'_g=X_g^{\sigma_g}$. By \cref{lem:functorial}(c), $(X',J)$
is a group solution modulo $m$ of the system whose matrix has the entries $\sigma_g\Pstd th(i,g)$, and
by \cref{lem:prismmatrix}(e) this matrix is $\PInc th\sigma$. It therefore suffices to treat $\Pstd th$.

Step 2 (no vertices). If $n=0$, a set $D$ with one element and $X_g=1$ for all $g$ give a group
solution: conditions (i) to (iii) of \cref{def:groupsolution} hold trivially, and (iv) is a condition
on the vertices of the prism, of which there are none.

Step 3 (the glued space). Let $n\ge1$. Put $c_v=b(\vlo v)+b(\vhi v)\in\Zm m$ for $v\in V$, let $\GSp$
be the glued space of $B$, $m$ and $c$ (\cref{def:gluedspace}), with its translation action
$a\mapsto\Tr a$ (\cref{def:translation}), and let $Q=\Cent_{\Sym(\GSp)}(\Tr{}(\Zm m))$ be the
centraliser of its image. By definition every element of $Q$ commutes with every $\Tr a$, so the
action $a\mapsto\Tr a$ commutes with $Q$ in the sense of \cref{def:orbit}, and the action is free by
\cref{lem:translation}(e).

Step 4 (the edge permutations). For $e\in E$ let $A_e=\Ep e$. By \cref{lem:edgeaction}(f),
$A_e\in Q$; by \cref{lem:edgeaction}(e), $A_e^m=1$; and by \cref{prop:commute}(c), $A_eA_f=A_fA_e$
whenever $e$ and $f$ are incident to a common vertex.

Step 5 (the base point). Let $y_0=\emb0(0,0)$, where $0\in V$ since $n\ge1$. The row product
$\rowp v=\oprod_{e\in E}A_e^{\sgn ve}\in Q$ (\cref{def:rowproduct}) is, as a permutation of $\GSp$, the
product $\oprod_{e\in E}\Ep e^{I(v,e)}$, since products and powers in the subgroup $Q$ are those of
$\Sym(\GSp)$. By \cref{prop:vertexproduct}(b) with $w=0$, $\rowp v(y_0)=\Tr{c_v}(y_0)$ for every
$v\in V$.

Step 6 (the orbit coordinates). Let $\ococ\colon Q\to\Zm m$ be the orbit-coordinate function of
$y_0$ (\cref{def:orbit}(d)) for the action $a\mapsto\Tr a$. By Step 3, Step 5 and \cref{lem:cocycle}(d) with $g=\rowp v$ and
$a=c_v$,
\[
\ococ(\rowp v\,q)=\bigl(b(\vlo v)+b(\vhi v)\bigr)+\ococ(q)\qquad(v\in V,\ q\in Q).
\]

Step 7 (finiteness and conclusion). Since $m\ge1$, the ring $\Zm m$ is finite, so $V\times\Coord km$
is finite and its quotient $\GSp$ is finite. Hence $\Sym(\GSp)$ and its subgroup $Q$ are finite, and
$Q$ is nonempty since it contains $1$. Let $D=Q$. By Step 4 and Step 6, the hypotheses of
\cref{prop:reduction} hold for the group $Q$, the elements $A_e$ and the function $\ococ$, and
\cref{prop:reduction} gives a map $X\colon\pr E\to\Sym(Q\times\Zm m)$ such that $(X,\sh Qm)$ is a group
solution modulo $m$ of $\Pstd thx=b$. With Step 1 this proves the theorem.
\end{proof}

\section{Monomial representations and dimensions}\label{sec:unitary}

This section turns a permutation solution with $J$ the shift, as given by \cref{thm:permsolution},
into a unitary solution. A permutation $\pi$ of $D\times\Zm m$ that commutes with the shift
$\sh Dm$ is determined by the points $\pi(q,0)$, $q\in D$ (\cref{lem:monomial}(a)); it is sent to
the matrix with the entry $\zm m^{\val a}$ at $(q',q)$ when $\pi(q,0)=(q',a)$ and $0$ elsewhere, and
the shift is sent to $\zm m1_D$. This proves \cref{thm:prism}. \Cref{sec:unitary-dimensions} gives
the restriction that determinants impose on the dimension, and \cref{sec:unitary-petersen} proves
\cref{thm:petersen}. The matrices are defined over an arbitrary commutative ring because
\cref{sec:integers} sends the same permutation solutions to matrices over a field that contains a
primitive root of unity whose order is the modulus; this is why the solutions of \cref{thm:prism} are constructed as
permutations and not only as complex matrices.

\subsection{The monomial representation}\label{sec:unitary-monomial}

\begin{definition}\label{def:monomial}
Let $D$ be a set, $m\in\N$, $K$ a commutative ring and $\zeta\in K$. For a permutation $\pi$ of
$D\times\Zm m$ and $q\in D$ write $\pi(q,0)=(\pi(q,0)_1,\pi(q,0)_2)\in D\times\Zm m$. Define the
matrix $\Mon\zeta\pi\colon D\times D\to K$ by the following formula:
\[
\Mon\zeta\pi_{q',q}=\begin{cases}\zeta^{\val(\pi(q,0)_2)}&\text{if }\pi(q,0)_1=q',\\0&\text{otherwise};
\end{cases}
\]
for finite $D$ it is an element of $\Mat DDK$. For any set $D$, $1_D$ denotes the map
$(q',q)\mapsto\ind{q'=q}$ and, for $\lambda\in K$, $\lambda1_D$ the map
$(q',q)\mapsto\lambda\ind{q'=q}$; for finite $D$ these are the identity of
$\Mat DDK$ and its multiples. For $K=\C$ and $M\colon D\times D\to\C$, $M^*$ is the map
$(q',q)\mapsto\overline{M_{q,q'}}$, and for finite $D$, $\Unit D$ is the group of the
$U\in\Mat DD\C$ with $U^*U=UU^*=1_D$, so that $\Unit d=\Unit{\nset d}$. Let
$G_{D,m}=\Cent_{\Sym(D\times\Zm m)}(\{\sh Dm\})$ be the centraliser of the shift.
\begin{enumerate}[label=(\alph*)]
\item If $D$ is finite, $m\ge1$ and $\zeta^m=1$, the \emph{monomial homomorphism} is the map
$G_{D,m}\to\Mat DDK$, $\pi\mapsto\Mon\zeta\pi$; it is a homomorphism of monoids by
\cref{lem:monomial}(b),(c).
\item If $D$ is finite, $m\ge1$, $K=\C$, $\zeta^m=1$ and $\overline\zeta\zeta=1$, the
\emph{unitary homomorphism} is the same map with values in $\Unit D$; its values lie in $\Unit D$ by
\cref{lem:monomial}(d), and it is a group homomorphism $G_{D,m}\to\Unit D$.
\end{enumerate}
For $m\ge1$ we write $\zm m=e^{2\pi\iu/m}$.
\end{definition}

If $m\ge1$, $K$ is not the zero ring, $\zeta^m=1$ and $\pi\in\Sym(D\times\Zm m)$ commutes with
$\sh Dm$, then $\Mon\zeta\pi$ has exactly one nonzero entry in each row and in each column, and every
nonzero entry is a power of $\zeta$; this follows from \cref{lem:monomial}(a). For every set $D$ and
every $m\ge1$, the group $G_{D,m}$ is isomorphic to the semidirect product
$(\Zm m)^D\rtimes\Sym(D)$ with the multiplication $(f,\rho)(f',\rho')=(f+\rho f',\rho\rho')$, where
$(\rho f')(q)=f'(\rho^{-1}(q))$, by an isomorphism that sends $\pi$ to the pair $(f,\rho)$ with
$\rho(q)=\pi(q,0)_1$ and $f(\rho(q))=\pi(q,0)_2$ for every $q\in D$.

\begin{lemma}\label{lem:monomial}
Let $D$ be a set, $m\in\N$, $K$ a commutative ring and $\zeta\in K$.
\begin{enumerate}[label=(\alph*)]
\item Let $m\ge1$. If $\pi\in\Sym(D\times\Zm m)$ commutes with $\sh Dm$, then
$\pi(q,j)=(\pi(q,0)_1,\pi(q,0)_2+j)$ for all $q\in D$ and $j\in\Zm m$.
\item $\Mon\zeta1=1_D$, and $\Mon\zeta{\shH Dm(a)}=\zeta^{\val a}1_D$ for every $a\in\Zm m$.
\item Let $D$ be finite, $m\ge1$ and $\zeta^m=1$. If $\pi\in\Sym(D\times\Zm m)$ commutes with
$\sh Dm$, then $\Mon\zeta{\pi\pi'}=\Mon\zeta\pi\Mon\zeta{\pi'}$ for every
$\pi'\in\Sym(D\times\Zm m)$.
\item Let $m\ge1$, $K=\C$, $\zeta^m=1$ and $\overline\zeta\zeta=1$. Then
$\overline{\zeta^{\val j}}=\zeta^{\val(-j)}$ for every $j\in\Zm m$. If $\pi\in\Sym(D\times\Zm m)$
commutes with $\sh Dm$, then $\Mon\zeta\pi^*=\Mon\zeta{\pi^{-1}}$, and if moreover $D$ is finite,
then $\Mon\zeta\pi\in\Unit D$.
\item Let $m\ge1$. Then $\zm m^m=1$, $\overline{\zm m}\,\zm m=1$, and
$\zm m^{\val z}=e^{2\pi\iu z/m}$ for every $z\in\Z$, where $\val z$ is the value of $\val$ at the image
of $z$ in $\Zm m$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Since $(q,j)=\sh Dm^{\val j}(q,0)$ by \cref{lem:shiftpow}(c) and $\pi$ commutes with
$\sh Dm^{\val j}$, we have $\pi(q,j)=\sh Dm^{\val j}(\pi(q,0))=(\pi(q,0)_1,\pi(q,0)_2+j)$, again by
\cref{lem:shiftpow}(c) and \cref{def:shift}. (b) The identity and $\shH Dm(a)$
send $(q,0)$ to $(q,0)$ and $(q,a)$. (c) In
$(\Mon\zeta\pi\Mon\zeta{\pi'})_{q'',q}$ only the term at $q_1=\pi'(q,0)_1$ can be nonzero. With
$a_1=\pi'(q,0)_2$, part (a) gives $(\pi\pi')(q,0)=\pi(q_1,a_1)=(\pi(q_1,0)_1,\pi(q_1,0)_2+a_1)$, and
$\zeta^{\val(a+a_1)}=\zeta^{\val a}\zeta^{\val a_1}$ for every $a$ by \cref{lem:shiftpow}(a), since
$\zeta^m=1$.

(d) Both $\zeta^{\val(-j)}$ (by \cref{lem:shiftpow}(a)) and $\overline{\zeta^{\val j}}$ (since
$\overline\zeta\zeta=1$) are inverse to $\zeta^{\val j}$, so they are equal. If $\pi(i,0)=(j,a)$,
then $\pi^{-1}(j,0)=(i,-a)$ by (a), and both $\Mon\zeta\pi^*$ and $\Mon\zeta{\pi^{-1}}$ have the entry
$\overline{\zeta^{\val a}}=\zeta^{\val(-a)}$ at $(i,j)$; if $\pi(i,0)_1\ne j$, then by (a) no point
$(i,a')$ is sent to $(j,0)$ by $\pi$, and both entries are $0$. Since $\pi^{-1}$ commutes with the
shift, (c) and (b) give $\Mon\zeta\pi^*\Mon\zeta\pi=\Mon\zeta{\pi^{-1}\pi}=1_D$, and a left inverse
of a square complex matrix is also a right inverse.

(e) The number $\zm m$ is a primitive $m$-th root of unity, so it has absolute value $1$, and
$\val z\equiv z$ modulo $m$.
\end{proof}

\subsection{Unitary solutions}\label{sec:unitary-solutions}

\begin{proposition}\label{prop:unitary}
Let $D$ be a set, $m,r,c\in\N$, $A\in\Mat rc\Z$, $b\in\Z^r$ and
$X\colon\nset c\to\Sym(D\times\Zm m)$.
\begin{enumerate}[label=(\alph*)]
\item If $(X,\sh Dm)$ is a group solution modulo $m$ of $Ax=b$ in $\Sym(D\times\Zm m)$, then every
$X_j$ and $\sh Dm$ lie in $G_{D,m}$ (\cref{def:monomial}), and $(X,\sh Dm)$ is a group
solution modulo $m$ of $Ax=b$ in $G_{D,m}$.
\item Let $D$ be finite and nonempty and $m\ge1$. If $(X,\sh Dm)$ is a group solution modulo $m$ of
$Ax=b$ in $\Sym(D\times\Zm m)$, then $Ax=b$ has a unitary solution modulo $m$ of some dimension
$d\ge1$, that is, a finite-dimensional operator solution modulo $m$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) Each $X_j$ commutes with $\sh Dm$ by condition (ii) of \cref{def:groupsolution}, so (a) is
\cref{lem:functorial}(b) for the inclusion of $G_{D,m}$ in $\Sym(D\times\Zm m)$.

(b) Let $d=\card D\ge1$. Conjugation by $\phi\times\mathrm{id}_{\Zm m}$ for a bijection
$\phi\colon D\to\nset d$ maps $\sh Dm$ to $\sh{\nset d}m$, so by \cref{lem:functorial}(a) we may
assume $D=\nset d$. By (a) and \cref{lem:functorial}(a), the unitary homomorphism
$U\colon G_{D,m}\to\Unit d$ of \cref{def:monomial}(b) for $\zeta=\zm m$, which applies since
$\zm m^m=1$ and $\overline{\zm m}\,\zm m=1$ by \cref{lem:monomial}(e), gives a
group solution $(U\circ X,U(\sh Dm))$ modulo $m$ of $Ax=b$ in $\Unit d$. Conditions (i) and (iii) of
\cref{def:groupsolution} are conditions (i) and (ii) of \cref{def:unitarysolution}, and in the row
conditions
$U(\sh Dm)^{b_i}=\Mon{\zm m}{\shH Dm(b_i)}=\zm m^{\val b_i}1_d=e^{2\pi\iu b_i/m}1_d$ by
\cref{lem:shiftpow}(c) and \cref{lem:monomial}(b),(e).
\end{proof}

\begin{proof}[Proof of \cref{thm:prism}]
Let $m\ge1$. The graph $B$ is admissible (\cref{def:simple}), so \cref{thm:permsolution} gives a
finite nonempty set $D$ and permutations $X_g$, $g\in\pr E$, of $D\times\Zm m$ such that
$(X,\sh Dm)$ is a group solution modulo $m$ of $\PInc th\sigma x=b$. By \cref{prop:unitary}(a)
every $X_g$ commutes with the shift and $(X,\sh Dm)$ is a group solution in $G_{D,m}$; this is (c).
For (b) take $G=G_{D,m}$ and $J=\sh Dm$. The group $G$ is finite since $D\times\Zm m$ is finite, and
$J$ commutes with every element of $G$ by the definition of $G$. The homomorphism $\shH Dm$ of
\cref{def:shift} is injective, since $\shH Dm(a)$ sends $(q,0)$ to $(q,a)$ for any $q\in D$; hence
$J=\shH Dm(1)$ has the order $m$ of $1$ in $\Zm m$. For (a) let $m\ge2$; then
\cref{prop:unitary}(b) gives $d\ge1$ and a unitary solution modulo $m$ of dimension $d$ of
$\PInc th\sigma x=b$; its proof, with $\pi_g$ the conjugates of the $X_g$ of~(c) by
$\phi\times\mathrm{id}_{\Zm m}$, gives the unitary solution $(\Mon{\zm m}{\pi_g})_g$ of~(d).
\end{proof}

\subsection{Dimensions}\label{sec:unitary-dimensions}

Frembs proves that if a linear constraint system over $\Zm n$ without a classical solution has a
quantum solution of dimension $d$, then $\gcd(n,d)>1$ \cite[Proposition~1, p.~4]{Frembs2026}. For
incidence systems the determinant gives the following.

\begin{proposition}\label{cor:determinant}
Let $B$ be a graph with vertex set $V=\nset n$, edge set $E=\nset k$ and tail and head maps $t,h$,
let $m\ge1$ and $d\in\N$, and let either $I=\Inc th$, $b\in\Z^V$ and $S\subseteq V$ be such that
$t(e)\in S$ if and only if $h(e)\in S$ for every $e\in E$, or $I=\PInc th\sigma$ for an orientation
$\sigma$ of the prism over $B$, $b\in\Z^{\pr V}$ and $S\subseteq\pr V$ be such that
$\pr t(g)\in S$ if and only if $\pr h(g)\in S$ for every $g\in\pr E$. If $X$ is a unitary solution
modulo $m$ of dimension $d$ of $Ix=b$, then $m$ divides $d\sum_{v\in S}b_v$ in $\Z$. In particular
$m$ divides $d\sum_vb_v$, and if $m$ does not divide $\sum_vb_v$, then $\gcd(m,d)\ne1$.
\end{proposition}

\begin{proof}
By \cref{def:prism}, $\PInc th\sigma=\Inc{t^\sigma}{h^\sigma}$, and $t^\sigma(g),h^\sigma(g)$ are
$\pr t(g),\pr h(g)$ in some order, so it suffices to treat $I=\Inc th$. The determinant is a
homomorphism from $\Unit d$ to the multiplicative group of $\C$, so the row condition at $v$ gives
$\prod_e\det(X_e)^{I(v,e)}=e^{2\pi\iu db_v/m}$. The product of the left sides over $v\in S$ is
$\prod_e\det(X_e)^{\sum_{v\in S}I(v,e)}=1$: for an edge with both ends in $S$ the exponent is the
sum of its column, which is $0$ (\cref{sec:graphs}), and for an edge with no end in $S$ every term
is $0$. Hence $e^{2\pi\iu d\sum_{v\in S}b_v/m}=1$, that is, $m\mid d\sum_{v\in S}b_v$. For $S$ the
whole vertex set this gives the second statement, and if $\gcd(m,d)=1$, then $m\mid\sum_vb_v$.
\end{proof}

\subsection{The prism over the Petersen graph}\label{sec:unitary-petersen}

The classical obstruction holds for every graph.

\begin{lemma}\label{lem:obstruction}
Let $B$ be a graph with vertex set $V=\nset n$, edge set $E=\nset k$ and tail and head maps $t,h$,
let $m\in\N$ and $b\in\Z^V$ with $m\nmid\sum_{v\in V}b_v$ in $\Z$. Then there is no
$x\in(\Zm m)^E$ with $\sum_{e\in E}\Inc th(v,e)x_e=b_v$ in $\Zm m$ for every $v\in V$.
\end{lemma}

\begin{proof}
If $x$ were such a solution, summing the equations over $v$ and exchanging the sums would give
$\sum_vb_v=\sum_e\bigl(\sum_v\Inc th(v,e)\bigr)x_e=0$ in $\Zm m$, since every column of an
incidence matrix sums to $0$ (\cref{sec:graphs}); so $m$ would divide $\sum_vb_v$, contrary to the
hypothesis.
\end{proof}

\begin{lemma}\label{lem:petersen}
The Petersen graph $(\tP,\hP)$ of \cref{def:petersen} is simple and triangle-free, and
$\dg\tP\hP(v)\ge3$ for every $v\in\nset{10}$.
\end{lemma}

\begin{proof}
The three properties concern the fifteen edges of \cref{def:petersen} and are checked case by
case. Every edge has $\tP(e)<\hP(e)$ and the fifteen pairs are distinct, so the graph is simple. The
vertices $0,1,\dots,9$ are joined by edges to the three vertices of
$\{7,8,9\}$, $\{5,6,9\}$, $\{4,6,8\}$, $\{4,5,7\}$, $\{2,3,9\}$, $\{1,3,8\}$, $\{1,2,7\}$,
$\{0,3,6\}$, $\{0,2,5\}$, $\{0,1,4\}$ respectively, so every degree is at least $3$. Since there are no
loops, a triangle would contain two adjacent vertices with a common neighbour, and for each of the
fifteen edges the sets of neighbours of its two endpoints are disjoint.
\end{proof}

\begin{proof}[Proof of \cref{thm:petersen}]
By \cref{def:prism}, $\PInc\tP\hP\sigma$ is the incidence matrix of a graph with the twenty
vertices and forty edges of the prism, so (a) is \cref{lem:obstruction} for this graph. By
\cref{lem:petersen}, the Petersen graph satisfies the hypotheses of \cref{thm:prism}, and
\cref{thm:prism}(a) gives (b).
\end{proof}

\section{The spectral rank certificate}\label{sec:rank}

This section turns an operator solution of an incidence system into a bound on ranks. Over a field
$K$ that contains a primitive $m$-th root of unity $\zeta$, for a map $F$ from $\Zm m$ to matrices
whose defects have rank at most $\rho$ and for a matrix $X$ with $X^m=1$, we form the matrix
$\EK FX=\sum_j\Proj jX\otimes F(j)$, where the $\Proj jX$ are the spectral projections of $X$. For
commuting matrices $X$ and $Y$ with rows and columns indexed by a finite set $D$ and with
$X^m=Y^m=1$, the defect $\EK F{XY}-\EK FX-\EK FY$ has rank at most $\card D\rho$
(\cref{prop:calculus}). Its proof writes this defect as a sum over the simultaneous eigenspaces of
$X$ and $Y$; on each of them it is an ordinary defect of $F$, and these mutually orthogonal blocks
together cost $\card D\rho$. Now orient the graph so that every vertex has an incoming edge. Along
the row of a vertex $v$ of a solution whose right-hand side is a scalar matrix, starting from an
incoming edge, the construction evaluates $F$ at the right-hand side $b_v$ at the cost of
$\dg th(v)-1$ defects, and summing over the rows cancels the contributions of the edges, since every
column of an incidence matrix sums to zero. The result, \cref{thm:certificate}, bounds
$\rk\sum_vF(b_v)$ by $\rho\sum_v(\dg th(v)-1)$: its proof bounds $\card D\cdot\rk\sum_vF(b_v)$ by
$\card D\cdot\rho\sum_v(\dg th(v)-1)$, and the factor $\card D$ cancels in this inequality of natural
numbers, so the bound depends neither on $m$ nor on the dimension of the solution. \Cref{sec:integers} applies it to the prism over $K_{3,3}$.

Throughout the section $K$ is a field. For $m\ge1$, an element $\zeta\in K$ is a \emph{primitive
$m$-th root of unity} if $\zeta^m=1$ and every $l\in\N$ with $\zeta^l=1$ is divisible by $m$. If
$K$ contains a primitive $m$-th root of unity $\zeta$, then $m\ne0$ in $K$: if the characteristic
$p$ of $K$ divided $m$, then $0=\zeta^m-1=(\zeta^{m/p}-1)^p$ would give $\zeta^{m/p}=1$ with
$m\nmid m/p$.
In this section matrices may be indexed by sets that need not be finite: for a ring
$R$ and sets $\alpha,\beta$, $\Mat\alpha\beta R$ is the set of maps $\alpha\times\beta\to R$, sums,
scalar multiples and Kronecker products are formed entrywise by the formulas of
\cref{sec:conventions}, and for finite $\beta$ the rank of $A\in\Mat\alpha\beta K$ is the dimension
of the subspace of $K^\alpha$ spanned by its columns. For a finite set $D$, the group of invertible
matrices in $\Mat DDK$ is $\GL(D,K)$, and integer powers of its elements are taken in this group.

\subsection{Matrices and ranks}\label{sec:rank-matrices}

For a ring homomorphism $\varphi\colon k\to K$ and $A\in\Mat\alpha\beta k$ we write $\varphi(A)$ for
the matrix in $\Mat\alpha\beta K$ with entries $\varphi(A_{ij})$.

\begin{lemma}\label{lem:rankcalc}
Let $\alpha$ and $\beta$ be finite sets and $A,B\in\Mat\alpha\beta K$.
\begin{enumerate}[label=(\alph*)]
\item There are $U\in\Mat{\alpha}{\nset{\rk A}}K$ and $V\in\Mat{\nset{\rk A}}{\beta}K$ with $A=UV$.
If $\rho\in\N$ and $\rk A\le\rho$, there are $U\in\Mat{\alpha}{\nset\rho}K$ and
$V\in\Mat{\nset\rho}{\beta}K$ with $A=UV$.
\item There are $S\in\Mat{\nset{\rk A}}{\alpha}K$ and $T\in\Mat{\beta}{\nset{\rk A}}K$ with
$SAT=1_{\nset{\rk A}}$.
\item $\rk(A+B)\le\rk A+\rk B$, $\rk(A-B)\le\rk A+\rk B$ and $\rk(cA)\le\rk A$ for every $c\in K$,
and $\rk(-A')=\rk A'$ for every set $\alpha'$ and every $A'\in\Mat{\alpha'}\beta K$. For a set
$\iota$, a finite subset $s\subseteq\iota$ and matrices $A_i\in\Mat\alpha\beta K$ for $i\in\iota$,
$\rk\sum_{i\in s}A_i\le\sum_{i\in s}\rk A_i$.
\item For a field $k$, a ring homomorphism $\varphi\colon k\to K$ and $A'\in\Mat\alpha\beta k$,
$\rk\varphi(A')\le\rk A'$.
\item Let $\alpha',\beta',\gamma,\delta$ be sets, $\iota$ a set and $s\subseteq\iota$ a finite subset.
For $A_i\in\Mat{\alpha'}{\beta'}K$ $(i\in\iota)$ and $C\in\Mat\gamma\delta K$,
$\bigl(\sum_{i\in s}A_i\bigr)\otimes C=\sum_{i\in s}A_i\otimes C$; for $A\in\Mat{\alpha'}{\beta'}K$ and
$C_i\in\Mat\gamma\delta K$ $(i\in\iota)$, $A\otimes\sum_{i\in s}C_i=\sum_{i\in s}A\otimes C_i$; and
$A\otimes(C-C')=A\otimes C-A\otimes C'$ for $C,C'\in\Mat\gamma\delta K$.
\end{enumerate}
\end{lemma}

\begin{proof}
Choose a basis $(w_l)_{l\in\nset{\rk A}}$ of the column space of $A$. (a) The columns of $U$ are the
$w_l$ and the columns of $V$ are the coordinates of the columns of $A$ in this basis; for
$\rk A\le\rho$, extend $U$ by zero columns and $V$ by zero rows. (b) The columns of $T$ are vectors
$u_l$ with $Au_l=w_l$; then $x\mapsto ATx$ is injective, and $S$ is the matrix of a linear left
inverse of it. (c) The column space of $A+B$ lies in the sum of those of $A$ and $B$, the column
spaces of $-A'$ and $A'$ coincide, $cA=(c1_\alpha)A$, and the last inequality follows by induction on
$s$. (d) With $A'=UV$ as in (a) over $k$, $\varphi(A')=\varphi(U)\varphi(V)$, a product whose first
factor has $\rk A'$ columns. (e) holds entry by entry.
\end{proof}

\begin{lemma}\label{lem:kronecker}
Let $\alpha$, $\beta$ and $D$ be finite sets.
\begin{enumerate}[label=(\alph*)]
\item For every $A\in\Mat\alpha\beta K$, $\card D\cdot\rk A\le\rk(1_D\otimes A)$.
\item Let $\iota$ be a finite set, $\rho\in\N$, $R_i\in\Mat DDK$ and $\Delta_i\in\Mat\alpha\beta K$
for $i\in\iota$, such that $R_iR_j=R_i$ if $i=j$ and $R_iR_j=0$ if $i\ne j$, and $\rk\Delta_i\le\rho$
for every $i$. Then $\rk\sum_{i\in\iota}R_i\otimes\Delta_i\le\card D\cdot\rho$.
\end{enumerate}
\end{lemma}

\begin{proof}
Both parts use the mixed product rule $(P\otimes Q)(P'\otimes Q')=PP'\otimes QQ'$ and the fact that
the rank of a product is at most the rank of each factor and at most the number of columns of the
first factor. (a) With $S$ and $T$ as in \cref{lem:rankcalc}(b),
$(1_D\otimes S)(1_D\otimes A)(1_D\otimes T)=1_D\otimes1_{\nset{\rk A}}$ is the identity matrix
indexed by $D\times\nset{\rk A}$, of rank $\card D\cdot\rk A$. (b) Factor $\Delta_i=U_iV_i$ with
$U_i\in\Mat\alpha{\nset\rho}K$ and $V_i\in\Mat{\nset\rho}\beta K$ by \cref{lem:rankcalc}(a). The
relations between the $R_i$ give $(R_i\otimes U_i)(R_j\otimes V_j)=R_iR_j\otimes U_iV_j$, which is
$R_i\otimes\Delta_i$ for $i=j$ and $0$ otherwise, so
\[
\sum_{i\in\iota}R_i\otimes\Delta_i=\Bigl(\sum_{i\in\iota}R_i\otimes U_i\Bigr)\Bigl(\sum_{j\in\iota}R_j\otimes V_j\Bigr),
\]
a product whose first factor has $\card{D\times\nset\rho}=\card D\rho$ columns.
\end{proof}

\subsection{Eigenprojections}\label{sec:rank-projections}

\begin{definition}\label{def:eigenprojection}
Let $m\ge1$, $\zeta\in K$, $\mathcal A$ a ring that is an algebra over $K$, and $X\in\mathcal A$. For
$j\in\Zm m$ put
\[
\Proj jX=m^{-1}\sum_{i\in\Zm m}\zeta^{\val(-ij)}X^{\val i}\in\mathcal A,
\]
where $m^{-1}$ is the inverse of $m$ in $K$, read as $0$ if $m=0$ in $K$. The element $\zeta$ is
fixed by the context and omitted from the notation.
\end{definition}

\begin{lemma}\label{lem:eigenprojection}
Let $m\ge1$ and let $\mathcal A$ be a ring that is an algebra over $K$.
\begin{enumerate}[label=(\alph*)]
\item For every additive commutative monoid $\mathcal M$ and every $g\colon\N\to\mathcal M$,
$\sum_{j\in\Zm m}g(\val j)=\sum_{t=0}^{m-1}g(t)$. If $\zeta\in K$ is a primitive $m$-th root of
unity, then for every $a\in\Zm m$
\[
\sum_{i\in\Zm m}\zeta^{\val(ia)}=\begin{cases}m&\text{if }a=0,\\0&\text{if }a\ne0.\end{cases}
\]
\end{enumerate}
Let $\zeta\in K$ and $X\in\mathcal A$.
\begin{enumerate}[label=(\alph*),resume]
\item If $\zeta$ is a primitive $m$-th root of unity, then $\sum_{j\in\Zm m}\Proj jX=1$.
\item If $\zeta$ is a primitive $m$-th root of unity and $X^m=1$, then
$X^{\val t}\Proj jX=\zeta^{\val(tj)}\Proj jX$ for all $t,j\in\Zm m$.
\item If $\zeta$ is a primitive $m$-th root of unity and $X^m=1$, then for all $j,j'\in\Zm m$,
$\Proj jX\Proj{j'}X=\Proj jX$ if $j=j'$ and $\Proj jX\Proj{j'}X=0$ if $j\ne j'$.
\item If $\zeta$ is a primitive $m$-th root of unity and $X^m=1$, then
$X^{\val t}=\sum_{j\in\Zm m}\zeta^{\val(tj)}\Proj jX$ for every $t\in\Zm m$.
\item If $Y\in\mathcal A$ commutes with $X$, then $\Proj jX$ commutes with $\Proj{j'}Y$ for all
$j,j'\in\Zm m$. If moreover $\zeta$ is a primitive $m$-th root of unity and $X^m=Y^m=1$, then for
every $s\in\Zm m$
\[
\Proj s{XY}=\sum_{(p_1,p_2)\in(\Zm m)^2,\ p_1+p_2=s}\Proj{p_1}X\Proj{p_2}Y.
\]
\item If $\zeta$ is a primitive $m$-th root of unity, then for all $c,j\in\Zm m$,
$\Proj j{\zeta^{\val c}1}=1$ if $j=c$ and $\Proj j{\zeta^{\val c}1}=0$ if $j\ne c$.
\end{enumerate}
\end{lemma}

\begin{proof}
Powers are combined by \cref{lem:shiftpow}(a),(b): $x^{\val(a+a')}=x^{\val a}x^{\val a'}$ and
$x^{\val(aa')}=(x^{\val a'})^{\val a}$ whenever $x^m=1$. (a) The map $j\mapsto\val j$ is a bijection
onto $\{0,\dots,m-1\}$, so the character sum is the geometric sum $\sum_{t<m}x^t$ with
$x=\zeta^{\val a}$; it is $m$ for $a=0$, and $(x^m-1)/(x-1)=0$ for $a\ne0$, where $x\ne1$ because
$\zeta$ is primitive and $0<\val a<m$. Since $m\ne0$ in $K$, (a) is the orthogonality relation
$m^{-1}\sum_i\zeta^{\val(ia)}=\ind{a=0}$, and the remaining parts follow from it after expanding
the definition. (b) The coefficient of $X^{\val i}$ in $\sum_j\Proj jX$ is
$m^{-1}\sum_j\zeta^{\val(-ij)}=\ind{i=0}$. (c) Substitute $i\mapsto t+i$ in the sum defining
$\zeta^{\val(tj)}\Proj jX$. (d) Expanding $\Proj jX$ and applying (c) to each power of $X$ gives
$\Proj jX\Proj{j'}X=\bigl(m^{-1}\sum_i\zeta^{\val(i(j'-j))}\bigr)\Proj{j'}X=\ind{j=j'}\Proj{j'}X$.
(e) Multiply (b) by $X^{\val t}$ and apply (c). (f) The two projections are linear combinations of
powers of $X$ and of $Y$, which commute. For the formula, $(XY)^{\val i}=X^{\val i}Y^{\val i}$;
expanding both factors by (e) and inserting into the definition of $\Proj s{XY}$, the coefficient
of $\Proj{p_1}X\Proj{p_2}Y$ is $m^{-1}\sum_i\zeta^{\val(i(p_1+p_2-s))}=\ind{p_1+p_2=s}$. (g) Since
$(\zeta^{\val c}1)^{\val i}=\zeta^{\val(ic)}1$, $\Proj j{\zeta^{\val c}1}$ is the scalar
$m^{-1}\sum_i\zeta^{\val(i(c-j))}=\ind{j=c}$ times $1$.
\end{proof}

\begin{definition}\label{def:calculus}
Let $m\ge1$, $\zeta\in K$, let $D$ be a finite set, $\alpha$ and $\beta$ sets,
$F\colon\Zm m\to\Mat\alpha\beta K$ and $X\in\Mat DDK$. Put
\[
\EK FX=\sum_{j\in\Zm m}\Proj jX\otimes F(j)\in\Mat{(D\times\alpha)}{(D\times\beta)}K,
\]
where $\Proj jX$ is formed in the $K$-algebra $\Mat DDK$ with the element $\zeta$ of the context.
\end{definition}

\begin{proposition}\label{prop:calculus}
Let $m\ge1$, let $\zeta\in K$ be a primitive $m$-th root of unity and let $D$ be a finite set.
\begin{enumerate}[label=(\alph*)]
\item For all sets $\alpha,\beta$, every $F\colon\Zm m\to\Mat\alpha\beta K$ and every $c\in\Zm m$,
$\EK F{\zeta^{\val c}1_D}=1_D\otimes F(c)$.
\end{enumerate}
Let moreover $\alpha$ and $\beta$ be finite, $F\colon\Zm m\to\Mat\alpha\beta K$ and $\rho\in\N$ with
$\rk\dfc Fa{a'}\le\rho$ for all $a,a'\in\Zm m$.
\begin{enumerate}[label=(\alph*),resume]
\item If $X,Y\in\Mat DDK$ commute and $X^m=Y^m=1$, then
$\rk\bigl(\EK F{XY}-\EK FX-\EK FY\bigr)\le\card D\cdot\rho$.
\item If $X,Y\in\GL(D,K)$ commute and $X^m=Y^m=1$, then
$\rk\bigl(\EK F{XY^{-1}}-\EK FX+\EK FY\bigr)\le\card D\cdot\rho$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) By \cref{lem:eigenprojection}(g), the summand of index $j$ is $1_D\otimes F(c)$ for $j=c$ and
$0\otimes F(j)=0$ otherwise.

(b) For $p=(p_1,p_2)\in(\Zm m)^2$ put $Q_p=\Proj{p_1}X\Proj{p_2}Y$. The matrix $Q_p$ plays the part
of the projection onto the simultaneous eigenspace of $X$ and $Y$ for the eigenvalues $\zeta^{\val p_1}$
and $\zeta^{\val p_2}$: by \cref{lem:eigenprojection}(c), $X^{\val t}\Proj{p_1}X=\zeta^{\val(tp_1)}\Proj{p_1}X$
and $Y^{\val t}\Proj{p_2}Y=\zeta^{\val(tp_2)}\Proj{p_2}Y$ for every $t\in\Zm m$. Accordingly $\EK FX$,
$\EK FY$ and $\EK F{XY}$ are the sums over $p$ of the blocks $Q_p\otimes F(p_1)$, $Q_p\otimes F(p_2)$
and $Q_p\otimes F(p_1+p_2)$, and on the block of $Q_p$ the defect $\EK F{XY}-\EK FX-\EK FY$ is the
ordinary defect $\dfc F{p_1}{p_2}$; we now verify this. By \cref{lem:eigenprojection}(f) and
\cref{lem:rankcalc}(e), $\EK F{XY}=\sum_s\sum_p\ind{p_1+p_2=s}\,Q_p\otimes F(s)$, and exchanging the
sums, $\EK F{XY}=\sum_pQ_p\otimes F(p_1+p_2)$. By \cref{lem:eigenprojection}(b) for $Y$,
$\Proj{p_1}X=\sum_{p_2}Q_p$, hence $\EK FX=\sum_pQ_p\otimes F(p_1)$; likewise
$\EK FY=\sum_pQ_p\otimes F(p_2)$, using $\sum_{p_1}\Proj{p_1}X=1$. By \cref{lem:rankcalc}(e),
\[
\EK F{XY}-\EK FX-\EK FY=\sum_{p\in(\Zm m)^2}Q_p\otimes\dfc F{p_1}{p_2}.
\]
For $p,q\in(\Zm m)^2$, $\Proj{p_2}Y$ commutes with $\Proj{q_1}X$ by \cref{lem:eigenprojection}(f),
so $Q_pQ_q=\Proj{p_1}X\Proj{q_1}X\,\Proj{p_2}Y\Proj{q_2}Y$, which by
\cref{lem:eigenprojection}(d) is $Q_p$ if $p=q$ and $0$ otherwise. Since
$\rk\dfc F{p_1}{p_2}\le\rho$, \cref{lem:kronecker}(b) with $\iota=(\Zm m)^2$ gives the bound.

(c) Put $Z=XY^{-1}$. Then $Z$ commutes with $Y$, $Z^m=X^mY^{-m}=1$ and $ZY=X$, so (b) for $Z$ and
$Y$ bounds the rank of $\EK FX-\EK FZ-\EK FY$ by $\card D\rho$. The matrix of the claim is its
negative, which has the same rank by \cref{lem:rankcalc}(c).
\end{proof}

\begin{lemma}\label{lem:chain}
Let $m\ge1$, let $\zeta\in K$ be a primitive $m$-th root of unity, let $D$, $\alpha$, $\beta$ be
finite sets, $\rho\in\N$ and $F\colon\Zm m\to\Mat\alpha\beta K$ with $\rk\dfc Fa{a'}\le\rho$ for
all $a,a'\in\Zm m$. Let $\iota$ be a set, $Y\colon\iota\to\GL(D,K)$ and $\eta\colon\iota\to\Z$ with
$\eta_i\in\{-1,0,1\}$ and $Y_i^m=1$ for every $i$, and such that $Y_i$ and $Y_j$ commute for all
$i,j\in\iota$. Then for every finite list $\langle i_0,\dots,i_{s-1}\rangle$ of elements of $\iota$
and every $U\in\GL(D,K)$ with $U^m=1$ that commutes with every $Y_i$,
\[
\rk\Bigl(\EK F{U\,Y_{i_0}^{\eta_{i_0}}\cdots Y_{i_{s-1}}^{\eta_{i_{s-1}}}}-\EK FU
-\sum_{r=0}^{s-1}\eta_{i_r}\EK F{Y_{i_r}}\Bigr)
\le\sum_{r=0}^{s-1}\ind{\eta_{i_r}\ne0}\,\card D\rho .
\]
\end{lemma}

\begin{proof}
By induction on the list, for all $U$ at once; for the empty list the matrix is $0$. For a list
$\langle i\rangle$ followed by a list $l$, put $U'=UY_i^{\eta_i}$. Since $U$ and $Y_i$ commute with
each other and with every $Y_j$, $U'^m=1$ and $U'$ commutes with every $Y_j$. The matrix of the claim
is the sum of the matrix of the claim for $l$ and $U'$, of rank at most
$\sum_{j\in l}\ind{\eta_j\ne0}\card D\rho$ by induction, and of
$\EK F{U'}-\EK FU-\eta_i\EK F{Y_i}$. The latter is $0$ if $\eta_i=0$, and has rank at most
$\card D\rho$ by \cref{prop:calculus}(b) if $\eta_i=1$ and by \cref{prop:calculus}(c) if
$\eta_i=-1$. \Cref{lem:rankcalc}(c) adds the two bounds.
\end{proof}

\subsection{A rank certificate}\label{sec:rank-certificate}

\begin{theorem}\label{thm:certificate}
Let $m\ge1$, let $\zeta\in K$ be a primitive $m$-th root of unity, let $\alpha$ and $\beta$ be finite
sets, $\rho\in\N$ and $F\colon\Zm m\to\Mat\alpha\beta K$ with $\rk\dfc Fa{a'}\le\rho$ for all
$a,a'\in\Zm m$. Let $p,q\in\N$ and let $t,h\colon E\to V$ be a graph with vertex set $V=\nset p$
and edge set $E=\nset q$, with $t(g)\ne h(g)$ for every $g\in E$, in which every vertex $v\in V$ is
the head $h(g)$ of some edge $g$. Let $D$ be a nonempty finite set, $X\colon E\to\GL(D,K)$ and
$b\colon V\to\Zm m$ such that
\begin{enumerate}[label=(\roman*)]
\item $X_g^m=1$ for every $g\in E$;
\item $X_g$ and $X_{g'}$ commute whenever $g$ and $g'$ are both incident to some vertex $v$;
\item $\oprod_{g\in\nset q}X_g^{\Inc th(v,g)}=\zeta^{\val b_v}1_D$ for every $v\in V$.
\end{enumerate}
Then
\[
\rk\sum_{v\in V}F(b_v)\le\rho\sum_{v\in V}\bigl(\dg th(v)\tm1\bigr).
\]
\end{theorem}

\begin{proof}
Write $I=\Inc th$. Its entries lie in $\{-1,0,1\}$. Since $I(v,g)=0$ when $g$ is not incident to
$v$, and $I(v,g)=\pm1$ when $g$ is incident to $v$ and there are no loops (\cref{sec:graphs}),
$I(v,g)\ne0$ if and only if $g$ is incident to $v$.

Step 1 (one vertex). Fix $v\in V$; we show
\begin{equation*}\tag{$**$}
\rk\Bigl(1_D\otimes F(b_v)-\sum_{g\in E}I(v,g)\,\EK F{X_g}\Bigr)\le(\dg th(v)-1)\,\card D\rho .
\end{equation*}
Choose $g_0$ with $h(g_0)=v$. Since $t(g_0)\ne v$, $I(v,g_0)=1$; in particular $\dg th(v)\ge1$. Put
$Y_g=1$ if $I(v,g)=0$ and $Y_g=X_g$ otherwise. Then $Y_g^{I(v,g)}=X_g^{I(v,g)}$,
$I(v,g)\EK F{Y_g}=I(v,g)\EK F{X_g}$ and $Y_g^m=1$ for every $g$, and by (ii) the $Y_g$ pairwise
commute and $X_{g_0}$ commutes with every $Y_g$, since $Y_g=X_g$ only for edges $g$ incident to
$v$. This replacement is needed because \cref{lem:chain} asks a whole family to commute, while (ii)
gives commutation only for edges at a common vertex. For the same reason the factors
$X_g^{I(v,g)}$ of the product in (iii) pairwise commute, so the product does not depend on the order
of its factors. Let $l$ be the list $\langle0,\dots,q-1\rangle$ with the entry $g_0$ removed; moving
$g_0$ to the front gives
\[
\zeta^{\val b_v}1_D=X_{g_0}\oprod_{g\in l}Y_g^{I(v,g)},\qquad
\sum_{g\in E}I(v,g)\EK F{X_g}=\EK F{X_{g_0}}+\sum_{g\in l}I(v,g)\EK F{Y_g}.
\]
Exactly $\dg th(v)$ edges $g$ have $I(v,g)\ne0$, among them $g_0$, so exactly $\dg th(v)-1$ entries
of $l$ do. Now \cref{lem:chain}, with $\iota=E$, the family $Y$, $\eta=I(v,\cdot)$, the list $l$ and
$U=X_{g_0}$, gives
\[
\rk\Bigl(\EK F{\zeta^{\val b_v}1_D}-\EK F{X_{g_0}}-\sum_{g\in l}I(v,g)\EK F{Y_g}\Bigr)
\le(\dg th(v)-1)\card D\rho,
\]
and $\EK F{\zeta^{\val b_v}1_D}=1_D\otimes F(b_v)$ by \cref{prop:calculus}(a). By the two identities
above this is $(**)$.

Step 2 (summing over the vertices). Every column of an incidence matrix sums to $0$
(\cref{sec:graphs}), so by \cref{lem:rankcalc}(e)
\[
\sum_{v\in V}\Bigl(1_D\otimes F(b_v)-\sum_{g\in E}I(v,g)\EK F{X_g}\Bigr)
=1_D\otimes\sum_vF(b_v)-\sum_g\Bigl(\sum_vI(v,g)\Bigr)\EK F{X_g}=1_D\otimes\sum_vF(b_v).
\]
By \cref{lem:kronecker}(a), \cref{lem:rankcalc}(c) and $(**)$,
\[
\card D\cdot\rk\sum_vF(b_v)\le\rk\Bigl(1_D\otimes\sum_vF(b_v)\Bigr)
\le\sum_v(\dg th(v)-1)\card D\rho=\card D\cdot\rho\sum_v(\dg th(v)-1).
\]
Since $D$ is nonempty, $\card D>0$, and the factor $\card D$ cancels in this inequality of natural
numbers.
\end{proof}

\section{Rank stability on the integers}\label{sec:integers}

This section proves \cref{thm:nearadditive} and then gives two variants and a lower bound for
the constant. Subtracting the additive map $a\mapsto af(1)$ from $f$ gives a map $h$ with $h(1)=0$ and
the same defects, and it suffices to bound $\rk h(N)$ for $N\in\N$, since a negative argument costs
$2r$ more (\cref{lem:reductions}). For $N\ge2$ with $N\ne0$ in $k$, the image of $h(N)$ is
compressed to a square matrix model $g$ with $g(N)$ invertible (\cref{lem:matrixmodel}), and
subtracting $(\val j)N^{-1}g(N)$ turns $g$ into a map on $\Zm N$ whose defects have rank at most
$2r$ and whose value at $1$ is invertible (\cref{lem:periodic}). The permutation solutions of
\cref{thm:permsolution} for the prism over $K_{3,3}$, with right-hand side $1$ at one vertex and $0$
elsewhere, are carried by the monomial representation to matrices over a field that contains a
primitive $N$-th root of unity, and \cref{thm:certificate} then bounds the size of the invertible
matrix by $73r$ (\cref{prop:dimension}). The remaining arguments $N$ are reached by one step
(\cref{prop:nonnegative}).

Throughout the section $k$ is a field and $L$ and $M$ are vector spaces over $k$; ranks of linear
maps are cardinal numbers (\cref{sec:conventions}).

\subsection{Elementary reductions and a finite model}\label{sec:integers-reductions}

\begin{lemma}\label{lem:reductions}
\begin{enumerate}[label=(\alph*)]
\item For all $f,g\in\Hom_k(L,M)$, $\rk(-g)=\rk g$ and $\rk(f-g)\le\rk f+\rk g$.
\item For every map $f\colon\Z\to\Hom_k(L,M)$ and all $a,c\in\Z$,
\[
\bigl(f(a+c)-(a+c)f(1)\bigr)-\bigl(f(a)-af(1)\bigr)-\bigl(f(c)-cf(1)\bigr)=f(a+c)-f(a)-f(c).
\]
\end{enumerate}
Let $r\in\N$ and $h\colon\Z\to\Hom_k(L,M)$ with $\rk\dfc hac\le r$ for all $a,c\in\Z$.
\begin{enumerate}[label=(\alph*),resume]
\item $\rk h(0)\le r$.
\item If $h(1)=0$, then $\rk h(j)\le\rk h(j+1)+r$ and $\rk h(j+1)\le\rk h(j)+r$ for every
$j\in\Z$, and $\rk h(N)\le(N+1)r$ for every $N\in\N$.
\item $\rk h(j)\le\rk h(-j)+2r$ for every $j\in\Z$.
\end{enumerate}
\end{lemma}

\begin{proof}
Part (a) holds because $-g$ and $g$ have the same image and the image of a sum lies in the sum of
the images, and (b) because $(a+c)f(1)=af(1)+cf(1)$. Parts (c) to (e) follow from (a) and the
identities $h(0)=-\dfc h00$, $h(j+1)=h(j)+\dfc hj1$ (when $h(1)=0$) and
$h(j)=h(0)-h(-j)-\dfc hj{-j}$; the bound $\rk h(N)\le(N+1)r$ follows from (c) and (d) by induction
on $N$.
\end{proof}

\begin{lemma}\label{lem:matrixmodel}
Let $r,N,n\in\N$ and let $h\colon\Z\to\Hom_k(L,M)$ be a map with $h(1)=0$, $\rk\dfc hac\le r$ for
all $a,c\in\Z$, and $\rk h(N)=n$. Then there is a map $g\colon\N\to\Mat nnk$ such that $g(1)=0$,
$g(N)$ is invertible, and $\rk\dfc gac\le r$ for all $a,c\in\N$ with $a\le N$ and $c\le N$.
\end{lemma}

\begin{proof}
Let $R\subseteq M$ be the image of $h(N)$, of dimension $n$. Choose a complement $L'$ of the kernel
of $h(N)$ in $L$ and a projection $\pi\colon M\to R$ onto $R$; then $h(N)$ restricts to an
isomorphism $e\colon L'\to R$. For $a\in\N$ let $g(a)$ be the matrix of the restriction of
$\pi\circ h(a)$ to $L'$, with respect to a basis $(w_i)_{i\in\nset n}$ of $R$ and the basis
$(e^{-1}(w_i))_{i\in\nset n}$ of $L'$. Then $g(1)=0$ and $g(N)=1$, and $\dfc gac$ is the matrix of
the restriction of $\pi\circ\dfc hac$ to $L'$, whose rank is at most $\rk\dfc hac\le r$, since
composing with linear maps does not increase rank.
\end{proof}

\subsection{Periodic extension}\label{sec:integers-periodic}

\begin{definition}\label{def:periodic}
Let $k$ and $K$ be fields, $\varphi\colon k\to K$ a ring homomorphism, $n,N\in\N$ and
$g\colon\N\to\Mat nnk$. For $j\in\Zm N$ put
\[
\Per gN(j)=\varphi\bigl(g(\val j)-(\val j)N^{-1}\,g(N)\bigr)\in\Mat nnK,
\]
where $(\val j)N^{-1}\in k$ is the quotient of the images of $\val j$ and $N$ in $k$, read as $0$ if
$N=0$ in $k$, and $\varphi$ is applied entry by entry. The homomorphism $\varphi$ is fixed by the
context and omitted from the notation.
\end{definition}

\begin{lemma}\label{lem:periodic}
Let $k$ and $K$ be fields, $\varphi\colon k\to K$ a ring homomorphism, $n,N,r\in\N$ and
$g\colon\N\to\Mat nnk$.
\begin{enumerate}[label=(\alph*)]
\item If $N\ge1$, $N\ne0$ in $k$, and $\rk\dfc gac\le r$ for all $a,c\in\N$ with $a\le N$ and
$c\le N$, then $\rk\dfc{\Per gN}{a}{c}\le2r$ for all $a,c\in\Zm N$.
\item If $N\ge2$, $N\ne0$ in $k$, $g(1)=0$ and $g(N)$ is invertible, then $\rk\Per gN(1)=n$.
\item If $N\ge1$ and $\rk\dfc gac\le r$ for all $a,c\in\N$ with $a\le N$ and $c\le N$, then
$\rk\Per gN(0)\le r$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Write $F=\Per gN$, $\alpha=\val a$ and $\gamma=\val c$, so that $\alpha,\gamma<N$. Since $\varphi$
is additive and does not increase rank (\cref{lem:rankcalc}(d)), it suffices to bound the rank of
\[
E=\bigl(g(\val(a+c))-\tfrac{\val(a+c)}N g(N)\bigr)-\bigl(g(\alpha)-\tfrac\alpha Ng(N)\bigr)
-\bigl(g(\gamma)-\tfrac\gamma Ng(N)\bigr),
\]
with the quotients taken in $k$. If $\alpha+\gamma<N$, then $\val(a+c)=\alpha+\gamma$, the terms in
$g(N)$ cancel and $E=\dfc g\alpha\gamma$. Otherwise $\val(a+c)=\alpha+\gamma-N$, and since $N\ne0$
in $k$ the coefficients of $g(N)$ add up to $\frac{\alpha+\gamma-N}N-\frac\alpha N-\frac\gamma N=-1$,
so that, writing $g(\alpha+\gamma)=g\bigl((\alpha+\gamma-N)+N\bigr)$,
\[
E=g(\alpha+\gamma-N)-g(\alpha)-g(\gamma)+g(N)=\dfc g\alpha\gamma-\dfc g{\alpha+\gamma-N}N.
\]
All four arguments are at most $N$, so $\rk E\le2r$ by \cref{lem:rankcalc}(c).

(b) Since $N\ge2$, $\val1=1$, and $g(1)=0$ gives $\Per gN(1)=\varphi\bigl(-N^{-1}g(N)\bigr)$, the
image of a matrix with nonzero determinant $(-N^{-1})^n\det g(N)$; it is therefore invertible and has
rank $n$.

(c) $\Per gN(0)=\varphi(g(0))$ and $g(0)=-\dfc g00$, so (c) follows from \cref{lem:rankcalc}(c),(d).
\end{proof}

\subsection{The prism over \texorpdfstring{$K_{3,3}$}{K33} and the final estimates}\label{sec:integers-proof}

\begin{definition}\label{def:k33}
The graph \emph{$K_{3,3}$} is the graph $\tK,\hK\colon E\to V$ with vertex set $V=\nset6$ and edge set
$E=\nset9$ whose edges have the tails and heads
\[
\begin{array}{c|ccccccccc}
e&0&1&2&3&4&5&6&7&8\\\hline
\tK(e)&0&1&2&4&5&3&0&1&2\\
\hK(e)&3&4&5&0&1&2&5&3&4
\end{array}
\]
\end{definition}

\begin{lemma}\label{lem:k33}
The graph $(\tK,\hK)$ is simple and triangle-free, and $\dg\tK\hK(v)\ge3$ for every $v\in V$. Its
prism $(\pr\tK,\pr\hK)$ satisfies: for every $i\in\pr V$ there is $g\in\pr E$ with $\pr\hK(g)=i$, and
\[
\sum_{i\in\pr V}\bigl(\dg{\pr\tK}{\pr\hK}(i)\tm1\bigr)=36.
\]
\end{lemma}

\begin{proof}
Every edge joins a vertex of $\{0,1,2\}$ to a vertex of $\{3,4,5\}$, the nine pairs
$\{\tK(e),\hK(e)\}$ are distinct, and each vertex lies in three of them; so the graph is simple,
bipartite and hence triangle-free, and every vertex has degree $3$. By \cref{lem:prismmatrix}(a),(b)
the edges of the prism at $\vlo v$ are the three bottom copies of the edges at $v$ and $\evert v$,
and similarly at $\vhi v$, so each of the twelve vertices of the prism has degree $4$ and the sum is
$12\cdot3=36$. Since $\hK(0),\dots,\hK(5)$ are $3,4,5,0,1,2$, every $\vlo v$ is the head of a bottom
edge, and every $\vhi v$ is the head of $\evert v$.
\end{proof}

\begin{proposition}\label{prop:dimension}
Let $k$ be a field, $r,N,n\in\N$ with $N\ge2$ and $N\ne0$ in $k$, and let $g\colon\N\to\Mat nnk$
satisfy $g(1)=0$, $g(N)$ invertible, and $\rk\dfc gac\le r$ for all $a,c\in\N$ with $a\le N$ and
$c\le N$. Then $n\le73r$.
\end{proposition}

\begin{proof}
Since $N\ne0$ in $k$, the $N$-th cyclotomic field $K$ of $k$, the splitting field over $k$ of the
$N$-th cyclotomic polynomial, contains a primitive $N$-th root of unity $\zeta$. Let
$\varphi\colon k\to K$ be the canonical embedding and $F=\Per gN\colon\Zm N\to\Mat nnK$ the map of
\cref{def:periodic} formed with $\varphi$; by \cref{lem:periodic}(a), $\rk\dfc Fac\le2r$ for all
$a,c\in\Zm N$.

Let $b\in\Z^{\pr V}$ have $b_{\vlo0}=1$ and $b_i=0$ for
the other eleven vertices $i$ of the prism over $K_{3,3}$. By \cref{lem:k33} the graph $(\tK,\hK)$ is
admissible, so \cref{thm:permsolution}, with the orientation $\sigma_g=+1$ for all $g$ and the
modulus $N$, gives a finite nonempty set $D$ and permutations $X_g$ of $D\times\Zm N$ such that
$(X,\sh DN)$ is a group solution modulo $N$ of $\Pstd\tK\hK x=b$, since for $\sigma_g=+1$ the matrix $\PInc\tK\hK\sigma$ is
$\Pstd\tK\hK=\Inc{\pr\tK}{\pr\hK}$ (\cref{lem:prismmatrix}(e)).
By \cref{prop:unitary}(a) it is a group solution in $G_{D,N}$. Since $\zeta^N=1$, the monomial
homomorphism $\pi\mapsto\Mon\zeta\pi$ of \cref{def:monomial}(a) is a homomorphism of monoids from
the group $G_{D,N}$ to $\Mat DDK$, so it takes values in $\GL(D,K)$; call it $\psi$. By
\cref{lem:functorial}(a), $(\psi(X_g))_g$ and $\psi(\sh DN)$ form a group solution modulo $N$ of
$\Inc{\pr\tK}{\pr\hK}x=b$ in $\GL(D,K)$.

We apply \cref{thm:certificate} with $m=N$, $\rho=2r$, the prism over $K_{3,3}$ with its $12$
vertices and $24$ edges, the matrices $\psi(X_g)$ and the right-hand side $b$ read in $\Zm N$. The
prism has no loops by \cref{lem:prismmatrix}(c), and every vertex is a head by \cref{lem:k33}.
Condition (i) of \cref{thm:certificate} is condition (i) of the group solution. For (ii), edges $g$
and $g'$ incident to a vertex $i$ have $\Inc{\pr\tK}{\pr\hK}(i,g)\ne0\ne\Inc{\pr\tK}{\pr\hK}(i,g')$,
since $I(v,e)=\pm1$ when $e$ is incident to $v$ and there are no loops (\cref{sec:graphs}), so
$\psi(X_g)$ and $\psi(X_{g'})$ commute by condition (iii). For (iii), condition (iv) of the group
solution, \cref{lem:shiftpow}(c) and \cref{lem:monomial}(b) give
\[
\oprod_{g}\psi(X_g)^{\Inc{\pr\tK}{\pr\hK}(i,g)}=\psi\bigl(\sh DN^{b_i}\bigr)
=\Mon\zeta{\shH DN(b_i)}=\zeta^{\val(b_i)}1_D .
\]
\Cref{thm:certificate} and \cref{lem:k33} now give $\rk\sum_iF(b_i)\le2r\cdot36=72r$.

The vertex $\vlo0$ contributes $F(1)$ and each of the other eleven vertices contributes $F(0)$, so
$\sum_iF(b_i)=F(1)+11F(0)$. By \cref{lem:periodic}(b),(c), $\rk F(1)=n$ and $\rk F(0)\le r$, and by
\cref{lem:rankcalc}(c),
\[
n=\rk\Bigl(\sum_iF(b_i)-11F(0)\Bigr)\le\rk\sum_iF(b_i)+\rk F(0)\le72r+r=73r.\qedhere
\]
\end{proof}

\begin{proposition}\label{prop:nonnegative}
Let $k$ be a field, $L$ and $M$ vector spaces over $k$, $r\in\N$ and $h\colon\Z\to\Hom_k(L,M)$ with
$h(1)=0$ and $\rk\dfc hac\le r$ for all $a,c\in\Z$. Then $\rk h(N)\le74r$ for every $N\in\N$.
\end{proposition}

\begin{proof}
Let first $N\ge2$ with $N\ne0$ in $k$. By \cref{lem:reductions}(d), $\rk h(N)\le(N+1)r$, so $\rk h(N)$
is a natural number $n$; \cref{lem:matrixmodel} gives a map $g$ that satisfies the hypotheses of
\cref{prop:dimension}, and so $\rk h(N)\le73r$. For $N=0$, $\rk h(0)\le r$ by
\cref{lem:reductions}(c), and for $N=1$, $h(1)=0$. If $N\ge2$ and $N=0$ in $k$, then $N+1\ge2$ and $N+1=1\ne0$
in $k$, so $\rk h(N)\le\rk h(N+1)+r\le73r+r$ by \cref{lem:reductions}(d).
\end{proof}

\begin{proof}[Proof of \cref{thm:nearadditive}]
Put $h(a)=f(a)-af(1)$ for $a\in\Z$. Then $h(1)=0$, and by \cref{lem:reductions}(b) the defects of
$h$ are those of $f$. Let $N\in\N$. By \cref{prop:nonnegative}, $\rk(f(N)-Nf(1))=\rk h(N)\le74r$, and
by \cref{lem:reductions}(e), $\rk(f(-N)+Nf(1))=\rk h(-N)\le\rk h(N)+2r\le76r$.

The proof gives more on the nonnegative integers: $\rk(f(j)-jf(1))\le74r$ for every $j\in\N$, and
$\rk(f(j)-jf(1))\le73r$ for every $j\in\N$ with $j\ge2$ and $j\ne0$ in $k$. The first bound is
\cref{prop:nonnegative} for $h$, and the second is the first case of its proof.
\end{proof}

\subsection{Variants and the constant}\label{sec:integers-variants}

The estimates of the proof also hold under a defect bound that is asked only when the summands and
their sum lie in an interval.

\begin{proposition}\label{cor:interval}
Let $k$ be a field, $L$ and $M$ vector spaces over $k$, $r,N\in\N$ and $f\colon\Z\to\Hom_k(L,M)$.
\begin{enumerate}[label=(\alph*)]
\item If $\rk(f(a+c)-f(a)-f(c))\le r$ for all $a,c\in\N$ with $a+c\le N$, then
$\rk(f(j)-jf(1))\le74r$ for every $j\in\N$ with $j\le N$.
\item If $\rk(f(a+c)-f(a)-f(c))\le r$ for all $a,c\in\Z$ with $\abs a\le N$, $\abs c\le N$ and
$\abs{a+c}\le N$, then $\rk(f(j)-jf(1))\le76r$ for every $j\in\Z$ with $\abs j\le N$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) Let $h(a)=f(a)-af(1)$; by \cref{lem:reductions}(b), $h(1)=0$ and $\rk\dfc hac\le r$ for
$a,c\in\N$ with $a+c\le N$. The identities $h(0)=-\dfc h00$ and $h(i+1)=h(i)+\dfc hi1$ give
$\rk h(0)\le r$, $\rk h(i+1)\le\rk h(i)+r$ for $i+1\le N$, and hence $\rk h(j)\le(j+1)r$ for
$j\le N$. Let $2\le i\le N$ with $i\ne0$ in $k$. Then $\rk h(i)$ is a natural number $n$, and the
construction in the proof of \cref{lem:matrixmodel} gives $g\colon\N\to\Mat nnk$ with $g(1)=0$,
$g(i)$ invertible and $\rk\dfc gac\le r$ for $a,c\in\N$ with $a+c\le i$. The proof of
\cref{prop:dimension} with $i$ in place of $N$ uses the defects of $g$ only through
\cref{lem:periodic}(a),(c), and these hold under this weaker bound: (c) uses $\dfc g00$, and in the
proof of (a) the case $\alpha+\gamma<i$ uses $\dfc g\alpha\gamma$, while for $\alpha+\gamma\ge i$
\[
E=\dfc g\alpha{i-\alpha}-\dfc g{i-\alpha}{\alpha+\gamma-i},
\]
where all summands and both sums lie in $[0,i]$. So $\rk h(i)\le73r$. Now let $j\le N$. If $j=0$,
then $\rk h(j)\le r$; if $j=1$, then $h(j)=0$; if $j\ge2$ and $j\ne0$ in $k$, then
$\rk h(j)\le73r$. If $j\ge1$ and $j=0$ in $k$, then $j=i+1$ with $i\ne0$ in $k$, so $i\ge1$, and
$\rk h(j)\le\rk h(i)+r\le74r$.

(b) The hypothesis of (b) implies that of (a), which gives the bound $74r$ for $0\le j\le N$, and
$\rk f(0)\le r$ since $f(0)=-\dfc f00$. For $1\le n\le N$,
\[
f(-n)+nf(1)=f(0)-\bigl(f(n)-nf(1)\bigr)-\bigl(f(-n+n)-f(-n)-f(n)\bigr),
\]
so $\rk(f(-n)+nf(1))\le r+74r+r=76r$ by \cref{lem:reductions}(a).
\end{proof}

The proof of \cref{prop:dimension} bounds near-additive maps on the cyclic group $\Zm N$, and it
gives the following bound for them.

\begin{proposition}\label{cor:cyclic}
Let $K$ be a field, $N\in\N$ with $N\ne0$ in $K$, $\alpha$ and $\beta$ finite sets, $\rho\in\N$ and
$F\colon\Zm N\to\Mat\alpha\beta K$ with $\rk(F(a+c)-F(a)-F(c))\le\rho$ for all $a,c\in\Zm N$. Then
$\rk F(c)\le37\rho$ for every $c\in\Zm N$.
\end{proposition}

\begin{proof}
Since $N\ne0$ in $K$, $N\ge1$, and the $N$-th cyclotomic field $K'$ of $K$ contains a primitive
$N$-th root of unity $\zeta$; let $\varphi\colon K\to K'$ be the canonical embedding. By
\cref{lem:rankcalc}(b) there are matrices $S$ and $T$ over $K$ with $SF(c)T=1_{\nset{\rk F(c)}}$;
then $\varphi(S)\varphi(F(c))\varphi(T)=1_{\nset{\rk F(c)}}$, so $\rk F(c)\le\rk\varphi(F(c))$. The
defects of $F'=\varphi\circ F$ are the images of those of $F$ and have rank at most $\rho$ by
\cref{lem:rankcalc}(d). Let $b\in\Z^{\pr V}$ have $b_{\vlo0}=\val c$ and $b_i=0$ for the other
vertices $i$ of the prism over $K_{3,3}$. The second and third paragraphs of the proof of
\cref{prop:dimension}, with $K'$, $F'$, $\rho$ and this $b$ in place of $K$, $F$, $2r$ and the $b$
defined there, give
$\rk\sum_iF'(b_i)\le36\rho$. Since $b_{\vlo0}=c$ in $\Zm N$, this sum is $F'(c)+11F'(0)$, and
$\rk F'(0)\le\rho$ since $F'(0)=-\dfc{F'}00$. By \cref{lem:rankcalc}(c),
$\rk\varphi(F(c))\le36\rho+\rho=37\rho$.
\end{proof}

\paragraph{The constant.} The constant of \cref{thm:nearadditive} is bounded from below by the
following proposition, which repeats an example of Draisma, Eggermont, Seynnaeve, Tairi and Ventura for
Hamming weights with $r=1$ and the value $3$ \cite[Example~1.10, p.~845]{DESTV2024}.

\begin{proposition}\label{cor:lowerbound}
\begin{enumerate}[label=(\alph*)]
\item For every $r\in\N$ there are $f\colon\Z\to\Mat{3r}{3r}{\mathbb Q}$ with
$\rk(f(a+c)-f(a)-f(c))\le r$ for all $a,c\in\Z$ and $j\in\Z$ with $\rk(f(j)-jf(1))=3r$.
\item Let $C\in\N$ be such that $\rk(f(j)-jf(1))\le C$ for every $j\in\Z$ and every
$f\colon\Z\to\Mat33{\mathbb Q}$ with $\rk(f(a+c)-f(a)-f(c))\le1$ for all $a,c\in\Z$. Then $C\ge3$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) Take Example~1.10 of Draisma and coauthors with $\alpha_x=\ind{5\mid x}$, and repeat each coordinate
$r$ times on the diagonal: let $s(x)=\bigl(\lfloor(2x+2)/5\rfloor,\lfloor(x+2)/5\rfloor,\ind{5\mid x}\bigr)$
for $x\in\Z$, whose first two coordinates are $2x/5$ and $x/5$ rounded to the nearest integer, and
let $f(x)$ be the diagonal matrix indexed by $\nset3\times\nset r$, identified with $\nset{3r}$, with
the entry $s(x)_i$ at $(i,p)$. A check of the residues of $a$ and $c$ modulo $5$ shows that at most
one coordinate of $s(a+c)-s(a)-s(c)$ is nonzero, so every defect of $f$ is diagonal with at most $r$
nonzero entries. Since $s(1)=0$ and $s(5)=(2,1,1)$, $f(5)-5f(1)=f(5)$ has rank $3r$. (b) Apply (a)
with $r=1$.
\end{proof}

\section{Open questions}\label{sec:open}

\begin{enumerate}[label=(\arabic*)]
\item Which finite simple graphs $B$ have the property that $B\square K_2$ admits finite-dimensional
operator solutions for every modulus and every vertex weighting? In particular, determine the
minor-minimal connected bases with this property.
\item What is the least dimension of a finite-dimensional operator solution modulo $m$ of the
incidence system of an orientation of the prism over the Petersen graph, as a function of $m$ and of
the right-hand side?
\item What is the least real number $C$ such that for every field $k$, all vector spaces $L$ and $M$
over $k$, every $r\in\N$ and every map $f\colon\Z\to\Hom_k(L,M)$ with
$\rk(f(a+c)-f(a)-f(c))\le r$ for all $a,c\in\Z$, we have $\rk(f(j)-jf(1))\le Cr$ for every $j\in\Z$?
\end{enumerate}

\section*{Disclosure on AI Use}

AI systems were used in this work under the author's direction. The proofs were found and
formalised in Lean~4 with large language models, and the Lean kernel checked every formalised
statement. The text was drafted with Claude (Anthropic) from the formal proofs, and the literature
search and the reference list were prepared with its assistance. The author assumes responsibility
for all content.

\printbibliography

\appendix
\crefalias{section}{appendix}

\section{Minor models}\label{app:minors}

Let $B$ and $B'$ be graphs with vertex sets
$V$ and $V'$. A \emph{minor model} of $B'$ in $B$ is a map $\beta\colon V\to V'\cup\{\ast\}$ such
that for every $u\in V'$ the \emph{branch set} $\beta^{-1}(u)$ is nonempty and connected, that is,
any two of its elements $v,w$ are joined by a sequence $v=v_0,v_1,\dots,v_\ell=w$ of elements of
$\beta^{-1}(u)$ with $v_{i-1}\ne v_i$ and $v_{i-1}$ adjacent to $v_i$ for $1\le i\le\ell$, and such
that for every edge of $B'$ joining $u$ and $u'$ some edge of $B$ joins an element of $\beta^{-1}(u)$
and an element of $\beta^{-1}(u')$. The branch sets are pairwise disjoint, since $\beta$ is a map.
The graph $B'$ is a \emph{minor} of $B$ if a minor model exists.

The cube is the graph $t_{\mathrm Q},h_{\mathrm Q}\colon\nset{12}\to\nset8$, and $K_{1,2,2,2}$, with
the parts $\{0\}$, $\{1,2\}$, $\{3,4\}$, $\{5,6\}$, is the graph
$t_{\mathrm K'},h_{\mathrm K'}\colon\nset{18}\to\nset7$; their tails and heads are
\[
\begin{array}{c|cccccccccccc}
e&0&1&2&3&4&5&6&7&8&9&10&11\\\hline
t_{\mathrm Q}(e)&0&2&4&6&0&1&4&5&0&1&2&3\\
h_{\mathrm Q}(e)&1&3&5&7&2&3&6&7&4&5&6&7
\end{array}
\]
\[
\begin{array}{c|cccccccccccccccccc}
e&0&1&2&3&4&5&6&7&8&9&10&11&12&13&14&15&16&17\\\hline
t_{\mathrm K'}(e)&0&0&0&0&0&0&1&1&1&1&2&2&2&2&3&3&4&4\\
h_{\mathrm K'}(e)&1&2&3&4&5&6&3&4&5&6&3&4&5&6&5&6&5&6
\end{array}
\]
The graph $t_{\mathrm R},h_{\mathrm R}\colon\nset{18}\to\nset{11}$ has the tails and heads
\[
\begin{array}{c|cccccccccccccccccc}
e&0&1&2&3&4&5&6&7&8&9&10&11&12&13&14&15&16&17\\\hline
t_{\mathrm R}(e)&0&1&4&0&2&4&0&3&4&1&2&4&1&3&4&2&3&4\\
h_{\mathrm R}(e)&5&5&5&6&6&6&7&7&7&8&8&8&9&9&9&10&10&10
\end{array}
\]
and, up to the numbering, has one vertex for each row and each column of the magic rectangle of
\cite[Section~2]{vanDobbendeBruyn2026Magic} and one edge for each of its nonempty cells. The Heawood
graph is the graph $t_{\mathrm H},h_{\mathrm H}\colon\nset{21}\to\nset{14}$ in which, for $q\in\nset7$
and $i\in\nset3$, the edge $3q+i$ has the tail $(q+d_i)\bmod7$ and the head $7+q$, where
$(d_0,d_1,d_2)=(0,1,3)$; the vertex $p<7$ is the point $p$ of \cref{sec:intro-prisms} and the vertex
$7+q$ is the line $L_q$. The maps $\beta_{\mathrm H}$, $\beta_{\mathrm K'}$, $\beta_{\mathrm R}$ on
the vertex set of the prism over the Petersen graph and $\beta_{\mathrm Q}$ on the vertex set of the
prism over the cube are
\[
\begin{array}{c|cccccccccc}
v&0&1&2&3&4&5&6&7&8&9\\\hline
\beta_{\mathrm H}(v,-)&7&5&0&9&0&9&12&1&7&11\\
\beta_{\mathrm H}(v,+)&4&10&6&2&13&3&6&8&3&4\\
\beta_{\mathrm K'}(v,-)&3&2&6&5&6&2&6&5&0&3\\
\beta_{\mathrm K'}(v,+)&1&4&0&5&6&5&4&1&0&1\\
\beta_{\mathrm R}(v,-)&4&3&1&5&5&7&9&4&7&10\\
\beta_{\mathrm R}(v,+)&\ast&6&8&0&8&0&4&4&7&2
\end{array}
\]
\[
\begin{array}{c|cccccccc}
v&0&1&2&3&4&5&6&7\\\hline
\beta_{\mathrm Q}(v,-)&5&5&4&4&6&0&6&7\\
\beta_{\mathrm Q}(v,+)&8&1&4&9&2&2&10&3
\end{array}
\]

The Heawood graph, the graphs $(t_{\mathrm K'},h_{\mathrm K'})$ and $(t_{\mathrm R},h_{\mathrm R})$
and the prisms over the Petersen graph and over the cube are simple.

\begin{proposition}\label{cor:minor}
\begin{enumerate}[label=(\alph*)]
\item The map $\beta_{\mathrm H}$ is a minor model of the Heawood graph $(t_{\mathrm H},h_{\mathrm H})$
in the prism $(\pr\tP,\pr\hP)$ over the Petersen graph.
\item The map $\beta_{\mathrm K'}$ is a minor model of $(t_{\mathrm K'},h_{\mathrm K'})$ in the prism
$(\pr\tP,\pr\hP)$.
\item The map $\beta_{\mathrm R}$ is a minor model of $(t_{\mathrm R},h_{\mathrm R})$ in the prism
$(\pr\tP,\pr\hP)$.
\item The map $\beta_{\mathrm Q}$ is a minor model of $(t_{\mathrm R},h_{\mathrm R})$ in the prism
$(\pr{t_{\mathrm Q}},\pr{h_{\mathrm Q}})$ over the cube.
\end{enumerate}
In particular the Heawood graph, $K_{1,2,2,2}$ and $(t_{\mathrm R},h_{\mathrm R})$ are minors of the
prism over the Petersen graph, and $(t_{\mathrm R},h_{\mathrm R})$ is a minor of the prism over the
cube.
\end{proposition}

\begin{proof}
The four assertions concern finitely many vertices and edges and are checked case by case from the
tables above, \cref{def:petersen} and \cref{def:prism}. In each case every value $u$ is taken by
$\beta$, every branch set $\beta^{-1}(u)$ is connected through edges of the prism inside it (in~(a)
every branch set has one or two elements, and the two elements are adjacent), and for every edge of
the minor joining $u$ and $u'$ one finds an edge of the prism whose ends lie in $\beta^{-1}(u)$ and in
$\beta^{-1}(u')$.
\end{proof}

\section{Correspondence with the Lean development}\label{app:lean}

Each row lists the declarations corresponding to the numbered result, including definitions and
auxiliary declarations where the printed statement combines several facts, and the files that
contain them. A declaration in a file \texttt{B0074/\dots} belongs to batch \texttt{B0074} of
\cite{clarelab2026math} at commit \texttt{\StrLeft{\rev}{8}}, and a declaration in a file
\texttt{P0023/\dots} belongs to the Lake project \texttt{papers/P0023/lean} of \cite{li2026math}.

A path such as \texttt{B0074/Statements/Main.lean} denotes the file
\path{batches/B0074/B0074/Statements/Main.lean} of \cite{clarelab2026math} at commit
\href{https://github.com/clareLab/math/tree/\rev}{\texttt{\StrLeft{\rev}{8}}}, the commit of the tag
\texttt{B0074}, and the names in it are relative to the namespace \texttt{B0074}. A path such as
\texttt{P0023/Theorems.lean} denotes the file \path{papers/P0023/lean/P0023/Theorems.lean} of
\cite{li2026math}, and the names in it are relative to the namespace \texttt{P0023}.

The Lean statements use index sets of the form $\nset n$, written \texttt{Fin n}. A graph with vertex
set $V=\nset n$ and edge set $E=\nset k$ is a pair of maps from \texttt{Fin k} to \texttt{Fin n}, and its incidence
sign $\sgn ve$ is \texttt{incidence t h v e}. The vertex set $\pr V$ of the prism is
\texttt{Fin (n + n)}, with $\vlo v$ the element \texttt{Fin.castAdd n v} and $\vhi v$ the element
\texttt{Fin.natAdd n v}; the edge set $\pr E$ is \texttt{Fin (k + k + n)}, with $\elo e$ the element
\texttt{Fin.castAdd n (Fin.castAdd k e)}, $\ehi e$ the element \texttt{Fin.castAdd n (Fin.natAdd k e)}
and $\evert v$ the element \texttt{Fin.natAdd (k + k) v}. An orientation $\sigma$ of the prism is a
map from \texttt{Fin (k + k + n)} to \texttt{Bool}, with $\sigma_g=-1$ exactly when the map takes
the value \texttt{true} at $g$. The
subtraction of natural numbers in Lean is the truncated subtraction $\tm$ of the text.

\begin{small}\raggedright
\begin{itemize}[leftmargin=8.5em,labelwidth=8em,labelsep=0.5em,align=left,itemsep=0.1em]
\item[\cref{thm:prism}] \path{Statements.PrismOperatorSolutions}, \path{prism_operator_solutions}, \path{exists_prism_permutation_solution}, \path{IsGroupSolution.centralizer_shift}, \path{R0158}, \path{thm_prism}, \path{cor_group_solution}, \path{cor_prism_monomial}, in \path{B0074/Statements/Main.lean}, \path{B0074/Solutions.lean}, \path{B0074/Verify.lean}, \path{P0023/Theorems.lean}, \path{P0023/Prisms.lean}, \path{P0023/Report.lean}
\item[\cref{prop:k4}] \path{k4Tail}, \path{k4Head}, \path{k4_isSimple}, \path{k4_three_le_degree}, \path{k4_word}, \path{k4_prism_pow}, \path{k4_prism_no_solution}, in \path{P0023/Report.lean}
\item[\cref{thm:petersen}] \path{Statements.PetersenPrismOperatorSolutions}, \path{petersen_prism_operator_solutions}, \path{R0159}, \path{thm_petersen_prism}, in \path{B0074/Statements/Main.lean}, \path{B0074/Petersen.lean}, \path{B0074/Verify.lean}, \path{P0023/Theorems.lean}
\item[\cref{thm:nearadditive}] \path{Statements.NearAdditiveIntegers}, \path{near_additive_integers}, \path{R0160}, \path{thm_near_additive}, in \path{B0074/Statements/Main.lean}, \path{B0074/NearAdditive/Main.lean}, \path{B0074/Verify.lean}, \path{P0023/Theorems.lean}
\item[\cref{def:graph}] \path{Statements.incidence}, \path{Statements.degree}, \path{IsIncident}, \path{Joins}, in \path{B0074/Statements/Main.lean}, \path{B0074/Graph/Incidence.lean}
\item[\cref{def:simple}] \path{Statements.IsSimple}, \path{Statements.Adjacent}, \path{Statements.TriangleFree}, \path{TriangleFreeGraph}, \path{TriangleFreeGraph.loopless}, in \path{B0074/Statements/Main.lean}, \path{B0074/Graph/Incidence.lean}
\item[\cref{def:prism}] \path{Statements.prismTail}, \path{Statements.prismHead}, \path{Statements.prismIncidence}, \path{prismIncidence_false}, in \path{B0074/Statements/Main.lean}, \path{B0074/Graph/Incidence.lean}
\item[\cref{def:petersen}] \path{Statements.petersenTail}, \path{Statements.petersenHead}, in \path{B0074/Statements/Main.lean}
\item[\cref{def:groupsolution}] \path{IsGroupSolution}, in \path{B0074/GroupSolution.lean}
\item[\cref{def:unitarysolution}] \path{Statements.UnitarySolution}, in \path{B0074/Statements/Main.lean}
\item[\cref{def:shift}] \path{shiftHom}, \path{shiftHom_apply}, \path{shift}, in \path{B0074/Shift.lean}
\item[\cref{cor:classical}] \path{exists_potential}, \path{cor_classical_criterion}, \path{adjacent_reorient}, \path{prism_connected}, \path{cor_classical_criterion_prism}, in \path{P0023/Report.lean}
\item[\cref{lem:functorial}] \path{IsGroupSolution.map}, \path{IsGroupSolution.of_map}, \path{IsGroupSolution.reorient}, \path{map_list_prod_zpow}, in \path{B0074/GroupSolution.lean}
\item[\cref{lem:prismmatrix}] \path{incidence_prism_castAdd_left_left}, \path{incidence_prism_castAdd_left_right}, \path{incidence_prism_castAdd_right}, \path{incidence_prism_natAdd_left_left}, \path{incidence_prism_natAdd_left_right}, \path{incidence_prism_natAdd_right}, \path{isIncident_prism_castAdd}, \path{isIncident_prism_natAdd}, \path{prism_loopless}, \path{prism_row_castAdd}, \path{prism_row_natAdd}, \path{prismIncidence_false}, \path{prismIncidence_eq_reorient}, \path{finRange_add}, \path{prod_map_eq_of_nodup}, \path{prod_map_finRange_eq}, in \path{B0074/Graph/Incidence.lean}, \path{B0074/GroupSolution.lean}
\item[\cref{prop:assemble}] \path{prism_isGroupSolution}, in \path{B0074/Graph/Incidence.lean}
\item[\cref{lem:shiftpow}] \path{pow_val_add}, \path{pow_val_mul}, \path{shift_zpow}, \path{shift_pow}, \path{shift_pow_self}, in \path{B0074/Shift.lean}
\item[\cref{def:leftright}] \path{leftPerm}, \path{rightPerm}, \path{leftPerm_apply}, \path{rightPerm_apply}, in \path{B0074/Permutation/Prism.lean}
\item[\cref{lem:leftright}] \path{commute_rightPerm_shiftHom}, \path{leftPerm_eq_rightPerm_mul}, in \path{B0074/Permutation/Prism.lean}
\item[\cref{def:rowproduct}] \path{rowProduct}, in \path{B0074/Permutation/Prism.lean}
\item[\cref{prop:reduction}] \path{prism_isGroupSolution_of_orbitCocycle}, \path{map_list_prod_zpow}, \path{commute_list_prod_of_forall}, \path{prod_map_inv_zpow}, \path{prod_map_pow_eq_one}, in \path{B0074/Permutation/Prism.lean}, \path{B0074/GroupSolution.lean}
\item[\cref{cor:reductionconverse}] \path{cor_reduction_converse}, \path{map_list_prod_zpow}, \path{prod_map_inv_zpow}, in \path{P0023/Corollaries.lean}, \path{B0074/GroupSolution.lean}
\item[\cref{def:orbit}] \path{orbitRep}, \path{exists_apply_eq_orbitRep}, \path{exists_apply_orbitRep_eq}, \path{orbitCoord}, \path{orbitCoord_spec}, \path{CommutesWith}, \path{orbitCocycle}, in \path{B0074/Permutation/Orbit.lean}
\item[\cref{lem:cocycle}] \path{orbitRep_apply}, \path{orbitCoord_apply}, \path{apply_comm}, \path{orbitCocycle_mul}, in \path{B0074/Permutation/Orbit.lean}
\item[\cref{def:edgevector}] \path{Coordinates}, \path{TriangleFreeGraph.exists_isIncident}, \path{TriangleFreeGraph.baseEdge}, \path{TriangleFreeGraph.baseEdge_isIncident}, \path{TriangleFreeGraph.sign}, \path{TriangleFreeGraph.edgeVector}, in \path{B0074/Gluing/Vertex.lean}
\item[\cref{lem:edgevector}] \path{TriangleFreeGraph.sign_mul_self}, \path{TriangleFreeGraph.edgeVector_fst_of_ne}, \path{TriangleFreeGraph.edgeVector_snd_of_ne}, \path{TriangleFreeGraph.edgeVector_fst_baseEdge}, \path{TriangleFreeGraph.edgeVector_snd_baseEdge}, \path{TriangleFreeGraph.sum_sign_smul_edgeVector}, in \path{B0074/Gluing/Vertex.lean}
\item[\cref{lem:generalposition}] \path{TriangleFreeGraph.fst_eq_of_eq}, \path{TriangleFreeGraph.snd_eq_of_eq}, \path{TriangleFreeGraph.exists_isIncident_ne_ne}, \path{TriangleFreeGraph.eq_of_add_smul_edgeVector}, \path{TriangleFreeGraph.eq_zero_of_eq_add_smul}, \path{TriangleFreeGraph.eq_zero_of_add_smul_eq}, \path{TriangleFreeGraph.eq_zero_of_baseEdge}, \path{TriangleFreeGraph.eq_zero_of_ne}, in \path{B0074/Gluing/Vertex.lean}
\item[\cref{def:glued}] \path{TriangleFreeGraph.Glued}, in \path{B0074/Gluing/Set.lean}
\item[\cref{lem:glued}] \path{TriangleFreeGraph.glued_symm}, \path{TriangleFreeGraph.glued_trans}, \path{TriangleFreeGraph.gluing}, in \path{B0074/Gluing/Set.lean}
\item[\cref{def:gluedspace}] \path{TriangleFreeGraph.gluing}, \path{TriangleFreeGraph.GluedSpace}, \path{TriangleFreeGraph.embed}, in \path{B0074/Gluing/Set.lean}
\item[\cref{lem:charts}] \path{TriangleFreeGraph.glued_of_embed_eq}, \path{TriangleFreeGraph.embed_eq_of_glued}, \path{TriangleFreeGraph.exists_embed}, \path{TriangleFreeGraph.embed_injective}, \path{TriangleFreeGraph.embed_const}, \path{TriangleFreeGraph.embed_add_smul}, in \path{B0074/Gluing/Set.lean}
\item[\cref{def:translation}] \path{TriangleFreeGraph.translationMap}, \path{TriangleFreeGraph.translation}, in \path{B0074/Gluing/Set.lean}
\item[\cref{lem:translation}] \path{TriangleFreeGraph.glued_add_const}, \path{TriangleFreeGraph.translationMap_embed}, \path{TriangleFreeGraph.translationMap_translationMap}, \path{TriangleFreeGraph.translationMap_zero}, \path{TriangleFreeGraph.translation_injective_of_apply_eq}, in \path{B0074/Gluing/Set.lean}
\item[\cref{def:edgemap}] \path{TriangleFreeGraph.edgeMap}, \path{TriangleFreeGraph.edgeHom}, \path{TriangleFreeGraph.edgeHom_apply}, \path{TriangleFreeGraph.edgePerm}, in \path{B0074/Gluing/Action.lean}
\item[\cref{lem:edgeaction}] \path{TriangleFreeGraph.joins_tail_head}, \path{TriangleFreeGraph.edgeMap_embed}, \path{TriangleFreeGraph.edgeMap_eq_self}, \path{TriangleFreeGraph.edgeMap_add}, \path{TriangleFreeGraph.edgeMap_zero}, \path{TriangleFreeGraph.edgePerm_zpow}, \path{TriangleFreeGraph.edgePerm_pow_self}, \path{TriangleFreeGraph.edgeMap_translationMap}, \path{TriangleFreeGraph.edgePerm_commute_translation}, \path{TriangleFreeGraph.mem_range_embed_edgeMap}, in \path{B0074/Gluing/Action.lean}
\item[\cref{lem:triangle}] \path{TriangleFreeGraph.mem_range_embed_of_mem_of_mem}, in \path{B0074/Gluing/Action.lean}
\item[\cref{prop:commute}] \path{TriangleFreeGraph.edgeMap_comm_of_mem}, \path{TriangleFreeGraph.edgeMap_comm}, \path{TriangleFreeGraph.edgePerm_commute}, in \path{B0074/Gluing/Action.lean}
\item[\cref{prop:vertexproduct}] \path{TriangleFreeGraph.list_prod_edgePerm_embed}, \path{TriangleFreeGraph.vertexProduct_basePoint}, in \path{B0074/Gluing/Action.lean}
\item[\cref{thm:permsolution}] \path{exists_prism_permutation_solution}, in \path{B0074/Solutions.lean}
\item[\cref{def:monomial}] \path{monomialMatrix}, \path{monomialHom}, \path{monomialHom_apply}, \path{unitaryHom}, \path{coe_unitaryHom}, in \path{B0074/MonomialRepresentation.lean}
\item[\cref{lem:monomial}] \path{apply_of_commute_shift}, \path{monomialMatrix_one}, \path{monomialMatrix_shiftHom}, \path{monomialMatrix_mul}, \path{star_pow_val}, \path{star_monomialMatrix}, \path{monomialMatrix_mem_unitaryGroup}, \path{exp_pow_eq_one}, \path{star_exp_mul_exp}, \path{exp_pow_val}, in \path{B0074/MonomialRepresentation.lean}
\item[\cref{prop:unitary}] \path{IsGroupSolution.centralizer_shift}, \path{exists_unitarySolution}, in \path{B0074/Solutions.lean}
\item[\cref{cor:determinant}] \path{prod_zpow_sum_exponent}, \path{cor_determinant}, \path{cor_determinant_coprime}, \path{cor_determinant_prism}, \path{cor_determinant_prism_coprime}, \path{sum_incidence_of_closed}, \path{cor_determinant_component}, \path{cor_determinant_component_prism}, in \path{P0023/Corollaries.lean}, \path{P0023/Report.lean}
\item[\cref{lem:obstruction}] \path{not_exists_solution_of_not_dvd}, in \path{B0074/Petersen.lean}
\item[\cref{lem:petersen}] \path{petersen_isSimple}, \path{petersen_triangleFree}, \path{petersen_three_le_degree}, in \path{B0074/Petersen.lean}
\item[\cref{lem:rankcalc}] \path{exists_rank_factor}, \path{exists_factor_of_rank_le}, \path{exists_mul_mul_eq_one}, \path{rank_add_le}, \path{rank_neg}, \path{rank_sub_le}, \path{rank_smul_le}, \path{rank_sum_le}, \path{rank_map_le}, \path{sum_kronecker}, \path{kronecker_sum}, \path{kronecker_sub}, in \path{B0074/Rank/Basic.lean}
\item[\cref{lem:kronecker}] \path{card_mul_rank_le_rank_one_kronecker}, \path{rank_sum_kronecker_le}, in \path{B0074/Rank/Basic.lean}
\item[\cref{def:eigenprojection}] \path{eigenprojection}, in \path{B0074/Rank/Projection.lean}
\item[\cref{lem:eigenprojection}] \path{sum_zmod_val}, \path{sum_pow_val_mul}, \path{sum_eigenprojection}, \path{pow_mul_eigenprojection}, \path{eigenprojection_mul}, \path{pow_eq_sum_eigenprojection}, \path{commute_eigenprojection}, \path{eigenprojection_mul_eq}, \path{eigenprojection_smul_one}, in \path{B0074/Rank/Projection.lean}
\item[\cref{def:calculus}] \path{eigenKroneckerSum}, in \path{B0074/Rank/SolutionBound.lean}
\item[\cref{prop:calculus}] \path{eigenKroneckerSum_smul_one}, \path{rank_eigenKroneckerSum_mul_le}, \path{rank_eigenKroneckerSum_mul_inv_le}, in \path{B0074/Rank/SolutionBound.lean}
\item[\cref{lem:chain}] \path{rank_eigenKroneckerSum_chain_le}, in \path{B0074/Rank/SolutionBound.lean}
\item[\cref{thm:certificate}] \path{rank_sum_le_of_solution}, in \path{B0074/Rank/SolutionBound.lean}
\item[\cref{lem:reductions}] \path{linearMap_rank_neg}, \path{linearMap_rank_sub_le}, \path{defect_sub_smul_eq}, \path{rank_at_zero_le}, \path{rank_le_rank_succ_add}, \path{rank_succ_le_rank_add}, \path{rank_natCast_le}, \path{rank_le_rank_neg_add}, in \path{B0074/NearAdditive/Reduction.lean}
\item[\cref{lem:matrixmodel}] \path{exists_matrix_model}, in \path{B0074/NearAdditive/Reduction.lean}
\item[\cref{def:periodic}] \path{periodicExtension}, in \path{B0074/NearAdditive/Periodic.lean}
\item[\cref{lem:periodic}] \path{rank_periodicExtension_defect_le}, \path{rank_periodicExtension_one}, \path{rank_periodicExtension_zero_le}, in \path{B0074/NearAdditive/Periodic.lean}
\item[\cref{def:k33}] \path{k33Tail}, \path{k33Head}, in \path{B0074/NearAdditive/Main.lean}
\item[\cref{lem:k33}] \path{k33_isSimple}, \path{k33_triangleFree}, \path{k33_three_le_degree}, \path{k33_prism_head_surjective}, \path{k33_prism_sum_degree}, in \path{B0074/NearAdditive/Main.lean}
\item[\cref{prop:dimension}] \path{dim_le_of_periodic_model}, in \path{B0074/NearAdditive/Main.lean}
\item[\cref{prop:nonnegative}] \path{rank_natCast_le_74_mul}, in \path{B0074/NearAdditive/Main.lean}
\item[\cref{cor:interval}] \path{periodic_defect_internal}, \path{periodic_zero_internal}, \path{dim_le_internal}, \path{exists_matrix_model_internal}, \path{rank_le_internal}, \path{cor_interval_nonneg_internal}, \path{cor_interval_internal}, in \path{P0023/Report.lean}
\item[\cref{cor:cyclic}] \path{cor_cyclic_field}, \path{rank_le_rank_map}, in \path{P0023/Corollaries.lean}
\item[\cref{cor:lowerbound}] \path{lowerSlope}, \path{lowerMap}, \path{lowerSlope_defect}, \path{cor_lower_bound}, \path{cor_lower_bound_constant}, in \path{P0023/Corollaries.lean}
\item[\cref{cor:minor}] \path{MinorModel}, \path{IsMinor}, \path{cubeTail}, \path{cubeHead}, \path{heawoodTail}, \path{heawoodHead}, \path{heawoodBranch}, \path{cor_heawood_minor_model}, \path{cor_heawood_minor}, \path{k1222Tail}, \path{k1222Head}, \path{magicTail}, \path{magicHead}, \path{k1222Branch}, \path{magicBranch}, \path{magicCubeBranch}, \path{cor_k1222_minor_model}, \path{cor_k1222_minor}, \path{cor_magic_minor_model}, \path{cor_magic_minor}, \path{cor_magic_cube_minor_model}, \path{cor_magic_cube_minor}, in \path{P0023/Graphs.lean}, \path{P0023/Corollaries.lean}
\end{itemize}
\end{small}

\end{document}